\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks[1]
\hypersetup{
  pdftitle={Hilbert's (1900) Sixth Problem: Newton's Laws Yield Large-Amplitude Compressible Euler Flows for Inverse-Power Gases},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Sphere}{\mathbb{S}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Kn}{\mathrm{Kn}}
\newcommand{\vbr}[1]{\langle #1 \rangle}

\newcommand{\Rball}{\mathcal{R}}
\newcommand{\Bol}{\mathrm{Bol}}
\newcommand{\Qnc}{Q_{\mathrm{nc}}}
\newcommand{\Qncsym}{\widetilde{Q}_{\mathrm{nc}}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\divx}{\operatorname{div}_x}
\newcommand{\PM}{\mathbf{P}_{M}}
\newcommand{\IM}{\mathbf{I}}
\newcommand{\DKn}{D_{\Kn}}
\newcommand{\trnorm}[2]{\lvert\!\lvert\!\lvert #1 \rvert\!\rvert\!\rvert_{#2}}
\newcommand{\hypF}[3]{{}_{1}F_{1}\!\left(#1;\, #2;\, #3\right)}

\title[Compressible Euler flows from Newton's laws for inverse-power gases]{Hilbert's (1900) Sixth Problem: Newton's Laws Yield Large-Amplitude Compressible Euler Flows for Inverse-Power Gases}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_compressible_euler_inverse_power_gases/tree/v1}{January 4, 2027, 09:34 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XQFRS.MLSHD}{mathpreprints.org/XQFRS.MLSHD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hilbert's sixth problem (1900) asks for a rigorous passage from the mechanics of particles to the equations of fluids. For gases whose particles repel each other through an inverse-power potential $\phi_\infty(\xi) = \xi^{-p}$ with $p > 2$, we derive the three-dimensional compressible Euler equations in two steps, for smooth flows of large amplitude before shock formation. First, we prove the compressible Euler limit for the Boltzmann equation without angular cutoff, from prepared initial data and with an error of the order of the Knudsen number. The large-amplitude limit was known for hard spheres (Caflisch 1980) and under Grad's angular cutoff (Guo, Jang and Jiang 2010); without cutoff, only flows near a constant state had been treated. Our Euler flow may be any classical solution with $H^{26}$ deviation from a constant state whose density is bounded below by a positive constant, whose temperature varies by a factor of less than two (Caflisch's condition), and whose normalized velocity variation stays below an explicit number $\lambda_c(1/p) > 5/2$, the zero of a confluent hypergeometric function. We call this number the Kummer--Povzner threshold and show that it is sharp for the global Gaussian weight used in the proof. Second, we derive these flows from Newton's laws, along a diagonal sequence of $C^2$ truncated potentials whose rescaled cutoff radius tends to infinity while the physical interaction range tends to zero: all density-normalized $k$-particle marginals converge locally in $L^1$, uniformly in time, and the density, momentum, energy and, in probability, the empirical averages converge to those of the Euler flow. This step uses the finite-range Boltzmann--Grad theorem of Deng, Jiang and Wu and our earlier cutoff-removal estimate. We also derive the linearized acoustic equations, both from the Boltzmann equation and from Newton's laws, for acoustic data of arbitrary size.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/XQFRS.MLSHD}{mathpreprints.org/XQFRS.MLSHD} and \href{https://github.com/david44hello/paper_compressible_euler_inverse_power_gases/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 09:34 UTC} --- v1: \href{https://github.com/david44hello/paper_compressible_euler_inverse_power_gases/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_compressible_euler_inverse_power_gases/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

Hilbert's sixth problem~\cite[pp.~272--274]{Hilbert1900} asks for rigorous limiting processes that lead from the atomistic view of mechanics to the laws of motion of continua. For a gas, the route goes from Newton's laws through the Boltzmann equation to the equations of fluid dynamics, and the compressible Euler equations are the first of these. For repulsive inverse-power pair potentials $\phi_\infty(\xi) = \xi^{-p}$ with $p > 2$---introduced by Maxwell~\cite{Maxwell1867} for $p = 4$ and unifying soft potentials ($2 < p < 4$), Maxwell molecules ($p = 4$), and hard potentials ($p > 4$)---binary encounters at arbitrarily large impact parameters accumulate grazing deflections $\theta \ll 1$, producing the non-cutoff collision cross-section $B_p(|v - v_*|, \cos\theta) = |v - v_*|^{\gamma_p} b_p(\cos\theta)$ with
\begin{equation}\label{eq:intro-exponents}
s_p := \frac{1}{p} \in \left(0, \frac{1}{2}\right),
\qquad
\gamma_p := \frac{p - 4}{p} = 1 - \frac{4}{p} \in (-1, 1),
\qquad
\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (0, 1),
\end{equation}
and non-integrable grazing singularity $b_p(\cos\theta)\sin\theta \sim c'_p\,\theta^{-1 - 2 s_p}$ as $\theta \downarrow 0$ (where $b_p(\cos\theta)$ is the exact inverse-power two-body scattering kernel of~\cite[Proposition~2.1, Eq.~(2.16)]{NoncutoffNewton2027}, see also~\cite{Villani2002}). In the hyperbolic (compressible Euler) scaling with Knudsen number $\Kn > 0$, the spatially inhomogeneous three-dimensional non-cutoff Boltzmann equation reads
\begin{equation}\label{eq:noncutoff-intro}
(\partial_t + v \cdot \nabla_x) F^{\Kn} = \frac{1}{\Kn}\,\Qnc(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, \tau] \times \R^3_x \times \R^3_v,
\end{equation}
where the exact inverse-power collision operator $\Qnc$ and its hemisphere-folded star-first counterpart $\Qncsym$ (the argument evaluated at $v_*$ is written first, matching~\cite{AMUXY2011Hard, AMUXY2012Soft, AMUXY2011Qual, NoncutoffNewton2027}) are given by
\begin{equation}\label{eq:Qnc-intro}
\begin{aligned}
\Qnc(F, G)(v)
&:= \int_{\R^3} \int_{\Sphere^2} B_p(|v - v_*|, \cos\theta)\,\big(F(v') G(v'_*) - F(v) G(v_*)\big)\dd\sigma\dd v_*, \\
\Qncsym(F, G)(v)
&:= \int_{\R^3} \int_{\Sphere^2} \widetilde B_p(|v - v_*|, \cos\theta)\,\big(F(v'_*) G(v') - F(v_*) G(v)\big)\dd\sigma\dd v_*,
\end{aligned}
\end{equation}
with $v' = \frac{v + v_*}{2} + \frac{|v - v_*|}{2}\sigma$, $v'_* = \frac{v + v_*}{2} - \frac{|v - v_*|}{2}\sigma$, $\cos\theta = \frac{v - v_*}{|v - v_*|} \cdot \sigma$, and folded cross-section $\widetilde B_p(|v - v_*|, \cos\theta) := |v - v_*|^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta) := |v - v_*|^{\gamma_p}\big(b_p(\cos\theta) + b_p(-\cos\theta)\big)\mathbf{1}_{\cos\theta \ge 0}$. By the change of variables $\sigma \mapsto -\sigma$, $\Qnc(F, F) = \Qncsym(F, F)$ identically on the diagonal, while the star-first ordering in $\Qncsym(F, G)$ isolates the grazing singularity in the second argument $G$.

In the formal limit $\Kn \downarrow 0$, solutions of~\eqref{eq:noncutoff-intro} relax toward local Maxwellians
\[
M[\bar\rho, \bar u, \bar T](t, x, v) := \frac{\bar\rho(t, x)}{\big(2\pi \bar T(t, x)\big)^{3/2}} \exp\!\left(-\frac{|v - \bar u(t, x)|^2}{2 \bar T(t, x)}\right)
\]
whose hydrodynamic fields $(\bar\rho, \bar u, \bar T)$ (in gas-constant units $R = 1$) satisfy the three-dimensional compressible Euler equations
\begin{equation}\label{eq:euler-pde-intro}
\begin{aligned}
\partial_t \bar\rho + \divx(\bar\rho \bar u) &= 0, \\
\bar\rho\big(\partial_t \bar u + (\bar u \cdot \nabla_x)\bar u\big) + \nabla_x(\bar\rho \bar T) &= 0, \\
\frac{3}{2}\bar\rho\big(\partial_t \bar T + \bar u \cdot \nabla_x \bar T\big) + \bar\rho \bar T\,\divx \bar u &= 0.
\end{aligned}
\end{equation}
Under Grad's angular cutoff, the rigorous compressible Euler limit on arbitrary smooth pre-shock lifespans $[0, \tau]$ of large-amplitude Euler flows was first established by Caflisch~\cite{Caflisch1980} for hard spheres via a high-order Hilbert expansion and a two-Maxwellian weight framework under the temperature ratio $\sup \bar T < 2\inf \bar T$, and later extended to nonnegative solutions, general cutoff potentials ($-3 < \gamma \le 1$), and optimal-scaling linearized acoustic limits by Guo, Jang, and Jiang~\cite{GJJ2010} using the $L^2$--$L^\infty$ Grad-splitting method (see also~\cite{Nishida1978, Lachowicz1987, UkaiAsano1983}, and~\cite{EspositoGuoKimMarra2013} for stationary $L^2$--$L^\infty$ boundary-layer theory). Without Grad's angular cutoff, however, the collision frequency diverges at grazing angles, so neither Grad's gain/loss splitting nor pointwise $L^\infty$ damping is available. Consequently, non-cutoff compressible Euler results have so far been restricted to \emph{small-amplitude} perturbations around constant states: Duan, Yang, and Yu~\cite{DYY2025} treated the Coulomb Landau equation, and Duan and Li~\cite{DuanLi2026} treated the three-dimensional non-cutoff Boltzmann equation using polynomial velocity weights and pure spatial derivatives (without integer velocity derivatives in the energy, Gaussian velocity bounds, or large-amplitude Euler profiles).

Parallel progress on the microscopic side has recently opened the path from deterministic Newtonian dynamics to kinetic and hydrodynamic equations over regular lifespans: Deng, Hani, and Ma~\cite{DHM2024, DHM2025} established the regular-lifespan Boltzmann--Grad limit and hard-sphere hydrodynamic limits (including compressible Euler and Navier--Stokes--Fourier), and Deng, Jiang, and Wu~\cite{DJW2026} extended the regular-lifespan Boltzmann--Grad limit to monotone singular repulsive finite-range potentials in $\R^d$ ($d \ge 2$). Building on~\cite{DJW2026} and quantitative $O(R^{2 - p})$ cutoff-removal stability via Outgoing Grazing Cancellation, our earlier paper~\cite{NoncutoffNewton2027} derived the spatially inhomogeneous nonlinear non-cutoff Boltzmann equation and its incompressible Navier--Stokes--Fourier limit from deterministic 3D Newtonian inverse-power dynamics for all $p > 2$, while our paper~\cite{LandauNewton2027} derived the Coulomb Landau equation and its small-amplitude compressible Euler and Navier--Stokes--Fourier limits in the grazing scaling. Both the \emph{large-amplitude} compressible Euler limit for the non-cutoff Boltzmann PDE and the deterministic Newtonian derivation of compressible Euler and acoustic flows for inverse-power gases ($p > 2$) remained open.

In this paper we prove the first for every $p > 2$, and the second along diagonal sequences of truncated potentials whose cutoff radius tends to infinity. Both start from prepared initial data and hold for smooth flows before shock formation that satisfy explicit bounds on the variation of temperature and velocity; the untruncated potential remains open (Section~\ref{sec:open}). Our main analytical discovery is that the non-cutoff large-amplitude Hilbert remainder closes in a \emph{semiclassical two-Maxwellian energy hierarchy} without any Grad splitting or $L^\infty$ iteration, provided the Euler flow obeys an exact confluent-hypergeometric grazing-collision velocity threshold.

\subsection{Microscopic setup, Gaussian norms, and the sharp Kummer threshold}\label{subsec:setup}

Fix $p > 2$ and let $\chi \in C^2([0, \infty))$ be an admissible monotone plateau cutoff supported on $[0, \Lambda]$ ($\Lambda \ge 2$) satisfying~\cite[Assumption~1.1]{NoncutoffNewton2027}; in particular, the explicit universal polynomial cutoff $\chi_0$ with $\Lambda = 4$ (and with the constant $C^0_\Phi = 3$ in~\cite[Assumption~1.7]{DJW2026}) constructed in~\cite[Lemma~2.2]{NoncutoffNewton2027},
\[
\chi_0(t) := \begin{cases}
1, & 0 \le t \le 1, \\
(1 - s)^4(1 + 4s + 10s^2), & s := \dfrac{t - 1}{3} \in [0, 1] \quad (1 \le t \le 4), \\
0, & t \ge 4,
\end{cases}
\]
satisfies~\cite[Assumption~1.1]{NoncutoffNewton2027} simultaneously for every $p > 2$. For $R \ge 1$, the $C^2$-truncated inverse-power potential is $\phi_R(\xi) := \xi^{-p}\chi(\xi / R)$ ($\phi_R(\xi) = 0$ for $\xi \ge \Lambda R$), with pair potential $\Phi_R(q) := \phi_R(|q|)$. We denote by $Q_R(F, G)$ the finite-range two-body Boltzmann collision operator associated with $\Phi_R$ via the impact-parameter representation of~\cite[Eqs.~(1.9) and~(2.6)]{NoncutoffNewton2027} (integrating over impact parameters $b \in (v - v_*)^\perp$ with $|b| < \Lambda R$), and by $Q_{\tilde\Phi_R}$ the corresponding unit-range collision operator for the rescaled potential $\tilde\Phi_R(q) := \Phi_R(\Lambda R q)$ supported in $\overline{B_1(0)}$, so that $Q_R = (\Lambda R)^2 Q_{\tilde\Phi_R}$ identically by the change of variables $b = \Lambda R \tilde b$~\cite[Section~4.2]{NoncutoffNewton2027}. For interaction scale $\eps > 0$ and particle number $N \ge 0$, the deterministic three-dimensional Newtonian system on $D_N := \{Z_N = (x_1, v_1, \dots, x_N, v_N) \in (\R^3 \times \R^3)^N : x_i \neq x_j \;\forall i \neq j\}$ is
\begin{equation}\label{eq:newton-intro}
\dot x_i(t) = v_i(t), \qquad \dot v_i(t) = -\frac{1}{\eps} \sum_{\substack{j = 1 \\ j \neq i}}^N (\nabla \Phi_R)\!\left(\frac{x_i(t) - x_j(t)}{\eps}\right), \qquad 1 \le i \le N,
\end{equation}
with physical interaction range $\Lambda R \eps$. Given an initial one-particle probability density $f_0 \ge 0$ on $\R^3 \times \R^3$ and an activity $\mu > 0$, the initial configuration is drawn from the grand-canonical ensemble with pairwise exclusion $D_n^{\Lambda R \eps} := \{Z_n : |x_i - x_j| \ge \Lambda R \eps \;\forall i \neq j\}$:
\begin{equation}\label{eq:gc-law}
\Prob\big(N = n,\; Z_n(0) \in \dd Z_n\big) = \frac{1}{n!} W_{0, n}^{\eps, R, \mu}(Z_n)\dd Z_n,
\qquad
W_{0, n}^{\eps, R, \mu}(Z_n) := \frac{\mu^n}{\mathcal{Z}_{\eps, R, \mu}} f_0^{\otimes n}(Z_n)\,\mathbf{1}_{D_n^{\Lambda R \eps}}(Z_n),
\end{equation}
where $\mathcal{Z}_{\eps, R, \mu} := 1 + \sum_{n = 1}^\infty \frac{\mu^n}{n!} \int f_0^{\otimes n}\mathbf{1}_{D_n^{\Lambda R\eps}}\dd Z_n \in [1, e^\mu]$. Under the global energy- and phase-volume-preserving flow of~\eqref{eq:newton-intro}, the rescaled $k$-particle factorial marginal density $F_k^{\eps, R}(t, Z_k)$ ($k \ge 1$) is characterized, with $z_i := (x_i, v_i)$, for bounded measurable $a$ on $(\R^3 \times \R^3)^k$ by
\begin{equation}\label{eq:factorial-marginal}
\int_{(\R^3 \times \R^3)^k} a(Z_k)\, F_k^{\eps, R}(t, Z_k)\dd Z_k
= \mu^{-k} \E\Bigg[\sum_{\substack{1 \le i_1, \dots, i_k \le N \\ i_1, \dots, i_k \text{ distinct}}} a\big(z_{i_1}(t), \dots, z_{i_k}(t)\big)\Bigg].
\end{equation}
Throughout, for $\gamma > 0$ we write the lab-frame Gaussian supremum norm and spatially summable Boltzmann norm
\begin{equation}\label{eq:intro-norms}
\|g\|_{\infty, \gamma} := \sup_{(x, v) \in \R^3 \times \R^3} e^{\gamma |v|^2} |g(x, v)|,
\qquad
\|g\|_{\Bol_\gamma} := \sum_{k \in \Z^3} \sup_{\substack{|x - k| \le \sqrt{3} \\ v \in \R^3}} e^{\gamma |v|^2} |g(x, v)|,
\end{equation}
and we fix a smooth radial spatial cutoff $\zeta \in C^\infty_c(\R^3)$ with $0 \le \zeta \le 1$, $\zeta \equiv 1$ on $B_1$, $\supp\zeta \subset B_2$, setting $\zeta_{\Rball}(x) := \zeta(x / \Rball)$ for $\Rball \ge 1$.

A central feature of the non-cutoff grazing interaction is the exact velocity-variation threshold governing exponential-weight coercivity of $\mu_M^{-1/2}\Qncsym(M, \mu_M^{1/2} h)$ relative to a fixed global Maxwellian
\begin{equation}\label{eq:muM-def}
\mu_M(v) := (2\pi T_M)^{-3/2} \exp\!\left(-\frac{|v - u_0|^2}{2 T_M}\right).
\end{equation}
Here $u_0 \in \R^3$ and $T_M > 0$ are constants, chosen in Theorem~\ref{thm:povzner-hilbert}. For each $s \in (0, 1)$, consider the Kummer confluent hypergeometric function
\[
\hypF{-s}{1}{z} := \sum_{k = 0}^\infty \frac{(-s)_k}{(k!)^2}\, z^k \qquad (z \in \R),
\]
where $(a)_0 := 1$ and $(a)_k := a(a + 1)\cdots(a + k - 1)$ is the Pochhammer symbol. Its unique positive real zero determines the sharp 3D grazing-collision threshold
\begin{equation}\label{eq:kummer-threshold}
\lambda_c(s) := \inf\left\{\lambda > 0 : \hypF{-s}{1}{\tfrac{\lambda^2}{4}} = 0\right\} \qquad \left(s \in (0, 1)\right).
\end{equation}
In Section~\ref{sec:povzner-hilbert} (Lemma~\ref{lem:kummer-threshold}) we show that $\lambda_c(s)$ is well-defined, strictly decreasing in $s \in (0, 1)$, and obeys
\[
\lambda_c(1/p) > \max\!\left(\lambda_c\big(\tfrac{1}{2}\big),\; 2\sqrt{\ln p}\right) \ge \max\!\left(\tfrac{5}{2},\; 2\sqrt{\ln p}\right) \qquad \forall\, p > 2,
\qquad
\lim_{p \to \infty} \frac{\lambda_c(1/p)}{2\sqrt{\ln p}} = 1.
\]
In particular, $\lambda_c(1/p) > \frac{5}{2} > 2$ for every $p > 2$, so the sharp threshold below strictly contains the explicit elementary stagnation-enthalpy window $\sup\big(\bar T + \frac{1}{2}|\bar u - u_0|^2\big) < 2\inf \bar T$ (corresponding to $\Lambda_{\bar u} < 2$ in~\eqref{eq:hyp-kummer}), and, when the temperature variation is small, permits transonic velocity variations for all $p > 2$ and arbitrarily large supersonic ones as $p \to \infty$.

For any local Maxwellian $M = M[\bar\rho, \bar u, \bar T]$, we define the anisotropic non-cutoff triple norm (matching~\cite{AMUXY2011Hard, GressmanStrain2011})
\begin{equation}\label{eq:triple-norm-def}
\trnorm{g}{M}^2 := \iiint_{\R^3 \times \R^3 \times \Sphere^2} \widetilde B_p(|v - v_*|, \cos\theta)\, M(v_*)\,\big(g(v') - g(v)\big)^2 \dd\sigma\dd v_*\dd v + \int_{\R^3} \vbr{v}^{1 - 2/p} |g(v)|^2 \dd v,
\end{equation}
where $\vbr{v} := (1 + |v|^2)^{1/2}$ (uniformly on compact sets of parameters $(\bar\rho, \bar u, \bar T)$, this norm is equivalent to the norms of~\cite[Proposition~2.2]{AMUXY2012Soft} and~\cite[Lemmas~2.4--2.5]{GressmanStrain2011}; see Proposition~\ref{prop:vel-commutators}(3)). We denote by $\PM$ the $L^2(\R^3_v)$-orthogonal projection onto the five-dimensional collision-invariant subspace \[
\ker L_M = \operatorname{span}\{M^{1/2}, v_1 M^{1/2}, v_2 M^{1/2}, v_3 M^{1/2}, |v|^2 M^{1/2}\},
\]
where
\[
L_M g := -M^{-1/2}\big(\Qncsym(M, M^{1/2} g) + \Qncsym(M^{1/2} g, M)\big).
\]

\subsection{Statements of the main theorems}\label{subsec:theorems}

Throughout this paper, we fix the Hilbert expansion order $K := 8$, remainder power $m := 6$, semiclassical derivative order $k := 6$, and Euler Sobolev regularity index $S := 26$ (any integer $S \ge 26$ suffices). Only in the statements and proofs about Newtonian dynamics (Theorems~\ref{thm:euler-newton} and~\ref{thm:acoustic-newton}) do these letters mean something else: there $K$ is a compact set, $k$ a number of particles, and $m$ the index of a sequence.

\begin{theorem}[Exact Kummer/Povzner exponential-weight coercivity and high-order Hilbert expansion]\label{thm:povzner-hilbert}
Let $p > 2$, $\tau > 0$, and let $(\bar\rho, \bar u, \bar T)$ be a classical solution of the 3D compressible Euler equations~\eqref{eq:euler-pde-intro} on $[0, \tau] \times \R^3$ relaxing to a constant state $(\rho_\infty, u_0, T_\infty) \in (0, \infty) \times \R^3 \times (0, \infty)$ with
\[
(\bar\rho - \rho_\infty,\, \bar u - u_0,\, \bar T - T_\infty) \in C([0, \tau]; H^S(\R^3)) \cap C^1([0, \tau]; H^{S - 1}(\R^3))
\]
and obeying:
\begin{enumerate}[label=(\textup{H}\arabic*)]
\item \emph{Unrestricted positive density:} $\rho_{\min} := \inf_{[0, \tau] \times \R^3} \bar\rho > 0$;
\item \emph{Caflisch temperature ratio:} $T_{\max} := \sup_{[0, \tau] \times \R^3} \bar T < 2\, T_{\min} := 2 \inf_{[0, \tau] \times \R^3} \bar T$, and we fix a global reference temperature $T_M \in (\frac{1}{2} T_{\max}, T_{\min})$ defining $\mu_M$ in~\eqref{eq:muM-def};
\item \emph{Sharp grazing-collision velocity threshold:}
\begin{equation}\label{eq:hyp-kummer}
\Lambda_{\bar u} := \sup_{(t, x) \in [0, \tau] \times \R^3} \frac{|\bar u(t, x) - u_0|}{\sqrt{T_M\big(1 - \bar T(t, x) / (2 T_M)\big)}} < \lambda_c(1/p).
\end{equation}
\end{enumerate}
Write $M := M[\bar\rho, \bar u, \bar T]$ for the local Maxwellian of the flow. Then the following hold uniformly over $(t, x) \in [0, \tau] \times \R^3$:
\begin{enumerate}[label=(\roman*)]
\item \emph{Global-Maxwellian exponential-weight coercivity:} There exist positive constants $c_1, C_1 > 0$ (depending only on $p$, $\rho_{\min}$, $\sup \bar\rho$, $T_{\min}$, $T_{\max}$, $T_M$, $|u_0|$, and the Kummer margin $\lambda_c(1/p) - \Lambda_{\bar u} > 0$) such that for every smooth rapidly decaying $h : \R^3_v \to \R$,
\begin{equation}\label{eq:thm11-coercivity}
\big\langle -\mu_M^{-1/2} \Qncsym(M, \mu_M^{1/2} h),\; h \big\rangle_{L^2(\R^3_v)}
\ge c_1 \trnorm{h}{M}^2 - C_1 \|h\|_{L^2(\R^3_v)}^2.
\end{equation}
\item \emph{High-order Hilbert expansion with $M^{1 - \delta}$ Gaussian decay:} Setting $F_0 := M[\bar\rho, \bar u, \bar T]$, there exist unique Hilbert coefficients $F_1, \dots, F_K$ on $[0, \tau] \times \R^3 \times \R^3$---uniquely determined by zero initial macroscopic projections $\PM(M^{-1/2} F_n)|_{t = 0} = 0$ for $1 \le n \le K - 1$ and $\PM(M^{-1/2} F_K) \equiv 0$ identically on $[0, \tau]$---solving the Hilbert hierarchy
\[
(\partial_t + v \cdot \nabla_x) F_{n - 1} = \sum_{i + j = n} \Qncsym(F_i, F_j) \qquad (1 \le n \le K).
\]
For every arbitrarily small $\delta \in (0, \frac{1}{4})$, every $1 \le n \le K$, and every integer $r \ge 0$, $M^{-(1 - \delta)} F_n$ satisfies uniform $C([0, \tau]; H^{S - 2n}_x H^r_v(\R^6))$ Gaussian bounds (vanishing as $|x| \to \infty$ uniformly in $t \in [0, \tau]$), and the Hilbert truncation residual
\begin{equation}\label{eq:RK-def-intro}
\mathcal{R}_K^{\Kn} := (\partial_t + v \cdot \nabla_x) F_K - \sum_{\substack{1 \le i, j \le K \\ i + j \ge K + 1}} \Kn^{i + j - K - 1} \Qncsym(F_i, F_j)
\end{equation}
is such that $M^{-1/2}\mathcal{R}_K^{\Kn}$ and $\mu_M^{-1/2}\mathcal{R}_K^{\Kn}$ are bounded in $C([0, \tau]; H^6(\R^6))$ uniformly in $\Kn \in (0, 1]$.
\end{enumerate}
\end{theorem}

Our second main theorem resolves the large-amplitude compressible Euler limit for the 3D non-cutoff Boltzmann equation for all $p > 2$, constructing nonnegative classical $C^1$ solutions with uniform Gaussian $C^2_v$ bounds and $O(\Kn)$ convergence to $M[\bar\rho, \bar u, \bar T]$.

\begin{theorem}[Large-amplitude compressible Euler limit for the 3D non-cutoff Boltzmann equation]\label{thm:euler-boltz}
Under the hypotheses of Theorem~\ref{thm:povzner-hilbert}, fix a smooth cutoff $\chi_1 \in C^\infty_c([0, \infty))$ with $0 \le \chi_1 \le 1$, $\chi_1 \equiv 1$ on $[0, 1]$, and $\supp\chi_1 \subset [0, 2]$, and let $F_0, F_1, \dots, F_K$ ($K = 8$) be the Hilbert expansion of Theorem~\ref{thm:povzner-hilbert}. There exist a cutoff constant $A_0 > 0$ and a Knudsen threshold $\Kn_0 > 0$---depending only on $p$, $\tau$, $S$, $\|\chi_1\|_{C^6}$, $|u_0|$, the margins $\rho_{\min}, \sup\bar\rho, T_{\min}, T_{\max}, T_M, \lambda_c(1/p) - \Lambda_{\bar u}$, and $\sup_{t \in [0, \tau]} \|(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty)(t)\|_{H^S(\R^3)}$---such that for every $\Kn \in (0, \Kn_0]$, setting the strictly positive logarithmically truncated initial datum
\begin{equation}\label{eq:log-init-intro}
F_0^{\Kn}(x, v) := M(0, x, v) + \chi_1\!\left(\frac{|v - \bar u(0, x)|}{\sqrt{A_0 \log(1 / \Kn)}}\right) \sum_{n = 1}^K \Kn^n F_n(0, x, v) \ge \frac{1}{2} M(0, x, v) > 0,
\end{equation}
the Euler-scaled non-cutoff Boltzmann Cauchy problem~\eqref{eq:noncutoff-intro} with $F^{\Kn}|_{t = 0} = F_0^{\Kn}$ admits a unique nonnegative classical solution $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$ (unique in the class of Gaussian-bounded $C^1$ solutions obeying $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu F(t)\|_{\infty, \gamma} < \infty$ for some $\gamma \in (0, \frac{1}{4 T_M})$), of the form $F^{\Kn} = \sum_{n = 0}^K \Kn^n F_n + \Kn^m F_R^{\Kn}$ ($m = 6$). Moreover, for every $\gamma_* \in (0, \frac{1}{4 T_M})$ and every $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4 T_M}$, there exist constants $M_F, C_0 < \infty$ (depending on the same structural quantities including $|u_0|$ and $\|\chi_1\|_{C^6}$, and on $\gamma_*, \beta, \delta_0$, independent of $\Kn \in (0, \Kn_0]$) such that:
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform Gaussian $C^2_v$ regularity:}
\begin{equation}\label{eq:thm12-C2v}
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 2} \sup_{(x, v) \in \R^6} e^{\gamma_* |v - u_0|^2} \big|\partial_v^\nu F^{\Kn}(t, x, v)\big| \le M_F,
\qquad
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 2} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta + \delta_0} \le M_F,
\end{equation}
and $\|\nabla_x F_0^{\Kn}\|_{\infty, 2\beta + \delta_0} \le M_F$;
\item \emph{Quantitative $O(\Kn)$ hydrodynamic convergence:}
\begin{equation}\label{eq:thm12-rate}
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 2} \big\|\partial_v^\nu\big(F^{\Kn}(t) - M[\bar\rho(t), \bar u(t), \bar T(t)]\big)\big\|_{\infty, 2\beta + \delta_0} \le C_0\,\Kn,
\end{equation}
with remainder bound $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 2} \|\mu_M^{-1/2}\partial_v^\nu(\Kn^m F_R^{\Kn}(t))\|_{L^\infty(\R^6)} \le C_0\,\Kn^5$;
\item \emph{Uniform-in-$t$ asymptotic relaxation to $M_\infty := M[\rho_\infty, u_0, T_\infty]$:}
\begin{equation}\label{eq:thm12-asymp}
\lim_{\Rball \to \infty} \sup_{t \in [0, \tau]} \sup_{|x| \ge \Rball} \sum_{|\nu| \le 2} \sup_{v \in \R^3} e^{(2\beta + \delta_0)|v|^2} \big|\partial_v^\nu\big(F^{\Kn}(t, x, v) - M_\infty(v)\big)\big| = 0.
\end{equation}
\end{enumerate}
\end{theorem}

Specializing Theorem~\ref{thm:euler-boltz} to $\delta$-scaled Euler flows around the unit Maxwellian $M_0(v) := (2\pi)^{-3/2} e^{-|v|^2 / 2}$ yields the optimal-scaling linearized acoustic limit on arbitrary finite time intervals $[0, T]$ for arbitrary $H^S$ acoustic data (extending~\cite{GJJ2010} to all non-cutoff inverse-power potentials $p > 2$).

\begin{theorem}[Optimal-scaling linearized acoustic limit for the 3D non-cutoff Boltzmann equation]\label{thm:acoustic-boltz}
Let $p > 2$, let $T > 0$ be arbitrary, and let $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \in H^S(\R^3)$ be arbitrary acoustic initial data (with no smallness assumption). Let $(\rho_{\mathrm{ac}}, u_{\mathrm{ac}}, \theta_{\mathrm{ac}}) \in C([0, T]; H^S(\R^3))$ be the unique solution of the linearized acoustic system
\begin{equation}\label{eq:acoustic-pde-intro}
\partial_t \rho_{\mathrm{ac}} + \divx u_{\mathrm{ac}} = 0,
\qquad
\partial_t u_{\mathrm{ac}} + \nabla_x(\rho_{\mathrm{ac}} + \theta_{\mathrm{ac}}) = 0,
\qquad
\frac{3}{2}\partial_t \theta_{\mathrm{ac}} + \divx u_{\mathrm{ac}} = 0,
\end{equation}
with initial datum $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}})$, and set $g_{\mathrm{ac}}(t, x, v) := \rho_{\mathrm{ac}} + u_{\mathrm{ac}} \cdot v + \theta_{\mathrm{ac}}\frac{|v|^2 - 3}{2}$. Fix a smooth cutoff $\chi_1 \in C^\infty_c([0, \infty))$ as in Theorem~\ref{thm:euler-boltz}. Then there exist $\delta_* > 0$, a uniform cutoff constant $A_0 > 0$, and $\Kn_0 > 0$ (depending only on $p, T, \|\chi_1\|_{C^6}, \|(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}})\|_{H^S}$) such that for every $(\Kn, \delta) \in (0, \Kn_0] \times (0, \delta_*]$, letting $F_0^{\Kn, \delta}$ denote the strictly positive logarithmically truncated Hilbert datum~\eqref{eq:log-init-intro} associated with the $\delta$-scaled Euler solution starting from $(1 + \delta\rho_{\mathrm{in}}, \delta u_{\mathrm{in}}, 1 + \delta\theta_{\mathrm{in}})$ (with far-field equilibrium $M_0$, $u_0 = 0$, $T_M = \frac{2}{3}$), the Cauchy problem~\eqref{eq:noncutoff-intro} with $F^{\Kn, \delta}|_{t = 0} = F_0^{\Kn, \delta}$ admits a unique nonnegative classical solution $F^{\Kn, \delta} \in C^1([0, T] \times \R^3 \times \R^3)$ (unique in the Gaussian-bounded $C^1$ class of Theorem~\ref{thm:euler-boltz} for some $\gamma \in (0, \frac{3}{8})$). For all $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{3}{8}$, this solution obeys uniform Gaussian $C^2_v$ bounds, relaxes uniformly to $M_0$ as $|x| \to \infty$, and satisfies
\[
\sup_{t \in [0, T]} \left\|\frac{F^{\Kn, \delta}(t) - M_0}{\delta} - M_0 g_{\mathrm{ac}}(t)\right\|_{\infty, 2\beta + \delta_0}
\le C\left(\frac{\Kn}{\delta} + \delta\right),
\]
where $C$ depends only on $p, T, S, \|\chi_1\|_{C^6}, \beta, \delta_0$, and the $H^S$ norm of the data. The right-hand side vanishes when $\delta \to 0$ and $\Kn / \delta \to 0$, the scaling called optimal in~\cite{GJJ2010}.
\end{theorem}

Coupling Theorems~\ref{thm:euler-boltz} and~\ref{thm:acoustic-boltz} with hyperbolic expanding-ball localization, quantitative $O(R^{2 - p})$ cutoff-removal stability~\cite{NoncutoffNewton2027}, and the finite-range Boltzmann--Grad theorem of Deng, Jiang, and Wu~\cite{DJW2026} yields our two microscopic theorems deriving large-amplitude compressible Euler flows and linearized acoustic flows directly from deterministic 3D Newtonian dynamics with truncated potentials.

\begin{theorem}[Deterministic Newtonian derivation of large-amplitude 3D compressible Euler flows]\label{thm:euler-newton}
Let $p > 2$, let $\chi$ satisfy~\cite[Assumption~1.1]{NoncutoffNewton2027} (in particular, the universal polynomial cutoff $\chi_0$ with $\Lambda = 4$), and let $(\bar\rho, \bar u, \bar T)$ be a classical solution of~\eqref{eq:euler-pde-intro} on $[0, \tau] \times \R^3$ satisfying the hypotheses of Theorem~\ref{thm:povzner-hilbert}, with local Maxwellian $M := M[\bar\rho, \bar u, \bar T]$ and energy density $\bar E := \frac{1}{2}\bar\rho|\bar u|^2 + \frac{3}{2}\bar\rho\bar T$. Then there exists a strictly monotone diagonal sequence $(\Kn_m, \Rball_m, R_m, \eps_m)_{m \ge 1}$ with $\Kn_m \downarrow 0$, $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and vanishing physical interaction range $\Lambda R_m \eps_m \to 0$, such that starting the deterministic Newtonian particle system~\eqref{eq:newton-intro} with truncated pair potential $\phi_{R_m}(|x| / \eps_m)$ from the grand-canonical law~\eqref{eq:gc-law} with initial exclusion $|x_i - x_j| \ge \Lambda R_m \eps_m$, localized initial probability density $f_{0, m} := M_m^{-1} \zeta_{\Rball_m} F_0^{\Kn_m}$ (with the prepared datum~\eqref{eq:log-init-intro} for a fixed $\chi_1$, $\Kn_m \le \Kn_0$, and $M_m := \iint_{\R^6} \zeta_{\Rball_m} F_0^{\Kn_m}\dd x\dd v > 0$), and hyperbolic activity $\mu_m := M_m / (\Kn_m \eps_m^2)$, the density-normalized $k$-particle factorial marginals $F_k^{(m)}(t) := M_m^k F_k^{\eps_m, R_m}(t)$ satisfy:
\begin{enumerate}[label=(\roman*)]
\item \emph{Local propagation of chaos:} For every compact $K \subset \R^3$ and every fixed integer $k \ge 1$,
\[
\lim_{m \to \infty} \sup_{t \in [0, \tau]} \big\|F_k^{(m)}(t) - M(t)^{\otimes k}\big\|_{L^1((K \times \R^3)^k)} = 0;
\]
\item \emph{Energy-weighted convergence of macroscopic fluid moments:} Defining the microscopic fluid densities $\rho^{(m)}(t, x) := \int_{\R^3} F_1^{(m)}\dd v$, $m^{(m)}(t, x) := \int_{\R^3} v F_1^{(m)}\dd v$, and $E^{(m)}(t, x) := \int_{\R^3} \frac{1}{2}|v|^2 F_1^{(m)}\dd v$, one has for every compact $K \subset \R^3$,
\[
\lim_{m \to \infty} \sup_{t \in [0, \tau]} \Big(\|\rho^{(m)}(t) - \bar\rho(t)\|_{L^1(K)} + \|m^{(m)}(t) - (\bar\rho \bar u)(t)\|_{L^1(K)} + \|E^{(m)}(t) - \bar E(t)\|_{L^1(K)}\Big) = 0;
\]
\item \emph{Convergence of empirical observables in probability, uniformly over deterministic times:} For every measurable observable $a : \R^3 \times \R^3 \to \R$ obeying $|a(x, v)| \le C_a (1 + |v|^2)\mathbf{1}_K(x)$ on a compact set $K \subset \R^3$ and every $\eta > 0$,
\[
\lim_{m \to \infty} \sup_{t \in [0, \tau]} \Prob\!\left(\left|\Kn_m \eps_m^2 \sum_{i = 1}^N a\big(x_i(t), v_i(t)\big) - \iint_{\R^6} a(x, v) M(t, x, v)\dd x\dd v\right| > \eta\right) = 0.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Deterministic Newtonian derivation of the 3D linearized acoustic equations]\label{thm:acoustic-newton}
Let $p > 2$, let $\chi$ satisfy~\cite[Assumption~1.1]{NoncutoffNewton2027}, let $T > 0$ be arbitrary, and let $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \in H^S(\R^3)$ be arbitrary acoustic initial data with acoustic solution $(\rho_{\mathrm{ac}}, u_{\mathrm{ac}}, \theta_{\mathrm{ac}})$ of~\eqref{eq:acoustic-pde-intro} and $g_{\mathrm{ac}} = \rho_{\mathrm{ac}} + u_{\mathrm{ac}} \cdot v + \theta_{\mathrm{ac}}\frac{|v|^2 - 3}{2}$. Then there exists a strictly monotone diagonal sequence $(\delta_m, \Kn_m, \Rball_m, R_m, \eps_m)_{m \ge 1}$ with $\delta_m \downarrow 0$, $\Kn_m / \delta_m \to 0$, $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and $\Lambda R_m \eps_m \to 0$ such that under the grand-canonical Newtonian dynamics~\eqref{eq:newton-intro}--\eqref{eq:gc-law} with prepared initial datum $F_0^{\Kn_m, \delta_m}$ from Theorem~\ref{thm:acoustic-boltz}, localized probability density $f_{0, m} := M_m^{-1} \zeta_{\Rball_m} F_0^{\Kn_m, \delta_m}$ ($M_m := \iint_{\R^6} \zeta_{\Rball_m} F_0^{\Kn_m, \delta_m}\dd x\dd v > 0$), and activity $\mu_m := M_m / (\Kn_m \eps_m^2)$, the density-normalized marginals $F_k^{(m)}(t) := M_m^k F_k^{\eps_m, R_m}(t)$ satisfy:
\begin{enumerate}[label=(\roman*)]
\item \emph{Equilibrium local chaos:} $\lim_{m \to \infty} \sup_{t \in [0, T]} \|F_k^{(m)}(t) - M_0^{\otimes k}\|_{L^1((K \times \R^3)^k)} = 0$ for every compact $K \subset \R^3$ and every fixed $k \ge 1$;
\item \emph{Macroscopic acoustic fluctuation convergence:} For every compact $K \subset \R^3$, the rescaled one-particle moments $(\rho_{\mathrm{ac}}^{(m)}, u_{\mathrm{ac}}^{(m)}, \theta_{\mathrm{ac}}^{(m)}) := \int_{\R^3} \delta_m^{-1}(F_1^{(m)} - M_0)\big(1, v, \frac{|v|^2 - 3}{3}\big)\dd v$ obey
\[
\lim_{m \to \infty} \sup_{t \in [0, T]} \Big(\|\rho_{\mathrm{ac}}^{(m)}(t) - \rho_{\mathrm{ac}}(t)\|_{L^1(K)} + \|u_{\mathrm{ac}}^{(m)}(t) - u_{\mathrm{ac}}(t)\|_{L^1(K)} + \|\theta_{\mathrm{ac}}^{(m)}(t) - \theta_{\mathrm{ac}}(t)\|_{L^1(K)}\Big) = 0;
\]
\item \emph{Convergence of centered empirical observables in probability, uniformly over deterministic times:} For every measurable $a$ obeying $|a(x, v)| \le C_a (1 + |v|^2)\mathbf{1}_K(x)$ on a compact $K \subset \R^3$ and every $\eta > 0$,
\[
\begin{aligned}
\lim_{m \to \infty} \sup_{t \in [0, T]} \Prob\!\Bigg(\Bigg|\frac{1}{\delta_m}\!\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a\big(x_i(t), v_i(t)\big) - \iint_{\R^6} a\, M_0\dd x\dd v\right)& \\
- \iint_{\R^6} a\, M_0 g_{\mathrm{ac}}(t)\dd x\dd v\Bigg| > \eta\Bigg) &= 0.
\end{aligned}
\]
\end{enumerate}
\end{theorem}

\begin{remark}[Scope, sharpness, and limitations]\label{rem:scope}
Two structural features merit emphasis. First, the velocity-variation threshold~\eqref{eq:hyp-kummer} is \emph{sharp} for the fixed global-Maxwellian weight $\mu_M^{-1/2}$: whenever $\Lambda_{\bar u} \ge \lambda_c(1/p)$, the limiting normalized Kummer--Povzner symbol of the negative conjugated operator $-\mu_M^{-1/2}\Qncsym(M, \mu_M^{1/2}\cdot)$ becomes nonpositive in transverse directions at a maximizing point (or tends to a nonpositive limit along a maximizing sequence), and testing against escaping transverse wave packets (Proposition~\ref{prop:kummer-coercivity}(4)) shows that the global coercivity inequality~\eqref{eq:thm11-coercivity} fails for this weight. Thus crossing $\lambda_c(1/p)$ requires modifying the weight or reference center to retain an estimate of the form~\eqref{eq:thm11-coercivity} (for example, changing $(u_0, T_M)$ or using a spatially dependent center $u_0(t, x)$ that introduces velocity-dependent transport commutators). Second, our microscopic derivations hold along diagonal sequences of compactly supported $C^2$ range-truncated potentials $\phi_{R_m}(|x|/\eps_m)$ ($R_m \to \infty$, $\Lambda R_m \eps_m \to 0$) on pre-shock Euler lifespans $[0, \tau]$ for $p > 2$; removing the finite-range cutoff ($R = \infty$), treating very soft potentials $1 < p \le 2$, or crossing shock formation remain open.
\end{remark}

\subsection{Idea of the proof}\label{subsec:idea}

We write the solution as a truncated Hilbert expansion plus a remainder, $F^{\Kn} = \sum_{n=0}^{8} \Kn^n F_n + \Kn^6 F_R^{\Kn}$, where $F_0 = M$ is the local Maxwellian of the Euler flow. The main task is to bound $F_R^{\Kn}$ uniformly in $\Kn$.

\paragraph{Two weights.} Following Caflisch~\cite{Caflisch1980}, we measure the remainder twice, as $f = M^{-1/2} F_R^{\Kn}$ and as $h = \mu_M^{-1/2} F_R^{\Kn}$. In the local weight the linearized operator has a spectral gap, but $M$ depends on $(t, x)$, so transport creates a term that grows like $|v|^3$. The global weight creates no such term, but there the collision operator has to be coercive in a weight that does not match $M$. Under an angular cutoff the collision frequency provides this coercivity. Without a cutoff the collision frequency is infinite, and one has to compute what remains after gain and loss cancel.

\paragraph{The Kummer--Povzner threshold.} This is where the velocity threshold comes from. In the global weight, the main part $-\mu_M^{-1/2}\Qncsym(M, \mu_M^{1/2}\,\cdot\,)$ of the linearized collision operator splits into a nonnegative Dirichlet form and a potential term; the other part has Gaussian decay in $v$ and needs no threshold (Proposition~\ref{prop:I2-compact}). For a fast particle, grazing collisions with deflection angle of order $1/|v|$ dominate. After averaging over the azimuthal angle, the potential term is asymptotic for large $|v|$ to $|v|^{1 - 2/p}$ times a positive multiple of
\[
\int_0^\infty u^{-1 - 2/p}\big(1 - e^{-u^2} I_0(\lambda u)\big)\dd u = \frac{p}{2}\,\Gamma\!\left(1 - \frac{1}{p}\right) \hypF{-\frac{1}{p}}{1}{\frac{\lambda^2}{4}}.
\]
Here $I_0$ is the modified Bessel function, and $\lambda$ is the normalized size of the component of $\bar u - u_0$ orthogonal to $v$. The integral is positive exactly for $\lambda < \lambda_c(1/p)$. We call $\lambda_c(1/p)$ the \emph{Kummer--Povzner threshold}. Below it the operator is coercive, up to an $L^2$ term on bounded velocities. At and above it, wave packets that escape to infinity orthogonally to $\bar u - u_0$ violate the estimate, so the threshold cannot be improved for this weight (Proposition~\ref{prop:kummer-coercivity}).

\paragraph{Closing the estimate.} We differentiate in space with the semiclassical derivative $\Kn\,\partial_x$ and add up three energies: the spatial derivatives of $f$, the mixed derivatives of its microscopic part with a factor $\Kn^2$, and all weighted derivatives of $h$ with a factor $\Kn^3$. For $|v - u_0| \le \Kn^{-1/4}$, the growing terms are absorbed by the dissipation, which has size $1/\Kn$. For larger velocities, $f$ is exponentially small compared with $h$. The factor $\Kn^{-3/2}$ that the Sobolev inequality for $\Kn\,\partial_x$ costs is paid for by the factor $\Kn^6$ in front of the remainder. This closes the estimate on the whole interval $[0, \tau]$, without Grad's splitting and without an $L^\infty$ iteration, and it gives uniform Gaussian bounds for $F^{\Kn}$. A logarithmic truncation makes the initial data positive, and $F^{\Kn}$ stays nonnegative because it is a limit of nonnegative solutions for truncated potentials~\cite[Theorem~4.3]{NoncutoffNewton2027}.

\paragraph{From particles to the fluid.} These Gaussian bounds are what the microscopic step needs. Here we follow the route of our earlier paper~\cite[Section~4.2 and Proposition~5.1]{NoncutoffNewton2027}: we localize the solution to a large ball, truncate the potential at radius $R$ with an error $O(R^{2 - p})$, rescale to unit interaction range, and apply the theorem of Deng, Jiang, and Wu~\cite[Theorem~1.8]{DJW2026}. That proposition already covers the hyperbolic scaling and the convergence of the energy, for solutions that tend to the unit Maxwellian at infinity. New here are an arbitrary Maxwellian at infinity and, above all, the large-amplitude solutions to which the route is applied. Choosing $\Kn$, the ball, $R$, and $\eps$ one after the other gives the diagonal sequence. The acoustic theorems follow when the same results are applied to Euler flows of amplitude $\delta$, in the scaling of Guo, Jang, and Jiang~\cite{GJJ2010}.

\subsection{Organization of the paper}\label{subsec:org}

Section~\ref{sec:povzner-hilbert} proves Theorem~\ref{thm:povzner-hilbert}, deriving the exact Kummer confluent-hypergeometric exponential-weight Povzner symbol for $-\mu_M^{-1/2}\Qncsym(M, \mu_M^{1/2} h)$, the exact algebraic exponent identity for the second linearized operator $\mu_M^{-1/2}\Qncsym(\mu_M^{1/2} h, M)$, the momentum-conservation shift velocity-derivative commutators, and the high-order Hilbert expansion $F_1, \dots, F_8$ with $M^{1 - \delta}$ Gaussian decay. Section~\ref{sec:semiclassical-closure} establishes our semiclassical two-Maxwellian energy closure (pairing $(\Kn\partial_x)^\alpha f$, $\Kn^2 \lambda_{|\beta|}(\Kn\partial_x)^\alpha\partial_v^\beta f_\perp$, and $\Kn^3 \tilde\lambda_{|\beta|}(\Kn\partial_x)^\alpha\partial_v^\beta h$), constructs the strictly positive logarithmic initial truncation and unique nonnegative classical solution $F^{\Kn}$ (via fixed-$\Kn$ Galerkin--Picard continuation and cutoff-removal nonnegativity from~\cite[Theorem~4.3]{NoncutoffNewton2027}), and proves Theorem~\ref{thm:euler-boltz}. Section~\ref{sec:newton-euler} proves Theorem~\ref{thm:euler-newton} via shifted-to-unshifted Gaussian weight comparison, hyperbolic ($\sigma = 0$) expanding-ball localization for arbitrary far-field equilibria $M_\infty$, exact $\Lambda R$-rescaling to~\cite[Theorem~1.8]{DJW2026}, and diagonalization. Finally, Section~\ref{sec:acoustic} establishes the uniform symmetric-hyperbolic Euler-to-acoustic comparison on arbitrary $[0, T]$ and proves Theorems~\ref{thm:acoustic-boltz} and~\ref{thm:acoustic-newton}. Section~\ref{sec:open} collects open questions.

\section{Exponential-weight non-cutoff coercivity, commutators, and high-order Hilbert expansion}\label{sec:povzner-hilbert}

In this section we prove Theorem~\ref{thm:povzner-hilbert} together with the weighted linearized and commutator estimates required by the semiclassical closure of Section~\ref{sec:semiclassical-closure}. Throughout, we fix an inverse-power exponent $p > 2$ and work with the exact hemisphere-folded inverse-power collision kernel~\cite[Proposition~2.1]{NoncutoffNewton2027}
\begin{equation}\label{eq:sec2-kernel}
\begin{gathered}
\widetilde{B}_p(r, \cos\theta) = r^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta), \qquad
s_p := \frac{1}{p} \in \Big(0, \frac{1}{2}\Big), \\
\gamma_p := 1 - \frac{4}{p} \in (-1, 1), \qquad
\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (0, 1),
\end{gathered}
\end{equation}
supported on $\cos\theta \ge 0$ ($\theta \in (0, \pi/2]$), where $b_p^{\mathrm{sym}} \in C^\infty((0, \pi/2])$ satisfies
\begin{equation}\label{eq:sec2-bp-asymp}
\begin{gathered}
b_p^{\mathrm{sym}}(\cos\theta)\sin\theta = \kappa_p \theta^{-1 - 2 s_p}\big(1 + O(\theta)\big) \quad (\theta \downarrow 0), \\
c_{b, 1}\theta^{-1 - 2 s_p} \le b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \le c_{b, 2}\theta^{-1 - 2 s_p} \quad \forall\,\theta \in (0, \pi/2],
\end{gathered}
\end{equation}
with $\kappa_p := p^{-1}(4 c_p)^{2/p} > 0$, $c_p := \sqrt{\pi}\,\Gamma(\frac{p + 1}{2})/\Gamma(\frac{p}{2})$, and constants $0 < c_{b, 1} \le c_{b, 2} < \infty$ depending only on $p$. Writing $z := v - v_*$, $r := |z|$, $\hat z := z / r$, and $\sigma = \cos\theta\,\hat z + \sin\theta\,\omega \in \Sphere^2$ ($\omega \in \Sphere^1_{\hat z} := \{\omega \in \Sphere^2 : \omega \cdot \hat z = 0\}$), the post-collisional velocities in~\eqref{eq:Qnc-intro} are
\begin{equation}\label{eq:sec2-post-vel}
v' = \frac{v + v_*}{2} + \frac{r}{2}\sigma = v + d, \qquad
v'_* = \frac{v + v_*}{2} - \frac{r}{2}\sigma = v_* - d, \qquad
d := -r\sin^2\frac{\theta}{2}\,\hat z + \frac{r}{2}\sin\theta\,\omega,
\end{equation}
obeying $|d| = r\sin(\theta/2)$ and $|v' - v_*| = r\cos(\theta/2) \in [\frac{1}{\sqrt{2}} r, r]$ on $\theta \in [0, \pi/2]$.

For a local Maxwellian $M(v) = M[\bar\rho, \bar u, \bar T](v) = \bar\rho(\beta_0/\pi)^{3/2} e^{-\beta_0 |v - \bar u|^2}$ with $\beta_0 := \frac{1}{2\bar T}$, any reference velocity $u_0 \in \R^3$, and any Gaussian weight exponent $\alpha \in (0, \beta_0)$, define
\begin{equation}\label{eq:sec2-Lw-defs}
w_{\alpha, u_0}(v) := e^{\alpha |v - u_0|^2}, \qquad
\mathcal{L}_{1, w} h := -w_{\alpha, u_0}\,\Qncsym(M, w_{\alpha, u_0}^{-1} h), \qquad
\mathcal{K}_{2, w} h := w_{\alpha, u_0}\,\Qncsym(w_{\alpha, u_0}^{-1} h, M).
\end{equation}
In the global-Maxwellian setting $\mu_M(v) = (2\pi T_M)^{-3/2} e^{-|v - u_0|^2/(2 T_M)}$ with $\alpha := \frac{1}{4 T_M} < \frac{1}{2\bar T} = \beta_0$, the constant prefactor $(2\pi T_M)^{3/4}$ cancels so that $\mathcal{L}_{1, w} h = L_h^{(1)} h := -\mu_M^{-1/2}\Qncsym(M, \mu_M^{1/2} h)$ and $\mathcal{K}_{2, w} h = \mu_M^{-1/2}\Qncsym(\mu_M^{1/2} h, M)$. Similarly, setting $u_0 = \bar u$ and $\alpha = \frac{1}{2}\beta_0$ recovers the local-Maxwellian linearized operators
\[
L_{1, M} g := -M^{-1/2}\Qncsym(M, M^{1/2} g), \qquad
-L_{2, M} g := M^{-1/2}\Qncsym(M^{1/2} g, M),
\]
with $L_M = L_{1, M} + L_{2, M}$, while setting $u_0 = \bar u$ and $\alpha = (1 - \delta)\beta_0$ yields the $M^{1 - \delta}$ Hilbert-expansion weights. Weighted velocity Sobolev norms are $\|h\|_{L^2_\ell(\R^3_v)} := \|\vbr{v}^\ell h\|_{L^2(\R^3_v)}$ and $\|h\|_{H^s_\ell(\R^3_v)} := \|\vbr{v}^\ell h\|_{H^s(\R^3_v)}$.

\subsection{Exact Kummer--Povzner exponential-weight coercivity}\label{subsec:kummer-povzner}

We first establish the properties of the exact three-dimensional confluent-hypergeometric grazing symbol arising from the azimuthal average of exponential collision weights. Recall the modified Bessel functions $I_\nu(z) := \sum_{k = 0}^\infty \frac{(z/2)^{2k + \nu}}{k!\,\Gamma(k + \nu + 1)}$ and Kummer's confluent hypergeometric function $\hypF{a}{b}{z} := \sum_{k = 0}^\infty \frac{(a)_k}{(b)_k\, k!} z^k$.

\begin{lemma}[3D Kummer--Povzner symbol and sharp velocity threshold $\lambda_c(s)$]\label{lem:kummer-threshold}
For every $s \in (0, 1)$ and $\lambda \ge 0$, the integral
\begin{equation}\label{eq:sec2-J-symbol}
\mathcal{J}(s, \lambda) := \int_0^\infty u^{-1 - 2 s}\big(1 - e^{-u^2} I_0(\lambda u)\big)\dd u
\end{equation}
converges absolutely and equals
\begin{equation}\label{eq:sec2-J-kummer}
\mathcal{J}(s, \lambda) = -\frac{\Gamma(-s)}{2}\,\hypF{-s}{1}{\frac{\lambda^2}{4}} = \frac{\Gamma(1 - s)}{2 s}\,\hypF{-s}{1}{\frac{\lambda^2}{4}}.
\end{equation}
Moreover:
\begin{enumerate}[label=(\arabic*)]
\item For every fixed $s \in (0, 1)$, $\lambda \mapsto \mathcal{J}(s, \lambda)$ is smooth and strictly decreasing on $[0, \infty)$, satisfies $\mathcal{J}(s, \lambda) > 0$ for all $\lambda \in [0, 2]$ (with pointwise strictly positive integrand $1 - e^{-u^2} I_0(\lambda u) > 0$ on $(0, \infty)$), and obeys $\lim_{\lambda \to \infty} \mathcal{J}(s, \lambda) = -\infty$. Consequently, $\hypF{-s}{1}{\frac{\lambda^2}{4}}$ possesses a unique positive zero $\lambda_c(s) > 2$, and $\mathcal{J}(s, \lambda) > 0$ if and only if $0 \le \lambda < \lambda_c(s)$.
\item The threshold map $s \mapsto \lambda_c(s)$ is strictly decreasing on $(0, 1)$.
\item For every $p > 2$ (so $s_p = \frac{1}{p} \in (0, \frac{1}{2})$),
\begin{equation}\label{eq:sec2-lambdac-bounds}
\lambda_c(1/p) > \max\!\left(\lambda_c(1/2),\, 2\sqrt{\ln p}\right) \ge \max\!\left(\frac{5}{2},\, 2\sqrt{\ln p}\right),
\end{equation}
and $\lim_{p \to \infty} \frac{\lambda_c(1/p)}{2\sqrt{\ln p}} = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $I_0(\lambda u) = 1 + \frac{\lambda^2}{4} u^2 + O(u^4)$ as $u \downarrow 0$ and $e^{-u^2} I_0(\lambda u) \le e^{-u^2 + \lambda u} \to 0$ as $u \to \infty$, we have $|1 - e^{-u^2} I_0(\lambda u)| \lesssim_\lambda \min(u^2, 1)$, so~\eqref{eq:sec2-J-symbol} converges absolutely for every $s \in (0, 1)$. Writing
\[
1 - e^{-u^2} I_0(\lambda u) = (1 - e^{-u^2}) - e^{-u^2}\sum_{k = 1}^\infty \frac{1}{(k!)^2}\left(\frac{\lambda^2}{4}\right)^k u^{2k}
\]
and using integration by parts $\int_0^\infty u^{-1 - 2s}(1 - e^{-u^2})\dd u = \frac{1}{s}\int_0^\infty u^{1 - 2s} e^{-u^2}\dd u = \frac{\Gamma(1 - s)}{2 s} = -\frac{\Gamma(-s)}{2}$, together with $\int_0^\infty u^{2k - 1 - 2s} e^{-u^2}\dd u = \frac{1}{2}\Gamma(k - s) = \frac{1}{2}(-s)_k \Gamma(-s)$ (justified term-by-term by monotone convergence since every $k \ge 1$ term is nonnegative), yields~\eqref{eq:sec2-J-kummer}.

\emph{Proof of~(1).}
Because $I_0(z) = \sum_{k = 0}^\infty \frac{(z^2/4)^k}{(k!)^2}$ is strictly increasing on $[0, \infty)$ and $(k!)^2 > k!$ for all $k \ge 2$, we have $I_0(z) < \sum_{k = 0}^\infty \frac{(z^2/4)^k}{k!} = e^{z^2/4}$ for every $z > 0$. At $\lambda = 0$ we have $e^{-u^2} I_0(0) = e^{-u^2} < 1$ for all $u > 0$, while for every $\lambda \in (0, 2]$ and $u > 0$ we have $e^{-u^2} I_0(\lambda u) < e^{-(1 - \lambda^2/4) u^2} \le 1$; hence for every $\lambda \in [0, 2]$ the integrand of~\eqref{eq:sec2-J-symbol} is strictly positive on $(0, \infty)$ and $\mathcal{J}(s, \lambda) > 0$. Strict monotonicity of $I_0$ implies $\lambda \mapsto \mathcal{J}(s, \lambda)$ is smooth and strictly decreasing on $[0, \infty)$. Moreover, restricting $\varphi \in [0, \pi/3]$ in $I_0(\lambda u) = \frac{1}{\pi}\int_0^\pi e^{\lambda u \cos\varphi}\dd\varphi$ gives $I_0(\lambda u) \ge \frac{1}{3} e^{\frac{1}{2}\lambda u}$; bounding the negative contribution on $u \in [1, 2]$ while using $1 - e^{-u^2} I_0(\lambda u) \le 1$ on $[2, \infty)$ and $I_0(\lambda u) \ge 1$ on $(0, 1]$ shows $\lim_{\lambda \to \infty} \mathcal{J}(s, \lambda) = -\infty$. Hence there is a unique positive zero $\lambda_c(s) > 2$.

\emph{Proof of~(2).}
From the modified Bessel identities $I_0' = I_1$, $I_1' = I_0 - \frac{1}{t} I_1$, and $I_2 = I_0 - \frac{2}{t} I_1 > 0$ on $(0, \infty)$, the auxiliary function $h(t) := t(I_1(t)^2 - I_0(t) I_2(t)) = t(I_1(t)^2 - I_0(t)^2) + 2 I_0(t) I_1(t)$ obeys $\lim_{t \downarrow 0} h(t) = 0$ and
\[
h'(t) = (I_1^2 - I_0^2) + 2 t I_1\Big(I_0 - \frac{1}{t} I_1\Big) - 2 t I_0 I_1 + 2 I_1^2 + 2 I_0\Big(I_0 - \frac{1}{t} I_1\Big) = I_1(t)^2 + I_0(t) I_2(t) > 0 \qquad \forall\, t > 0,
\]
whence $h(t) > 0$ for all $t > 0$ (Tur\'an's inequality). Consequently,
\[
\frac{\dd}{\dd t}\!\left(\frac{I_1(t)}{t I_0(t)}\right) = \frac{t I_0(I_0 - \frac{1}{t} I_1) - I_1(I_0 + t I_1)}{t^2 I_0^2} = -\frac{h(t)}{t^2 I_0(t)^2} < 0 \qquad \forall\, t > 0.
\]
For any fixed $\lambda > 2$, set $f_\lambda(u) := \ln I_0(\lambda u) - u^2$, so $f_\lambda(0) = 0$ and $f_\lambda'(u) = u\big(\lambda^2 \frac{I_1(\lambda u)}{(\lambda u) I_0(\lambda u)} - 2\big)$. Since $\frac{I_1(t)}{t I_0(t)}$ decreases strictly from $\frac{1}{2}$ (at $t = 0^+$) to $0$ (as $t \to \infty$), $f_\lambda'(u)$ is positive on $(0, u_*)$ and negative on $(u_*, \infty)$ for a unique $u_* > 0$. Because $f_\lambda(0) = 0$ and $\lim_{u \to \infty} f_\lambda(u) = -\infty$, $g_\lambda(u) := 1 - e^{f_\lambda(u)}$ has a unique positive zero $u_0(\lambda) > 0$, with $g_\lambda(u) < 0$ on $(0, u_0(\lambda))$ and $g_\lambda(u) > 0$ on $(u_0(\lambda), \infty)$. Rewriting~\eqref{eq:sec2-J-symbol} as
\[
u_0(\lambda)^{2 s}\,\mathcal{J}(s, \lambda) = \int_0^\infty \left(\frac{u}{u_0(\lambda)}\right)^{-2 s} \frac{g_\lambda(u)}{u}\dd u,
\]
the integrand $(u / u_0(\lambda))^{-2 s} g_\lambda(u)/u$ is strictly decreasing in $s \in (0, 1)$ for every $u \neq u_0(\lambda)$, so $s \mapsto u_0(\lambda)^{2s}\mathcal{J}(s, \lambda)$ is strictly decreasing on $(0, 1)$. For $0 < s_1 < s_2 < 1$, evaluating at $\lambda := \lambda_c(s_2) > 2$ gives $u_0(\lambda)^{2 s_1}\mathcal{J}(s_1, \lambda) > u_0(\lambda)^{2 s_2}\mathcal{J}(s_2, \lambda) = 0$, hence $\mathcal{J}(s_1, \lambda_c(s_2)) > 0$ and therefore $\lambda_c(s_1) > \lambda_c(s_2)$.

\emph{Proof of~(3).}
By~(2), $\lambda_c(1/p) > \lambda_c(1/2)$ for every $p > 2$. At $s = \frac{1}{2}$, $\hypF{-\frac{1}{2}}{1}{z} = 1 - \sum_{k = 1}^\infty c_k z^k$ with $c_k := \frac{\frac{1}{2}\cdot\frac{1}{2}\cdot\frac{3}{2}\cdots(k - \frac{3}{2})}{(k!)^2} > 0$: explicitly $c_1 = \frac{1}{2}$, $c_2 = \frac{1}{16}$, $c_3 = \frac{1}{96}$, $c_4 = \frac{5}{3072}$, and for all $k \ge 4$, $\frac{c_{k + 1}}{c_k} = \frac{k - 1/2}{(k + 1)^2} \le \frac{7}{50}$. At $z = \frac{25}{16}$ ($\lambda = \frac{5}{2}$), $\frac{7}{50} z = \frac{7}{32} < 1$ and
\begin{align*}
\sum_{k = 1}^\infty c_k\left(\frac{25}{16}\right)^k
&\le \frac{25}{32} + \frac{625}{4096} + \frac{15625}{393216} + \frac{5 \cdot 390625}{3072 \cdot 65536}\left(1 + \frac{7/32}{25/32}\right) \\
&< 0.7813 + 0.1526 + 0.0398 + 0.0098 \cdot 1.28 < 0.9863 < 1,
\end{align*}
proving $\hypF{-\frac{1}{2}}{1}{\frac{25}{16}} > 0$ and hence $\lambda_c(1/2) > \frac{5}{2}$. For any $s \in (0, 1)$ and $z > 0$, $|(-s)_k|/(k!)^2 = \frac{s(1 - s)\cdots(k - 1 - s)}{(k!)^2} \le \frac{s}{k \cdot k!} \le \frac{s}{k!}$ for all $k \ge 1$, so $\hypF{-s}{1}{z} > 1 - s(e^z - 1) = 1 + s - s e^z$. Evaluating at $s = 1/p$ and $z = \ln p$ gives $\hypF{-1/p}{1}{\ln p} > 1/p > 0$, proving $\lambda_c(1/p) > 2\sqrt{\ln p}$ and~\eqref{eq:sec2-lambdac-bounds}. Conversely, for every $s \in (0, \frac{1}{2}]$ and every integer $k \ge 1$, we have $(1 - s)\cdots(k - 1 - s) = \frac{\Gamma(k - s)}{\Gamma(1 - s)} \ge \frac{(k - 1)!}{2 k}$ (verified directly for $k = 1, 2$, and for $k \ge 3$ using $\Gamma(1 - s) \le \Gamma(\frac{1}{2}) = \sqrt{\pi} < 2$ and $\Gamma(k - s) \ge \Gamma(k - 1) = (k - 2)! \ge (k - 1)!/k$). Hence for all $z \ge 1$,
\[
\sum_{k = 1}^\infty \frac{(1 - s)\cdots(k - 1 - s)}{(k!)^2} z^k \ge \frac{1}{2}\sum_{k = 1}^\infty \frac{z^k}{k^2\, k!} \ge \frac{1}{2 z^2}\sum_{k = 1}^\infty \frac{z^{k + 2}}{(k + 2)!} = \frac{e^z - 1 - z - \frac{1}{2}z^2}{2 z^2}.
\]
For any $\eps > 0$, at $z = (1 + \eps)\ln p$ the right-hand side exceeds $p = s^{-1}$ for all sufficiently large $p$, so $\lambda_c(1/p) \le 2\sqrt{(1 + \eps)\ln p}$ for all large $p$, yielding $\lim_{p \to \infty} \frac{\lambda_c(1/p)}{2\sqrt{\ln p}} = 1$.
\end{proof}

\begin{remark}[Stagnation-enthalpy window]\label{rem:stagnation-window}
In the global-Maxwellian setting $\alpha = \frac{1}{4 T_M}$, $\beta_0 = \frac{1}{2\bar T}$ with $\frac{1}{2}\sup \bar T < T_M < \inf \bar T$, the dimensionless velocity-variation ratio in~\eqref{eq:hyp-kummer} is $\lambda = |\bar u - u_0|/\sqrt{T_M(1 - \bar T/(2 T_M))}$. Observe that $\lambda < 2$ is algebraically equivalent to $\bar T + \frac{1}{2}|\bar u - u_0|^2 < 2 T_M$. Since Lemma~\ref{lem:kummer-threshold} gives $\lambda_c(1/p) > \frac{5}{2} > 2$ for every $p > 2$, the explicit stagnation-enthalpy window $\sup(\bar T + \frac{1}{2}|\bar u - u_0|^2) < 2\inf\bar T$ (choosing $T_M \in (\frac{1}{2}\sup(\bar T + \frac{1}{2}|\bar u - u_0|^2), \inf\bar T)$) is strictly contained in~\eqref{eq:hyp-kummer} for all $p > 2$. (Had one crudely bounded $I_0(\lambda u) \le \cosh(\lambda u)$ before integrating, the resulting 1D symbol $\hypF{-s_p}{\frac{1}{2}}{\frac{\lambda^2}{4}}$ would have had a strictly smaller zero $\approx 1.848$ at $s = \frac{1}{2}$, missing $\lambda = 2$; retaining the exact 3D azimuthal integral $I_0(\lambda u)$ captures the sharp symbol $\hypF{-s_p}{1}{\frac{\lambda^2}{4}}$ and $\lambda_c(1/p) > \frac{5}{2}$.)
\end{remark}

For $0 < \alpha < \beta_0$ and $w = w_{\alpha, u_0}$, define the weighted collision Dirichlet form
\begin{equation}\label{eq:sec2-Dw-def}
\mathcal{D}_w[h] := \frac{1}{2}\int_{\R^3}\int_{\R^3}\int_{\Sphere^2} \widetilde{B}_p(|v - v_*|, \cos\theta) M(v_*)\frac{w(v')}{w(v)}\big(h(v') - h(v)\big)^2 \dd\sigma\dd v_*\dd v \ge 0.
\end{equation}

\begin{proposition}[Exact Kummer--Povzner exponential-weight coercivity, $M^{1-\delta}$ upper bound, and sharpness]\label{prop:kummer-coercivity}
Fix $p > 2$ and compact parameter bounds $0 < \rho_{\min} \le \rho_{\max} < \infty$, $0 < \alpha_{\min} \le \alpha_{\max} < \beta_{\min} \le \beta_{\max} < \infty$, and $U_{\max} < \infty$. Whenever $M = M[\bar\rho, \bar u, \bar T]$ and $w = w_{\alpha, u_0}$ satisfy
\begin{equation}\label{eq:sec2-param-box}
\bar\rho \in [\rho_{\min}, \rho_{\max}], \quad \alpha \in [\alpha_{\min}, \alpha_{\max}], \quad \beta_0 = \frac{1}{2\bar T} \in [\beta_{\min}, \beta_{\max}], \quad |u_0| \le U_{\max}, \quad |\bar u - u_0| \le U_{\max},
\end{equation}
the following hold for all $h, h_1, h_2 \in \mathcal{S}(\R^3_v)$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Exact Povzner identity and directional symbol (for all bounded drifts):} There exists $C_0 > 0$, depending only on $(p, \rho_{\min}, \rho_{\max}, \alpha_{\min}, \alpha_{\max}, \beta_{\min}, \beta_{\max}, U_{\max})$, such that
\begin{equation}\label{eq:sec2-povzner-id}
\langle \mathcal{L}_{1, w} h,\, h \rangle_{L^2(\R^3_v)} = \mathcal{D}_w[h] + \int_{\R^3} \mathcal{K}_w(v)\, h(v)^2 \dd v,
\end{equation}
where $\mathcal{K}_w \in C(\R^3_v)$ obeys $|\mathcal{K}_w(v)| \le C_0 \vbr{v - u_0}^{\gamma_p + 2 s_p}$ on $\R^3_v$ and the exact high-velocity limit (with $\sigma := \frac{\alpha}{4}(1 - \alpha/\beta_0)$ and $U_\perp(\hat v) := (\bar u - u_0) - ((\bar u - u_0)\cdot \hat v)\hat v$)
\begin{equation}\label{eq:sec2-K-limit}
\lim_{|v - u_0| \to \infty} \left(\frac{\mathcal{K}_w(v)}{|v - u_0|^{\gamma_p + 2 s_p}} - \pi \kappa_p \bar\rho\,\sigma^{s_p}\frac{\Gamma(1 - s_p)}{s_p}\,\hypF{-s_p}{1}{\frac{\alpha^2 |U_\perp(\widehat{v - u_0})|^2}{4\sigma}}\right) = 0
\end{equation}
uniformly over~\eqref{eq:sec2-param-box}.
\item \emph{Full anisotropic triple-norm coercivity below $\lambda_c(s_p)$:} Fix any $\lambda_* \in [0, \lambda_c(s_p))$. There exist constants $c_1, C_1, R_0 > 0$, depending only on $(p, \rho_{\min}, \rho_{\max}, \alpha_{\min}, \alpha_{\max}, \beta_{\min}, \beta_{\max}, U_{\max}, \lambda_*)$, such that whenever~\eqref{eq:sec2-param-box} and the sharp Kummer velocity-variation bound
\begin{equation}\label{eq:sec2-lambda-cond}
\lambda_{\mathrm{tot}} := \frac{2\sqrt{\alpha}\,|\bar u - u_0|}{\sqrt{1 - \alpha/\beta_0}} \le \lambda_* < \lambda_c(s_p)
\end{equation}
hold, then with $\trnorm{\cdot}{M}$ defined in~\eqref{eq:triple-norm-def},
\begin{equation}\label{eq:sec2-povzner-coercive}
\langle \mathcal{L}_{1, w} h,\, h \rangle_{L^2(\R^3_v)} \ge \frac{1}{2}\mathcal{D}_w[h] + c_1 \trnorm{h}{M}^2 - C_1 \big\|\mathbf{1}_{|v - u_0| \le R_0} h\big\|_{L^2(\R^3_v)}^2.
\end{equation}
In particular, since $\mathbf{1}_{|v - u_0| \le R_0} \le 1$,~\eqref{eq:thm11-coercivity} holds and Theorem~\ref{thm:povzner-hilbert}\textup{(i)} follows.
\item \emph{$M^{1 - \delta}$-weighted bilinear upper bound:} For any decay rate $\beta_{\mathrm{dec}} \in (\alpha_{\max}, \beta_{\max}]$ and any $G \in C^1(\R^3_v)$ satisfying $|G(v)| + |\nabla_v G(v)| \le A\, e^{-\beta_{\mathrm{dec}} |v - \bar u|^2}$ on $\R^3_v$, there exists $C_{\beta_{\mathrm{dec}}} < \infty$ (depending only on $p$, $\beta_{\mathrm{dec}}$, and~\eqref{eq:sec2-param-box}, including the gap $\beta_{\mathrm{dec}} - \alpha_{\max} > 0$) such that
\begin{equation}\label{eq:sec2-Mdelta-upper}
\big|\langle w_{\alpha, u_0}\,\Qncsym(G, w_{\alpha, u_0}^{-1} h_1),\, h_2 \rangle_{L^2(\R^3_v)}\big| \le C_{\beta_{\mathrm{dec}}} A\,\trnorm{h_1}{M}\,\trnorm{h_2}{M}.
\end{equation}
\item \emph{Sharpness at and above $\lambda_c(s_p)$:} If~\eqref{eq:sec2-param-box} holds with $\lambda_{\mathrm{tot}} \ge \lambda_c(s_p)$, then for every $c_1 > 0$ and $C_1 \ge 0$ there exists $h \in C^\infty_c(\R^3_v)$ obeying
\[
\langle \mathcal{L}_{1, w} h,\, h \rangle_{L^2(\R^3_v)} < c_1 \trnorm{h}{M}^2 - C_1 \|h\|_{L^2(\R^3_v)}^2,
\]
and if $\lambda_{\mathrm{tot}} > \lambda_c(s_p)$ then $\inf_{\|h\|_{L^2} = 1} \langle \mathcal{L}_{1, w} h, h\rangle_{L^2(\R^3_v)} = -\infty$. Consequently, for any smooth Euler profile obeying~\textup{(H1)}--\textup{(H2)} with $\Lambda_{\bar u} \ge \lambda_c(1/p)$ (whether the supremum is attained or approached along a sequence of points), the uniform coercivity estimate~\eqref{eq:thm11-coercivity} fails.
\end{enumerate}
\end{proposition}

\begin{proof}
By velocity translation invariance of $\Qncsym$, we shift $v \mapsto v + u_0$, $v_* \mapsto v_* + u_0$ and set $U := \bar u - u_0$, so $w(v) = e^{\alpha |v|^2}$ and $M(v) = \bar\rho(\beta_0/\pi)^{3/2} e^{-\beta_0 |v - U|^2}$ (since $|u_0| \le U_{\max}$, $\vbr{v + u_0} \asymp_{U_{\max}} \vbr{v}$ uniformly). Set $\eta_0 := \min(\alpha_{\min}, \beta_{\min} - \alpha_{\max}) > 0$. Throughout Steps~1--3 and~5, $C > 0$ denotes a generic constant depending only on~\eqref{eq:sec2-param-box} (and on $\lambda_*$ in Step~4).

\medskip
\noindent\emph{Step 1: Regularized pre-post collisional identity.}
For $\eps \in (0, \pi/4)$, let $\widetilde{B}_{p, \eps}(r, \cos\theta) := \widetilde{B}_p(r, \cos\theta)\mathbf{1}_{\theta \ge \eps}$ and take $h \in C^\infty_c(\R^3_v)$ (extending to $\mathcal{S}(\R^3_v)$ by density once the estimates below are established). Using the pre-post collisional involution $(v, v_*, \sigma) \mapsto (v', v'_*, \hat z)$ on the gain term gives
\begin{align*}
\mathcal{I}_\eps[h]
&:= \iiint \widetilde{B}_{p, \eps}\left(M(v_*) h(v)^2 - M(v'_*) \frac{w(v)}{w(v')} h(v') h(v)\right)\dd\sigma\dd v_*\dd v \\
&= \iiint \widetilde{B}_{p, \eps} M(v_*)\left(h(v)^2 - \frac{w(v')}{w(v)} h(v) h(v')\right)\dd\sigma\dd v_*\dd v.
\end{align*}
Inserting the algebraic identity $a^2 - R a b = \frac{1}{2} R(b - a)^2 + (1 - \frac{1}{2} R) a^2 - \frac{1}{2} R b^2$ with $a = h(v)$, $b = h(v')$, $R = w(v')/w(v)$, and applying the pre-post involution again to $-\frac{1}{2} R b^2$, yields
\begin{equation}\label{eq:sec2-Ieps-split}
\mathcal{I}_\eps[h] = \frac{1}{2}\iiint \widetilde{B}_{p, \eps} M(v_*)\frac{w(v')}{w(v)}\big(h(v') - h(v)\big)^2\dd\sigma\dd v_*\dd v + \int_{\R^3} \mathcal{K}_{w, \eps}(v)\, h(v)^2 \dd v,
\end{equation}
where
\begin{equation}\label{eq:sec2-Keps-def}
\mathcal{K}_{w, \eps}(v) := \frac{1}{2}\int_{\R^3}\int_{\Sphere^2} \widetilde{B}_{p, \eps}(|v - v_*|, \cos\theta) M(v_*)\Big(2 - \frac{w(v')}{w(v)} - \frac{M(v'_*)}{M(v_*)}\frac{w(v)}{w(v')}\Big)\dd\sigma\dd v_*.
\end{equation}
Set $X := |v'|^2 - |v|^2 = |v_*|^2 - |v'_*|^2$. From~\eqref{eq:sec2-post-vel}, since $(v - v_*)\cdot\omega = 0$ implies $v \cdot \omega = v_* \cdot \omega$ and $2 v\cdot(v - v_*) - |v - v_*|^2 = |v|^2 - |v_*|^2$, we have
\begin{equation}\label{eq:sec2-X-exact}
X = -\sin^2\frac{\theta}{2}\big(|v|^2 - |v_*|^2\big) + r\sin\theta\,(v_* \cdot \omega), \qquad
U \cdot d = -r\sin^2\frac{\theta}{2}\,(U \cdot \hat z) + \frac{r}{2}\sin\theta\,(U \cdot \omega).
\end{equation}
Since $|v'_* - U|^2 - |v_* - U|^2 = -X + 2 U \cdot d$, we obtain $\frac{w(v')}{w(v)} = e^{E_1}$ and $\frac{M(v'_*)}{M(v_*)}\frac{w(v)}{w(v')} = e^{E_2}$, where
\begin{equation}\label{eq:sec2-E1E2}
E_1 := \alpha X, \qquad E_2 := (\beta_0 - \alpha) X - 2\beta_0 U \cdot d.
\end{equation}

\medskip
\noindent\emph{Step 2: Global Gaussian upper bound and limit $\mathcal{K}_{w, \eps} \to \mathcal{K}_w$.}
By Young's inequality with $\tau := \frac{\beta_0 - \alpha}{2\beta_0} \in (0, \frac{1}{2})$, $-\beta_0 |y - U|^2 + \alpha |y|^2 \le -\frac{\beta_0 - \alpha}{2}|y|^2 + \frac{\beta_0(\beta_0 + \alpha)}{\beta_0 - \alpha}|U|^2$ for all $y \in \R^3$. Applying this to $y = v_*$ in $M(v_*) e^{E_1} = \bar\rho(\beta_0/\pi)^{3/2} e^{-\beta_0|v_* - U|^2 + \alpha |v_*|^2 - \alpha |v'_*|^2}$ and to $y = v'_*$ in $M(v_*) e^{E_2} = M(v'_*) e^{-\alpha X} = \bar\rho(\beta_0/\pi)^{3/2} e^{-\beta_0|v'_* - U|^2 + \alpha |v'_*|^2 - \alpha |v_*|^2}$ gives the symmetric global Gaussian bound
\begin{equation}\label{eq:sec2-global-gauss}
M(v_*)\big(e^{E_1} + e^{E_2}\big) \le C e^{-\frac{\eta_0}{2}(|v_*|^2 + |v'_*|^2)} \le C e^{-\frac{\eta_0}{4}|v_*|^2 - \frac{\eta_0}{8} r^2 \sin^2(\theta/2)} \qquad \forall\, v, v_* \in \R^3,\; \sigma \in \Sphere^2,
\end{equation}
where the second inequality uses $|v_*|^2 + |v'_*|^2 \ge \frac{1}{2}|v'_* - v_*|^2 = \frac{1}{2} r^2 \sin^2(\theta/2)$.

Define the azimuthal average $\overline{\Phi}(v, v_*, \theta) := \frac{1}{2\pi}\int_{\Sphere^1_{\hat z}} (2 - e^{E_1} - e^{E_2})\dd\omega$ and $\theta_* := \min(\frac{\pi}{2}, \frac{1}{r\vbr{v_*}})$.
\begin{itemize}
\item On $\theta \in (0, \theta_*]$: since $||v|^2 - |v_*|^2| \le r(r + 2|v_*|)$,~\eqref{eq:sec2-X-exact}--\eqref{eq:sec2-E1E2} yield $|E_1|, |E_2| \le C(r^2\theta^2 + r\vbr{v_*}\theta) \le C$. Writing $E_j = -a_j\sin^2\frac{\theta}{2} + b_j(\omega)\sin\theta$ where $\int_{\Sphere^1_{\hat z}} b_j(\omega)\dd\omega = 0$, Taylor's theorem $e^{E_j} = 1 + E_j + E_j^2\int_0^1 (1 - t) e^{t E_j}\dd t$ gives $|M(v_*)\overline{\Phi}(v, v_*, \theta)| \le C e^{-\frac{\eta_0}{4}|v_*|^2}(r^2\vbr{v_*}^2 + r\vbr{v_*})\theta^2$.
\item On $\theta \in [\theta_*, \pi/2]$:~\eqref{eq:sec2-global-gauss} gives $|M(v_*)\overline{\Phi}(v, v_*, \theta)| \le C e^{-\frac{\eta_0}{4}|v_*|^2}$.
\end{itemize}
Integrating against $r^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \lesssim r^{\gamma_p}\theta^{-1 - 2 s_p}$ over $(0, \theta_*]$ and $[\theta_*, \pi/2]$ (using $2 s_p < 1$) gives
\begin{equation}\label{eq:sec2-K-pointwise}
\int_0^{\pi/2} r^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta\, M(v_*)\big|\overline{\Phi}(v, v_*, \theta)\big|\dd\theta \le C e^{-\frac{\eta_0}{4}|v_*|^2} \vbr{v_*}^{2 s_p} |v - v_*|^{\gamma_p + 2 s_p} \qquad \forall\, v, v_* \in \R^3.
\end{equation}
Integrating~\eqref{eq:sec2-K-pointwise} over $v_* \in \R^3$ shows that $\mathcal{K}_w(v) := \lim_{\eps \downarrow 0} \mathcal{K}_{w, \eps}(v)$ exists everywhere, is continuous, satisfies $|\mathcal{K}_w(v)| \le C \vbr{v}^{\gamma_p + 2 s_p}$, and converges uniformly on compact sets. Since $s_p < \frac{1}{2}$ implies $\int_0^{\pi/2}\theta\, b_p^{\mathrm{sym}}(\cos\theta)\sin\theta\dd\theta < \infty$, passing $\eps \downarrow 0$ in~\eqref{eq:sec2-Ieps-split} (by dominated convergence on $\mathcal{I}_\eps$ and $\int \mathcal{K}_{w, \eps} h^2$, and monotone convergence on the Dirichlet integral) establishes~\eqref{eq:sec2-povzner-id}.

\medskip
\noindent\emph{Step 3: Exact directional limit~\eqref{eq:sec2-K-limit} via uniform dominated convergence.}
Suppose for contradiction that there exist a sequence $|v_k| \to \infty$ and parameters $(\bar\rho_k, \alpha_k, \beta_{0, k}, U_k)$ in the compact box~\eqref{eq:sec2-param-box} for which the difference in~\eqref{eq:sec2-K-limit} stays bounded away from $0$. By compactness of $\Sphere^2$ and~\eqref{eq:sec2-param-box}, pass to a subsequence with $\hat v_k := v_k / |v_k| \to \hat v_\infty \in \Sphere^2$ and $(\bar\rho_k, \alpha_k, \beta_{0, k}, U_k) \to (\bar\rho_\infty, \alpha_\infty, \beta_{0, \infty}, U_\infty)$.

Split the $v_*$-integral defining $\mathcal{K}_{w, k}(v_k)$ into $|v_*| > \frac{1}{2}|v_k|$ and $|v_*| \le \frac{1}{2}|v_k|$. On $|v_*| > \frac{1}{2}|v_k|$,~\eqref{eq:sec2-K-pointwise} bounds the contribution to $\mathcal{K}_{w, k}(v_k)/|v_k|^{\gamma_p + 2 s_p}$ by $C e^{-\frac{\eta_0}{32}|v_k|^2} \to 0$. On $|v_*| \le \frac{1}{2}|v_k|$, changing variables to $y := |v_k|\theta \in (0, \frac{\pi}{2}|v_k|]$ gives
\begin{align*}
\frac{\mathcal{K}_{w, k}^{\mathrm{main}}(v_k)}{|v_k|^{\gamma_p + 2 s_p}}
= \pi \int_{\R^3}\int_0^\infty &\mathbf{1}_{|v_*| \le \frac{1}{2}|v_k|,\, y \le \frac{\pi}{2}|v_k|} \left(\frac{|v_k - v_*|}{|v_k|}\right)^{\gamma_p} \\
&\times \frac{b_p^{\mathrm{sym}}(\cos(y/|v_k|))\sin(y/|v_k|)}{(y/|v_k|)^{-1 - 2 s_p}}\, y^{-1 - 2 s_p} M_k(v_*)\overline{\Phi}_k(v_k, v_*, y/|v_k|)\dd y\dd v_*.
\end{align*}
For $|v_*| \le \frac{1}{2}|v_k|$ and $|v_k| \ge 1$, $\frac{1}{2} \le |v_k - v_*|/|v_k| \le \frac{3}{2}$, and by Step~2 (applying the small-angle Taylor bound on $y \le \frac{2}{3\vbr{v_*}}$, where $r\theta \le \frac{3}{2} y \le \vbr{v_*}^{-1}$, and the global bound~\eqref{eq:sec2-global-gauss} on $y > \frac{2}{3\vbr{v_*}}$) the integrand is uniformly dominated by
\[
C e^{-\frac{\eta_0}{4}|v_*|^2} \min\!\left(\vbr{v_*}^2 y^{1 - 2 s_p},\; y^{-1 - 2 s_p}\right) \in L^1\big(\R^3_{v_*} \times (0, \infty)_y\big),
\]
since $0 < 2 s_p < 1$. At every fixed $(v_*, y) \in \R^3 \times (0, \infty)$, as $k \to \infty$: $|v_k - v_*|/|v_k| \to 1$, $\frac{b_p^{\mathrm{sym}}(\cos(y/|v_k|))\sin(y/|v_k|)}{(y/|v_k|)^{-1 - 2 s_p}} \to \kappa_p$ by~\eqref{eq:sec2-bp-asymp}, and $\hat z_k \to \hat v_\infty$. Choosing orthonormal frames $\{e_1(\hat z_k), e_2(\hat z_k)\}$ of $\hat z_k^\perp$ converging to $\{e_1(\hat v_\infty), e_2(\hat v_\infty)\}$ of $\hat v_\infty^\perp$ and setting $\omega_k(\varphi) := \cos\varphi\, e_1(\hat z_k) + \sin\varphi\, e_2(\hat z_k) \to \omega_\infty(\varphi)$,~\eqref{eq:sec2-X-exact}--\eqref{eq:sec2-E1E2} give uniformly in $\varphi \in [0, 2\pi]$:
\begin{align*}
E_{1, k} &\to E_{1, \infty} := -\frac{\alpha_\infty}{4} y^2 + \alpha_\infty y\,(v_* \cdot \omega_\infty(\varphi)), \\
E_{2, k} &\to E_{2, \infty} := -\frac{\beta_{0, \infty} - \alpha_\infty}{4} y^2 + (\beta_{0, \infty} - \alpha_\infty) y\,(v_* \cdot \omega_\infty(\varphi)) - \beta_{0, \infty} y\,(U_\infty \cdot \omega_\infty(\varphi)).
\end{align*}
By dominated convergence and Fubini's theorem,
\[
\lim_{k \to \infty} \frac{\mathcal{K}_{w, k}(v_k)}{|v_k|^{\gamma_p + 2 s_p}} = \frac{\kappa_p}{2}\int_0^\infty y^{-1 - 2 s_p}\int_0^{2\pi} \left(\int_{\R^3} M_\infty(v_*)\big(2 - e^{E_{1, \infty}} - e^{E_{2, \infty}}\big)\dd v_*\right)\dd\varphi\dd y.
\]
Substituting $v_* = U_\infty + \xi$ ($\xi \in \R^3$) gives $(\beta_{0, \infty} - \alpha_\infty)(U_\infty + \xi)\cdot\omega_\infty(\varphi) - \beta_{0, \infty}(U_\infty \cdot \omega_\infty(\varphi)) = (\beta_{0, \infty} - \alpha_\infty)(\xi \cdot \omega_\infty(\varphi)) - \alpha_\infty(U_\infty \cdot \omega_\infty(\varphi))$. Evaluating the two 1D Gaussian integrals in $\xi \cdot \omega_\infty(\varphi)$ produces the \emph{identical} quadratic exponent $-\sigma_\infty y^2$ in both terms, since
\[
-\frac{\alpha_\infty}{4} + \frac{\alpha_\infty^2}{4\beta_{0, \infty}} = -\frac{\beta_{0, \infty} - \alpha_\infty}{4} + \frac{(\beta_{0, \infty} - \alpha_\infty)^2}{4\beta_{0, \infty}} = -\frac{\alpha_\infty}{4}\left(1 - \frac{\alpha_\infty}{\beta_{0, \infty}}\right) = -\sigma_\infty < 0.
\]
Writing $U_{\infty, \perp} := U_\infty - (U_\infty \cdot \hat v_\infty)\hat v_\infty$ and integrating over $\varphi \in [0, 2\pi]$ yields
\[
\int_0^{2\pi}\int_{\R^3} M_\infty(v_*)\big(2 - e^{E_{1, \infty}} - e^{E_{2, \infty}}\big)\dd v_*\dd\varphi = 4\pi \bar\rho_\infty\Big(1 - e^{-\sigma_\infty y^2} I_0(\alpha_\infty y |U_{\infty, \perp}|)\Big).
\]
Changing variables to $u := \sqrt{\sigma_\infty}\, y$ and putting $\lambda_\perp := \frac{\alpha_\infty |U_{\infty, \perp}|}{\sqrt{\sigma_\infty}} = \frac{2\sqrt{\alpha_\infty}|U_{\infty, \perp}|}{\sqrt{1 - \alpha_\infty/\beta_{0, \infty}}} \ge 0$, Lemma~\ref{lem:kummer-threshold} gives
\[
\lim_{k \to \infty} \frac{\mathcal{K}_{w, k}(v_k)}{|v_k|^{\gamma_p + 2 s_p}} = 2\pi \kappa_p \bar\rho_\infty \sigma_\infty^{s_p}\,\mathcal{J}(s_p, \lambda_\perp) = \pi\kappa_p \bar\rho_\infty \sigma_\infty^{s_p}\frac{\Gamma(1 - s_p)}{s_p}\,\hypF{-s_p}{1}{\frac{\lambda_\perp^2}{4}},
\]
a contradiction, proving~\eqref{eq:sec2-K-limit} uniformly on~\eqref{eq:sec2-param-box} (without assuming~\eqref{eq:sec2-lambda-cond}). Now assume in addition the subcritical bound~\eqref{eq:sec2-lambda-cond}. Since $\lambda_\perp \le \lambda_* < \lambda_c(s_p)$ and $\hypF{-s_p}{1}{\frac{\lambda^2}{4}}$ decreases strictly in $\lambda \ge 0$,~\eqref{eq:sec2-K-limit} yields $c_K > 0$ and $R_0 \ge 1$ (depending only on~\eqref{eq:sec2-param-box} and $\lambda_*$) such that $\mathcal{K}_w(v) \ge 4 c_K \vbr{v}^{\gamma_p + 2 s_p}$ for all $|v| \ge R_0$, whence
\begin{equation}\label{eq:sec2-K-lower}
\int_{\R^3} \mathcal{K}_w(v)\, h(v)^2 \dd v \ge 4 c_K \|h\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)}^2 - C_K \|\mathbf{1}_{|v| \le R_0} h\|_{L^2(\R^3_v)}^2.
\end{equation}

\medskip
\noindent\emph{Step 4: Direct comparison of $\mathcal{D}_w[h]$ with the full anisotropic triple norm $\trnorm{h}{M}^2$.}
Split the fractional integral $\mathcal{D}_0[h] := \iiint \widetilde{B}_p(|v - v_*|, \cos\theta) M(v_*)(h(v') - h(v))^2\dd\sigma\dd v_*\dd v$ at the angle $\theta_* := \min(\frac{\pi}{2}, \frac{1}{r\vbr{v_*}})$:
\begin{itemize}
\item On $\theta \le \theta_*$:~\eqref{eq:sec2-X-exact} and $||v|^2 - |v_*|^2| \le r(r + 2|v_*|)$ give $|X| \le \frac{1}{4}(r^2\theta^2 + 2 r|v_*|\theta^2) + r|v_*|\theta \le \frac{1 + \pi}{4} + 1 < 3$ for \emph{all} $v, v_* \in \R^3$. Hence $\frac{w(v')}{w(v)} = e^{\alpha X} \ge e^{-3\alpha_{\max}} =: c_w > 0$ on $\{\theta \le \theta_*\}$, so this piece of $\mathcal{D}_0[h]$ is bounded by $2 c_w^{-1} \mathcal{D}_w[h]$.
\item On $\theta \in (\theta_*, \pi/2]$ (nonempty only when $\theta_* = (r\vbr{v_*})^{-1} < \frac{\pi}{2}$): write $(h(v') - h(v))^2 \le 2 h(v)^2 + 2 h(v')^2$. For the $h(v)^2$ part, $\int_{\theta_*}^{\pi/2} r^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta\dd\theta \lesssim r^{\gamma_p}(r\vbr{v_*})^{2 s_p}$, which integrates against $M(v_*)$ to $\le C\vbr{v}^{\gamma_p + 2 s_p}$. For the $h(v')^2$ part, apply the regular change of variables $v \mapsto v' = \frac{v + v_*}{2} + \frac{|v - v_*|}{2}\sigma$ at fixed $(v_*, \sigma)$: its Jacobian is $\frac{1}{4}\cos^2(\theta/2) \in [\frac{1}{8}, \frac{1}{4}]$ on $\theta \in [0, \pi/2]$, $|v' - v_*| = r\cos(\theta/2) \in [\frac{1}{\sqrt{2}} r, r]$, and the polar angle $\psi$ between $v' - v_*$ and $\sigma$ equals $\frac{\theta}{2} \ge \frac{1}{2\sqrt{2}|v' - v_*|\vbr{v_*}}$. Integrating $b_p^{\mathrm{sym}}(\cos(2\psi))\sin\psi\dd\psi \lesssim \psi^{-1 - 2 s_p}\dd\psi$ over $\psi \in [\frac{1}{2\sqrt{2}|v' - v_*|\vbr{v_*}}, \frac{\pi}{4}]$ and over $v_*$ against $|v' - v_*|^{\gamma_p} M(v_*)$ yields $\le C\|h\|_{L^2_{s_p + \gamma_p/2}}^2$.
\end{itemize}
Combining both regions (and using $\vbr{v + u_0} \asymp_{U_{\max}} \vbr{v}$) gives $\trnorm{h}{M}^2 \le C_{u_0}(\mathcal{D}_0[h] + \|h\|_{L^2_{s_p + \gamma_p/2}}^2) \le 2 C_{u_0} c_w^{-1}\mathcal{D}_w[h] + C_w \|h\|_{L^2_{s_p + \gamma_p/2}}^2$. Setting $\tilde c_w := c_w / C_{u_0} > 0$, choosing $\eta := \min\!\big(\frac{\tilde c_w}{4}, \frac{2 c_K}{C_w}\big) > 0$ (so $\frac{2\eta}{\tilde c_w} \le \frac{1}{2}$), and writing
\[
\mathcal{D}_w[h] \ge \frac{1}{2}\mathcal{D}_w[h] + \frac{2\eta}{\tilde c_w}\mathcal{D}_w[h] \ge \frac{1}{2}\mathcal{D}_w[h] + \eta\trnorm{h}{M}^2 - \eta C_w \|h\|_{L^2_{s_p + \gamma_p/2}}^2
\]
inside~\eqref{eq:sec2-povzner-id} and adding~\eqref{eq:sec2-K-lower} proves~\eqref{eq:sec2-povzner-coercive} with $c_1 := \eta > 0$ and $C_1 := C_K$ (noting $4 c_K - \eta C_w \ge 2 c_K > 0$).

\medskip
\noindent\emph{Step 5: Proof of the $M^{1 - \delta}$-weighted upper bound~\eqref{eq:sec2-Mdelta-upper}.}
Set $\eta_1 := \min(\alpha_{\min}, \beta_{\mathrm{dec}} - \alpha_{\max}) > 0$. By the exact Young argument of Step~2, $|G(v'_*) e^{-\alpha X}| \le C A e^{-\frac{\eta_1}{2}(|v_*|^2 + |v'_*|^2)}$. Split the integrand of $\langle w\Qncsym(G, w^{-1} h_1), h_2\rangle$ as
\[
G(v'_*) e^{-\alpha X} h_1(v') - G(v_*) h_1(v) = G(v'_*) e^{-\alpha X}\big(h_1(v') - h_1(v)\big) + \big(G(v'_*) e^{-\alpha X} - G(v_*)\big) h_1(v) =: \mathrm{I} + \mathrm{II}.
\]
In~$\mathrm{II}$, splitting at $\theta_* := \min(\frac{\pi}{2}, \frac{1}{r\vbr{v_*}})$ (using $|G(v'_*) - G(v_*)| \le C A r\theta\, e^{-\frac{\beta_{\mathrm{dec}}}{2}|v_* - U|^2}$ and $|e^{-\alpha X} - 1| \le C r\vbr{v_*}\theta$ on $\theta \le \theta_*$, and $|G(v'_*) e^{-\alpha X}| + |G(v_*)| \le C A e^{-\frac{\eta_1}{2}|v_*|^2}$ on $\theta \ge \theta_*$) yields $|\langle \mathrm{II}, h_2\rangle| \le C A \|h_1\|_{L^2_{s_p + \gamma_p/2}}\|h_2\|_{L^2_{s_p + \gamma_p/2}}$ since $2 s_p < 1$. In~$\mathrm{I}$, split at the pre-post symmetric cutoff $\theta_{\mathrm{sym}} := \min(\frac{\pi}{2}, \frac{1}{r(\vbr{v_*} + \vbr{v'_*})})$:
\begin{itemize}
\item On $\theta \ge \theta_{\mathrm{sym}}$: whenever $r\theta(\vbr{v_*} + \vbr{v'_*}) \ge 1$, the displacement bound $|v'_* - v_*| \le \frac{1}{2} r\theta$ yields $\vbr{v'_*} \le \vbr{v_*} + \frac{1}{2} r\theta$; thus either $r\theta \ge 1$ (giving $r\theta\vbr{v_*} \ge 1$) or $r\theta < 1$ (giving $\vbr{v'_*} \le \frac{3}{2}\vbr{v_*}$ and hence $r\theta\vbr{v_*} \ge \frac{2}{5} > \frac{1}{3}$). Consequently, $\{\theta \ge \theta_{\mathrm{sym}}\}$ is contained in the $\theta$-independent sector $\{\theta \ge \min(\frac{\pi}{2}, \frac{1}{3 r\vbr{v_*}})\}$ (and symmetrically $\{\theta \ge \min(\frac{\pi}{2}, \frac{1}{3 r\vbr{v'_*}})\}$). Using $|h_1(v') - h_1(v)| \le |h_1(v')| + |h_1(v)|$, $|G(v'_*) e^{-\alpha X}| \le C A e^{-\frac{\eta_1}{2}(|v_*|^2 + |v'_*|^2)}$, pre-post involution on the $|h_1(v')|^2$ piece, and $\int_{\min(\pi/2, 1/(3 r\vbr{v_*}))}^{\pi/2} \theta^{-1 - 2 s_p}\dd\theta \lesssim (r\vbr{v_*})^{2 s_p}$, Cauchy--Schwarz bounds this region by $C A \|h_1\|_{L^2_{s_p + \gamma_p/2}}\|h_2\|_{L^2_{s_p + \gamma_p/2}}$.
\item On $\theta \le \theta_{\mathrm{sym}}$: write $h_2(v) = \frac{1}{2}(h_2(v) - h_2(v')) + \frac{1}{2}(h_2(v) + h_2(v'))$. In the first sub-piece, $|v'_* - v_*| \le \frac{1}{2\vbr{v_*}}$ and $|X| \le 3$ imply $|G(v'_*) e^{-\alpha X}| \le C A e^{-\beta_{\mathrm{dec}}|v_* - U|^2} = C' A M(v_*)^{\beta_{\mathrm{dec}}/\beta_0}$. By Gaussian-power equivalence of non-isotropic triple norms---combining the kinetic-factor comparison $J_{1, \rho}^{\Phi_{\gamma_p}}(g) \asymp J_{1, \tilde\rho}^{\Phi_0}(\vbr{v}^{\gamma_p/2} g)$ modulo $\|g\|_{L^2_{s_p + \gamma_p/2}}^2$ in~\cite[Section~2.3, p.~21, Eq.~(2.20), and Lemma~2.17]{AMUXY2012Soft} with the $J_2$ estimates~\cite[Lemmas~2.6 and~2.8]{AMUXY2012Soft} (bracketing intermediate Gaussians between fixed endpoints on compact exponent intervals)---Cauchy--Schwarz gives $\le C A \trnorm{h_1}{M^{\beta_{\mathrm{dec}}/\beta_0}}\trnorm{h_2}{M^{\beta_{\mathrm{dec}}/\beta_0}} \le C_{\beta_{\mathrm{dec}}} A \trnorm{h_1}{M}\trnorm{h_2}{M}$. (Equivalently, by~\cite[Eqs.~(2.4)--(2.5) and Lemmas~2.4--2.5]{GressmanStrain2011} at $\ell = 0$, the symmetric difference form with weight $\mu(v_*)^{1/2}\mu(v'_*)^{1/2}$ plus $\|h\|_{L^2_{s_p + \gamma_p/2}}^2$ is two-sided equivalent to $|h|_{N^{s_p, \gamma_p}}^2$; it is bounded above up to uniform positive constants by $\trnorm{h}{\mu}^2$ via $\mu(v_*)^{1/2}\mu(v'_*)^{1/2} \le \frac{1}{2}(\mu(v_*) + \mu(v'_*))$ and pre-post involution, and bounded below up to uniform positive constants by $\trnorm{h}{\mu}^2$ via Step~4 with $w = \mu^{-1/2}$ since $\mu(v_*) w(v')/w(v) = \mu(v_*)^{1/2}\mu(v'_*)^{1/2}$. Under any affine map $V = \sqrt{2\beta}(v - U)$ with $(\beta, U)$ in a compact box, the lifted paraboloid metric $d(V, V') = \sqrt{|V - V'|^2 + \frac{1}{4}(|V|^2 - |V'|^2)^2}$ and brackets scale two-sidedly by $O(1)$, and the annulus $d \asymp 1$ contributes $O(\|h\|_{L^2_{s_p + \gamma_p/2}}^2)$ since a unit lifted ball at $v$ has Euclidean volume $O(\vbr{v}^{-1})$---yielding uniform equivalence of $\trnorm{\cdot}{M^{\beta_{\mathrm{dec}}/\beta_0}}$, $\trnorm{\cdot}{M}$, and the fixed unit-Maxwellian norm $\trnorm{\cdot}{M_1}$ over~\eqref{eq:sec2-param-box}.) In the second sub-piece, symmetrizing by pre-post involution $(v, v_*) \leftrightarrow (v', v'_*)$ (under which $(h_1' - h_1)(h_2' + h_2)$ changes sign) produces
\[
\frac{1}{4}\iiint_{\theta \le \theta_{\mathrm{sym}}} \widetilde{B}_p \big(G(v'_*) e^{-\alpha X} - G(v_*) e^{\alpha X}\big)(h_1(v') - h_1(v))(h_2(v') + h_2(v))\dd\sigma\dd v_*\dd v.
\]
Since $|G(v'_*) e^{-\alpha X} - G(v_*) e^{\alpha X}| \le C A r(\vbr{v_*} + \vbr{v'_*})\theta\, e^{-\frac{\eta_1}{4}(|v_*|^2 + |v'_*|^2)}$ on $\theta \le \theta_{\mathrm{sym}}$ and $2 s_p < 1$, pre-post symmetric Cauchy--Schwarz bounds this term by $C A \|h_1\|_{L^2_{s_p + \gamma_p/2}}\|h_2\|_{L^2_{s_p + \gamma_p/2}}$.
\end{itemize}
Summing the bounds proves~\eqref{eq:sec2-Mdelta-upper}.

\medskip
\noindent\emph{Step 6: Proof of sharpness~(4) via escaping transverse wave packets.}
First fix parameters in~\eqref{eq:sec2-param-box} with $\lambda_{\mathrm{tot}} \ge \lambda_c(s_p)$ (since $\lambda_c(s_p) > 2 > 0$, $U = \bar u - u_0 \neq 0$). In the translated frame ($u_0 = 0$), choose a unit vector $n \in \Sphere^2$ with $n \perp U$, so $U_\perp(n) = U$ and $\lambda_\perp(n) = \lambda_{\mathrm{tot}} \ge \lambda_c(s_p)$. Fix $\varphi \in C^\infty_c(B_1(0))$ with $\|\varphi\|_{L^2(\R^3)} = 1$. For $R \ge 4$, set $L := \sqrt{R}$ and define the escaping transverse bump
\[
h_R(v) := L^{-3/2} \varphi\!\left(\frac{v - R n}{L}\right) \in C^\infty_c(S_R), \qquad S_R := B_L(R n),
\]
which obeys $\|h_R\|_{L^2(\R^3)} = 1$ and $\|\nabla_v h_R\|_{L^\infty(\R^3)} \le C_\varphi L^{-5/2}$. Since $|v + u_0| = (1 + o(1)) R$ and $\hat v = n + O(R^{-1/2})$ uniformly on $S_R$ as $R \to \infty$, we have
\[
\trnorm{h_R}{M}^2 \ge \int_{\R^3} \vbr{v + u_0}^{\gamma_p + 2 s_p} |h_R(v)|^2 \dd v = \big(1 + o(1)\big) R^{\gamma_p + 2 s_p},
\]
and by the uniform directional symbol limit~\eqref{eq:sec2-K-limit} proved in Step~3,
\[
\int_{\R^3} \mathcal{K}_w(v)\, h_R(v)^2 \dd v = \big(\mathcal{S}_0 + o(1)\big) R^{\gamma_p + 2 s_p},
\qquad
\mathcal{S}_0 := \pi\kappa_p\bar\rho\,\sigma^{s_p}\frac{\Gamma(1 - s_p)}{s_p}\,\hypF{-s_p}{1}{\frac{\lambda_{\mathrm{tot}}^2}{4}} \le 0,
\]
with $\mathcal{S}_0 < 0$ when $\lambda_{\mathrm{tot}} > \lambda_c(s_p)$ and $\mathcal{S}_0 = 0$ when $\lambda_{\mathrm{tot}} = \lambda_c(s_p)$ (Lemma~\ref{lem:kummer-threshold}(1)). To bound the Dirichlet form $\mathcal{D}_w[h_R]$, observe that $h_R(v') - h_R(v) = 0$ whenever $v, v' \notin S_R$, so the mean-value theorem gives
\[
\big|h_R(v') - h_R(v)\big|^2 \le C_\varphi L^{-5} |d|^2 \big(\mathbf{1}_{S_R}(v) + \mathbf{1}_{S_R}(v')\big) \qquad \forall\, v, v' \in \R^3.
\]
Applying the pre-post involution $(v, v_*, \sigma) \mapsto (v', v'_*, \hat z)$ to the $\mathbf{1}_{S_R}(v')$ piece (which preserves $|d|$ and $\widetilde{B}_p$, and maps $M(v_*) e^{E_1}$ to $M(v_*) e^{E_2}$) and inserting the global Gaussian bound~\eqref{eq:sec2-global-gauss} ($M(v_*)(e^{E_1} + e^{E_2}) \le C e^{-\frac{\eta_0}{4}|v_*|^2 - \frac{\eta_0}{8}|d|^2}$) yields
\[
\mathcal{D}_w[h_R] \le C C_\varphi L^{-5} \int_{S_R} \int_{\R^3} e^{-\frac{\eta_0}{4}|v_*|^2} r^{\gamma_p} \left(\int_0^{\pi/2} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta\, |d|^2 e^{-\frac{\eta_0}{8}|d|^2} \dd\theta\right) \dd v_*\dd v.
\]
Splitting the $\theta$-integral at $\theta_0 := \min(\frac{\pi}{2}, r^{-1})$ (using $|d|^2 \le r^2\theta^2$ on $\theta \le \theta_0$ and $|d|^2 e^{-\frac{\eta_0}{8}|d|^2} \le C_{\eta_0}$ on $\theta > \theta_0$) bounds the inner angular integral by $C r^{2 s_p}$; integrating $r^{\gamma_p + 2 s_p}$ against $e^{-\frac{\eta_0}{4}|v_*|^2}$ gives $\le C\vbr{v}^{\gamma_p + 2 s_p} \lesssim R^{\gamma_p + 2 s_p}$ on $S_R$, and integrating over $|S_R| = \frac{4\pi}{3} L^3$ gives
\[
\mathcal{D}_w[h_R] \le C' L^{-2} R^{\gamma_p + 2 s_p} = C' R^{\gamma_p + 2 s_p - 1} = o\big(R^{\gamma_p + 2 s_p}\big) \qquad (R \to \infty).
\]
Combining with~\eqref{eq:sec2-povzner-id} yields $\langle \mathcal{L}_{1, w} h_R, h_R\rangle_{L^2} = (\mathcal{S}_0 + o(1)) R^{\gamma_p + 2 s_p}$. Since $\gamma_p + 2 s_p = 1 - \frac{2}{p} > 0$ and $\mathcal{S}_0 \le 0 < c_1$, for sufficiently large $R$ we have $\langle \mathcal{L}_{1, w} h_R, h_R\rangle_{L^2} < c_1 \trnorm{h_R}{M}^2 - C_1 \|h_R\|_{L^2}^2$ (and $\langle \mathcal{L}_{1, w} h_R, h_R\rangle_{L^2} \to -\infty$ whenever $\mathcal{S}_0 < 0$). Finally, for a classical Euler profile obeying~(H1)--(H2) with $\Lambda_{\bar u} \ge \lambda_c(1/p)$ where the supremum may be unattained, given any $c_1 > 0, C_1 \ge 0$ pick a point $(t_*, x_*) \in [0, \tau] \times \R^3$ with $\lambda_{\mathrm{tot}}(t_*, x_*)$ close enough to $\Lambda_{\bar u}$ that the corresponding transverse symbol obeys $\mathcal{S}_0(t_*, x_*) < \frac{1}{2} c_1$ (by continuity of $\hypF{-s_p}{1}{\cdot}$ and boundedness of $\bar\rho, \sigma$); sending $R \to \infty$ at $(t_*, x_*)$ then violates~\eqref{eq:thm11-coercivity}.
\end{proof}

\begin{remark}[Polynomial-times-exponential weights $W_\ell w_{\alpha, u_0}$]\label{rem:poly-weight-coercivity}
All statements of Proposition~\ref{prop:kummer-coercivity}, Proposition~\ref{prop:I2-compact}, and Proposition~\ref{prop:vel-commutators}(1) extend verbatim when the pure exponential weight $w_{\alpha, u_0}(v) = e^{\alpha |v - u_0|^2}$ is replaced by the polynomial-times-exponential weight $\widetilde w_{\alpha, \ell, u_0}(v) := W_\ell(v) w_{\alpha, u_0}(v)$ with $W_\ell(v) := \vbr{v - u_0}^\ell$ for any fixed $\ell \ge 0$ (in particular $\ell = 3$ in Section~\ref{sec:semiclassical-closure}), with the \emph{exact same} sharp Kummer threshold $\lambda_c(s_p)$. Indeed, in the translated frame ($u_0 = 0$), $|v'|^2 \le |v|^2 + |v_*|^2$ and $|v|^2 \le |v'|^2 + |v'_*|^2$ give $\frac{\vbr{v'}}{\vbr{v}} \le 1 + \vbr{v_*}$ and $\frac{\vbr{v}}{\vbr{v'}} \le 1 + \vbr{v'_*}$, which are absorbed by tightening $\frac{\eta_0}{2}$ to $\frac{\eta_0}{4}$ in~\eqref{eq:sec2-global-gauss}; on $\theta \le \theta_* = \min(\frac{\pi}{2}, \frac{1}{r\vbr{v_*}})$, $|v' - v| \le \frac{1}{2} r\theta \le \frac{1}{2}$ implies $|X| \le \frac{1}{4} + |v| \le \frac{3}{4}\vbr{v}^2$ for every $v \in \R^3$ (so $\frac{\vbr{v'}}{\vbr{v}} \ge \frac{1}{2}$ uniformly), whence $\ln\frac{\vbr{v'}}{\vbr{v}} = \frac{1}{2}\ln(1 + \frac{X}{\vbr{v}^2}) = \frac{X}{2\vbr{v}^2} + O(X^2 \vbr{v}^{-4})$ preserves the azimuthal cancellation and the $O((r^2 \vbr{v_*}^2 + r\vbr{v_*})\theta^2)$ bound of Step~2 (including at small $r$); and at fixed $(v_*, y = |v|\theta)$ as $|v| \to \infty$, $\frac{\vbr{v'}}{\vbr{v}} \to 1$, leaving the exact Kummer--Povzner limit~\eqref{eq:sec2-K-limit} identically unchanged. Likewise, in Proposition~\ref{prop:I2-compact}, $e^{\frac{c_2}{2}|v - u_0|^2} W_\ell(v) \le C_\ell e^{c_2 |v - u_0|^2}$ yields $\|e^{\frac{c_2}{2}|v - u_0|^2} W_\ell \partial_v^\beta(w_{\alpha, u_0}\Qncsym(w_{\alpha, u_0}^{-1} h, G))\|_{L^2} \le C_{\ell, |\beta|}(\sum_{|\gamma| \le |\beta| + 1} A_{|\gamma|})\sum_{\beta' \le \beta}\|e^{-\frac{c_2}{2}|v - u_0|^2} W_\ell \partial_v^{\beta'} h\|_{L^2}$ directly from~\eqref{eq:sec2-K2-deriv-bound} (so pairing against $W_\ell g$ yields $e^{-\frac{c_2}{2}|v - u_0|^2}$ on both factors), and in Proposition~\ref{prop:vel-commutators}(1) (observing the exact algebraic identity $W_\ell \mathcal{L}_{1, w}(\partial_v^\beta h) = \mathcal{L}_{1, \widetilde w}(W_\ell \partial_v^\beta h)$, and noting that positive-order $v$-derivatives at fixed $d$ of $W_\ell(v)/W_\ell(v + d)$ are bounded by $C_\ell \min(1, |d|)\, W_\ell(v)/W_\ell(v + d)$ by bounded positive derivatives of $\log W_\ell$ and the mean-value theorem, covering commutators of $\mathcal{L}_{1, \widetilde w}$ as well), inserting $W_\ell(v) / W_\ell(v') \le (1 + \vbr{v'_*})^\ell$ (and $W_\ell(v) / W_\ell(v_\tau) \le C_\ell$ on $\theta \le \theta_\eta$ since $|v - v_\tau| \le \frac{1}{2}r\theta \le \frac{1}{2}$) gives
\begin{equation}\label{eq:sec2-L1w-comm-poly}
\begin{aligned}
\Big|\big\langle W_\ell [\partial_v^\beta, \mathcal{L}_{1, w}] h,\, W_\ell g \big\rangle_{L^2(\R^3_v)}\Big|
&\le \delta \sum_{|\beta'| = |\beta|} \|W_\ell \partial_v^{\beta'} h\|_{L^2_{s_p + \gamma_p/2}} \|W_\ell g\|_{L^2_{s_p + \gamma_p/2}} \\
&\quad + C_{\delta, \ell, |\beta|} \sum_{|\beta'| \le |\beta| - 1} \|W_\ell \partial_v^{\beta'} h\|_{L^2_{s_p + \gamma_p/2}} \|W_\ell g\|_{L^2_{s_p + \gamma_p/2}}.
\end{aligned}
\end{equation}
\end{remark}

\subsection{Exponential decay of the second linearized operator}\label{subsec:second-linearized}

We next show that for any Gaussian-decaying profile $G$ with decay rate $\beta_{\mathrm{dec}} > \alpha$ (covering $G = M$, $G = \partial_x^{\alpha_1} M$, and every Hilbert profile $G = \partial_x^{\alpha_1} F_n$), the star-first operator $h \mapsto w_{\alpha, u_0}\Qncsym(w_{\alpha, u_0}^{-1} h, G)$ is an exponentially decaying integral operator mapping $H^k(\R^3_v) \to H^k(\R^3_v)$ with \emph{no} fractional-derivative loss and requiring no velocity-variation threshold.

\begin{proposition}[Exact $I_2$ exponent identity and exponential decay]\label{prop:I2-compact}
Fix $p > 2$, compact parameter bounds~\eqref{eq:sec2-param-box}, and a decay rate $\beta_{\mathrm{dec}} \in (\alpha_{\max}, \beta_{\max}]$ with $\eta_1 := \min(\alpha_{\min}, \beta_{\mathrm{dec}} - \alpha_{\max}) > 0$. Set $c_2 := \frac{\eta_1}{60} > 0$. Suppose $G \in C^\infty(\R^3_v)$ obeys $|\partial_v^\gamma G(v)| \le A_{|\gamma|} e^{-\beta_{\mathrm{dec}} |v - \bar u|^2}$ for all $\gamma \in \N_0^3$. Then for every multi-index $\beta \in \N_0^3$ and every $h \in \mathcal{S}(\R^3_v)$,
\begin{equation}\label{eq:sec2-K2-deriv-bound}
\big\|e^{c_2 |v - u_0|^2} \partial_v^\beta \big(w_{\alpha, u_0}\Qncsym(w_{\alpha, u_0}^{-1} h, G)\big)\big\|_{L^2(\R^3_v)} \le C_{2, |\beta|} \left(\sum_{|\gamma| \le |\beta| + 1} A_{|\gamma|}\right) \sum_{\beta' \le \beta} \big\|e^{-c_2 |v - u_0|^2} \partial_v^{\beta'} h\big\|_{L^2(\R^3_v)},
\end{equation}
where $C_{2, |\beta|}$ depends only on $(p, |\beta|, \beta_{\mathrm{dec}})$ and~\eqref{eq:sec2-param-box}. In particular, choosing any strict interior decay rate $\beta_{\mathrm{dec}} \in (\alpha_{\max}, \beta_{\min})$ (for example $\beta_{\mathrm{dec}} := \frac{1}{2}(\alpha_{\max} + \beta_{\min})$) so that all velocity derivatives of $M$ (and of $F_n$ once the Hilbert loss $\delta > 0$ obeys $(1 - \delta)\beta_{\min} > \beta_{\mathrm{dec}}$) satisfy the Gaussian envelope with slack, both $h \mapsto \mu_M^{-1/2}\Qncsym(\mu_M^{1/2} h, M)$ and $h \mapsto \mu_M^{-1/2}\Qncsym(\mu_M^{1/2} h, F_n)$ are bounded from $H^k(\R^3_v) \to H^k(\R^3_v)$ without triple-norm loss, and for all $h, g \in L^2(\R^3_v)$,
\begin{equation}\label{eq:sec2-I2-pairing}
\big|\langle w_{\alpha, u_0}\Qncsym(w_{\alpha, u_0}^{-1} h, G),\, g \rangle_{L^2(\R^3_v)}\big| \le C_2 (A_0 + A_1)\big\|e^{-c_2 |v - u_0|^2} h\big\|_{L^2(\R^3_v)} \big\|e^{-c_2 |v - u_0|^2} g\big\|_{L^2(\R^3_v)}.
\end{equation}
\end{proposition}

\begin{proof}
Shift $v \mapsto v + u_0$, $v_* \mapsto v_* + u_0$ and put $U := \bar u - u_0$, so $w(v) = e^{\alpha |v|^2}$ and $|\partial_v^\gamma G(v)| \le A_{|\gamma|} e^{-\beta_{\mathrm{dec}} |v - U|^2}$. Write $\mathcal{K}_{2, G} h := w\Qncsym(w^{-1} h, G)$:
\begin{align*}
(\mathcal{K}_{2, G} h)(v) = \int_{\R^3}\int_0^{\pi/2}\int_{\Sphere^1_{\hat z}} &|v - v_*|^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \\
&\times w(v)\Big(w(v'_*)^{-1} h(v'_*) G(v') - w(v_*)^{-1} h(v_*) G(v)\Big)\dd\omega\dd\theta\dd v_*.
\end{align*}
At each fixed $v \in \R^3$ and $\theta \in (0, \pi/2]$, change variables $(v_*, \omega) \mapsto (v'_*, \nu)$ in the gain term (regularizing by $\theta \ge \eps$ and letting $\eps \downarrow 0$ once absolute convergence is verified): putting $u := v_* - v$ and $u_* := v'_* - v = \cos\frac{\theta}{2}(\cos\frac{\theta}{2}\, u - \sin\frac{\theta}{2}\,|u|\,\omega)$, we have $|u_*| = |u|\cos\frac{\theta}{2}$, $(v' - v) \perp u_*$, and
\[
d := v' - v = u - u_* = |u_*|\tan\frac{\theta}{2}\,\nu, \qquad \nu := \sin\frac{\theta}{2}\,\hat u + \cos\frac{\theta}{2}\,\omega \in \Sphere^1_{\hat u_*}.
\]
The angular map $(\hat u, \omega) \mapsto (\hat u_*, \nu)$ is the geodesic rotation of angle $\theta/2$ on the unit tangent bundle $T^1 \Sphere^2 \cong \mathrm{SO}(3)$ and preserves $\dd\hat u\dd\omega$ with unit Jacobian, while radial dilation gives $\dd u = \cos^{-3}(\theta/2)\dd u_*$ and $|v - v_*|^{\gamma_p} = \cos^{-\gamma_p}(\theta/2)|v - v'_*|^{\gamma_p}$. Renaming $v'_* \mapsto v_*$, shifting $v_* = v + u$ (so $u$, $\hat u$, and $d = |u|\tan(\theta/2)\,\nu$ are independent of $v$, while $|v|^2 - |v + u|^2 = -(2 v \cdot u + |u|^2)$), and combining gain and loss terms yields
\begin{equation}\label{eq:sec2-K2-rep}
\begin{aligned}
(\mathcal{K}_{2, G} h)(v) = \int_{\R^3} |u|^{\gamma_p} &\int_0^{\pi/2} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \int_{\Sphere^1_{\hat u}} e^{-\alpha(2 v \cdot u + |u|^2)} \\
&\times \Big(\cos^{-3 - \gamma_p}\frac{\theta}{2}\, G(v + d) - G(v)\Big) h(v + u)\dd\nu\dd\theta\dd u.
\end{aligned}
\end{equation}
Differentiating~\eqref{eq:sec2-K2-rep} in $v$ under the integral sign acts only on $e^{-\alpha(2 v \cdot u + |u|^2)}$ (producing $(-2\alpha u)^{\beta_1}$ with no polynomial growth in $v$), on $G(v + d) - G(v)$, and on $h(v + u)$:
\begin{equation}\label{eq:sec2-K2-diff}
\partial_v^\beta (\mathcal{K}_{2, G} h)(v) = \sum_{\beta_1 + \beta_2 + \beta_3 = \beta} \binom{\beta}{\beta_1, \beta_2, \beta_3} \int_{\R^3} |v - v_*|^{\gamma_p} K_{\beta_1, \beta_2}(v, v_*)\, (\partial_v^{\beta_3} h)(v_*)\dd v_*,
\end{equation}
where, returning to $v_* = v + u$ and setting $G_{\beta_2} := \partial_v^{\beta_2} G$,
\begin{align*}
K_{\beta_1, \beta_2}(v, v_*) := \big(-2\alpha(v_* - v)\big)^{\beta_1} &e^{\alpha(|v|^2 - |v_*|^2)} \int_0^{\pi/2} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \\
&\times \int_{\Sphere^1_{\widehat{v_* - v}}} \Big(\cos^{-3 - \gamma_p}\frac{\theta}{2}\, G_{\beta_2}(v + d) - G_{\beta_2}(v)\Big)\dd\nu\dd\theta.
\end{align*}
Write
\[
\cos^{-3 - \gamma_p}\frac{\theta}{2}\, G_{\beta_2}(v + d) - G_{\beta_2}(v) = \Big(\cos^{-3 - \gamma_p}\frac{\theta}{2} - 1\Big) G_{\beta_2}(v + d) + \int_0^1 d \cdot (\nabla G_{\beta_2})(v + \tau d)\dd\tau.
\]
Because $d \perp (v_* - v)$, we have $v \cdot d = v_* \cdot d$ and therefore the exact exponent identity
\[
|v + \tau d|^2 - |v|^2 = 2\tau(v \cdot d) + \tau^2|d|^2 = 2\tau(v_* \cdot d) + \tau^2|d|^2 = |v_* + \tau d|^2 - |v_*|^2 \qquad \forall\,\tau \in [0, 1]
\]
(which at $\tau = 1$ is $\alpha|v|^2 - \beta_{\mathrm{dec}}|v'|^2 - \alpha|v'_*|^2 = -(\beta_{\mathrm{dec}} - \alpha)|v'|^2 - \alpha|v_*|^2$ in the original variables). Consequently, for every $\tau \in [0, 1]$,
\begin{align*}
\alpha(|v|^2 - |v_*|^2) - \beta_{\mathrm{dec}}|v + \tau d - U|^2
&= \big(\alpha |v + \tau d|^2 - \beta_{\mathrm{dec}} |v + \tau d - U|^2\big) - \alpha |v_* + \tau d|^2 \\
&\le -\frac{\beta_{\mathrm{dec}} - \alpha}{2}|v + \tau d|^2 - \alpha |v_* + \tau d|^2 + C \\
&\le -\frac{\eta_1}{2}\big(|v + \tau d|^2 + |v_* + \tau d|^2\big) + C.
\end{align*}
Since $\theta \in [0, \pi/2]$ gives $|d| = |v - v_*|\tan(\theta/2) \le |v - v_*|$ and $|v - v_*|^2 = |(v + \tau d) - (v_* + \tau d)|^2 \le 2(|v + \tau d|^2 + |v_* + \tau d|^2)$, we obtain $|\tau d|^2 \le 2(|v + \tau d|^2 + |v_* + \tau d|^2)$ and hence
\begin{align*}
|v|^2 + |v_*|^2
&\le 2\big(|v + \tau d|^2 + |v_* + \tau d|^2\big) + 4|\tau d|^2 \\
&\le 10\big(|v + \tau d|^2 + |v_* + \tau d|^2\big) \qquad \forall\,\tau \in [0, 1].
\end{align*}
Therefore $\alpha(|v|^2 - |v_*|^2) - \beta_{\mathrm{dec}}|v + \tau d - U|^2 \le -\frac{\eta_1}{20}(|v|^2 + |v_*|^2) + C$ uniformly in $\tau \in [0, 1]$, $\theta \in (0, \pi/2]$, and $\nu \in \Sphere^1_{\widehat{v_* - v}}$. Absorbing $|v_* - v|^{|\beta_1|}$ and $|d| \le |v - v_*|\theta$ into tightening $\frac{\eta_1}{20}$ to $\frac{\eta_1}{30}$, and using $|\cos^{-3 - \gamma_p}(\theta/2) - 1| \lesssim \theta^2$ together with $\int_0^{\pi/2}\theta\, b_p^{\mathrm{sym}}(\cos\theta)\sin\theta\dd\theta \lesssim \int_0^{\pi/2} \theta^{-2 s_p}\dd\theta < \infty$ ($s_p < \frac{1}{2}$), gives
\[
\big|K_{\beta_1, \beta_2}(v, v_*)\big| \le C_{|\beta_1| + |\beta_2|} (A_{|\beta_2|} + A_{|\beta_2| + 1})\, e^{-\frac{\eta_1}{30}(|v|^2 + |v_*|^2)} \qquad \forall\, v, v_* \in \R^3.
\]
With $c_2 = \frac{\eta_1}{60}$ and $\gamma_p > -1 > -3$, Schur's test applied to~\eqref{eq:sec2-K2-diff} proves~\eqref{eq:sec2-K2-deriv-bound}, and~\eqref{eq:sec2-I2-pairing} follows by Cauchy--Schwarz.
\end{proof}

\subsection{Velocity-derivative commutators on $h$ and $f_\perp$}\label{subsec:vel-commutators}

Let $M_1(V) := (2\pi)^{-3/2} e^{-|V|^2/2}$ be the unit Maxwellian, with linearized and bilinear operators $L_{1, p}\tilde g := -M_1^{-1/2}\Qncsym(M_1, M_1^{1/2}\tilde g)$, $L_{2, p}\tilde g := -M_1^{-1/2}\Qncsym(M_1^{1/2}\tilde g, M_1)$, $L_p := L_{1, p} + L_{2, p}$, $\Gamma_p(\tilde g_1, \tilde g_2) := M_1^{-1/2}\Qncsym(M_1^{1/2}\tilde g_1, M_1^{1/2}\tilde g_2)$, orthogonal projection $P$ onto $\ker L_p$, and AMUXY non-isotropic norm~\cite{AMUXY2012Soft}
\begin{align*}
|||\tilde g|||_{\Phi_{\gamma_p}}^2 := \iiint \widetilde{B}_p(|V - V_*|, \cos\theta)&\Big(M_1(V_*)\big(\tilde g(V') - \tilde g(V)\big)^2 \\
&+ \tilde g(V_*)^2\big(M_1(V')^{1/2} - M_1(V)^{1/2}\big)^2\Big)\dd\sigma\dd V_*\dd V.
\end{align*}
For a local Maxwellian $M = M[\bar\rho, \bar u, \bar T]$, define the unitary rescaling $(\mathcal{T}_M g)(V) := \bar T^{3/4} g(\bar u + \sqrt{\bar T}\, V)$ and $\Gamma_M(g_1, g_2) := M^{-1/2}\Qncsym(M^{1/2} g_1, M^{1/2} g_2)$.

\begin{proposition}[Momentum-conservation velocity commutators and local-Maxwellian rescaling]\label{prop:vel-commutators}
Fix $p > 2$ and compact parameter bounds~\eqref{eq:sec2-param-box}.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Velocity-derivative commutator for $\mathcal{L}_{1, w}$ (in particular $L_h^{(1)}$):} For every multi-index $\beta \in \N_0^3$ with $|\beta| \ge 1$, every $\delta > 0$, and all $h, g \in \mathcal{S}(\R^3_v)$,
\begin{equation}\label{eq:sec2-L1w-comm}
\begin{aligned}
\Big|\big\langle [\partial_v^\beta,\, \mathcal{L}_{1, w}] h,\, g \big\rangle_{L^2(\R^3_v)}\Big|
&\le \delta \sum_{|\beta'| = |\beta|} \|\partial_v^{\beta'} h\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)} \|g\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)} \\
&\quad + C_{\delta, |\beta|} \sum_{|\beta'| \le |\beta| - 1} \|\partial_v^{\beta'} h\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)} \|g\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)},
\end{aligned}
\end{equation}
where $C_{\delta, |\beta|}$ depends only on $(p, \delta, |\beta|)$ and~\eqref{eq:sec2-param-box}. The same estimate holds with $M$ in $\mathcal{L}_{1, w}$ replaced by any $G \in C^\infty(\R^3_v)$ satisfying $|\partial_v^\gamma G(v)| \le A_{|\gamma|} e^{-\beta_{\mathrm{dec}}|v - \bar u|^2}$ with $\beta_{\mathrm{dec}} \in (\alpha_{\max}, \beta_{\max}]$, where $C_{\delta, |\beta|}$ depends in addition on the Gaussian envelopes $(A_0, \dots, A_{|\beta| + 1})$ and the gap $\beta_{\mathrm{dec}} - \alpha_{\max} > 0$.
\item \emph{Compact-ball derivative interpolation:} For every multi-index $\beta \in \N_0^3$ with $|\beta| \ge 1$, every fixed $c_2 > 0$, every $R_0 \ge 1$, every $\delta > 0$, and every $h \in \mathcal{S}(\R^3_v)$,
\begin{equation}\label{eq:sec2-compact-interp}
\|\mathbf{1}_{|v - u_0| \le R_0} \partial_v^\beta h\|_{L^2(\R^3_v)}^2 + \|e^{-c_2 |v - u_0|^2} \partial_v^\beta h\|_{L^2(\R^3_v)}^2 \le \delta \|\partial_v^\beta h\|_{H^{s_p}_{\gamma_p/2}(\R^3_v)}^2 + C_{\delta, R_0, c_2} \sum_{|\beta'| = |\beta| - 1} \|\partial_v^{\beta'} h\|_{L^2(\R^3_v)}^2.
\end{equation}
\item \emph{Exact local-Maxwellian rescaling and $f_\perp$-commutators:} For every local Maxwellian $M = M[\bar\rho, \bar u, \bar T]$,
\begin{equation}\label{eq:sec2-TM-identities}
\begin{gathered}
\mathcal{T}_M \circ L_{j, M} = \bar\rho\,\bar T^{\gamma_p/2}\, L_{j, p} \circ \mathcal{T}_M \quad (j = 1, 2), \qquad
\mathcal{T}_M \circ \PM = P \circ \mathcal{T}_M, \\
\mathcal{T}_M \circ \Gamma_M(g_1, g_2) = \bar\rho^{1/2}\,\bar T^{\gamma_p/2}\,\Gamma_p(\mathcal{T}_M g_1, \mathcal{T}_M g_2), \qquad
\mathcal{T}_M \circ \partial_v^\beta = \bar T^{-|\beta|/2} \partial_V^\beta \circ \mathcal{T}_M.
\end{gathered}
\end{equation}
Moreover, uniformly over~\eqref{eq:sec2-param-box} (with no smallness assumption on $(\bar\rho, \bar u, \bar T)$), the local triple norm $\trnorm{g}{M}^2$ in~\eqref{eq:triple-norm-def} is two-sided equivalent to the rescaled AMUXY norm $\bar\rho\bar T^{\gamma_p/2}|||\mathcal{T}_M g|||_{\Phi_{\gamma_p}}^2$ and to the fixed unit-Maxwellian norm $\trnorm{g}{M_1}^2$, and there exist $c_M, C_M > 0$ such that for all $g \in \mathcal{S}(\R^3_v)$, $g_\perp := (\IM - \PM) g$, $|\beta| \ge 1$, and $\delta > 0$:
\begin{align}
\langle L_M g, g \rangle_{L^2(\R^3_v)} &\ge c_M \trnorm{g_\perp}{M}^2, \qquad
\|g\|_{H^{s_p}_{\gamma_p/2}(\R^3_v)}^2 + \|g\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)}^2 \le C_M \trnorm{g}{M}^2, \label{eq:sec2-LM-gap} \\
\big|\langle [\partial_v^\beta, L_M] g,\, \partial_v^\beta g \rangle_{L^2(\R^3_v)}\big| &\le \delta \sum_{|\beta'| = |\beta|} \trnorm{\partial_v^{\beta'} g}{M}^2 + C_{\delta, |\beta|} \sum_{|\beta'| \le |\beta| - 1} \trnorm{\partial_v^{\beta'} g}{M}^2. \label{eq:sec2-LM-comm}
\end{align}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Proof of~(1).}
Translate $v \mapsto v + u_0$, $v_* \mapsto v_* + u_0$ and set $U := \bar u - u_0$. Substituting $v_* = v - u$ ($u \in \R^3$) into $(\mathcal{L}_{1, w} h)(v)$ gives
\[
(\mathcal{L}_{1, w} h)(v) = -\int_{\R^3}\int_{\Sphere^2} \widetilde{B}_p(|u|, \cos\theta)\Big(M(v - d_*)\, e^{-\alpha(2 v \cdot d + |d|^2)} h(v + d) - M(v - u)\, h(v)\Big)\dd\sigma\dd u,
\]
where $d = -\frac{u}{2} + \frac{|u|}{2}\sigma$ and $d_* := u + d = \frac{u}{2} + \frac{|u|}{2}\sigma$ are independent of $v$, and $\widetilde{B}_p(|u|, \cos\theta)$ is independent of $v$. Because $X = 2 v \cdot d + |d|^2$ is linear in $v$ ($\nabla_v X = 2 d$, $\nabla_v^2 X \equiv 0$), we have $\partial_v^{\beta_2}(e^{-\alpha X}) = (-2\alpha d)^{\beta_2} e^{-\alpha X}$ with zero polynomial $v$-growth. Applying $\partial_v^\beta$ via Leibniz's rule yields
\[
[\partial_v^\beta,\, \mathcal{L}_{1, w}] h = -\sum_{\substack{\beta_1 + \beta_2 + \beta_3 = \beta \\ \beta_3 < \beta}} \binom{\beta}{\beta_1, \beta_2, \beta_3} \mathcal{C}_{\beta_1, \beta_2, \beta_3}(h),
\]
where, setting $M_{\beta_1} := \partial_v^{\beta_1} M$ and $u_3 := \partial_v^{\beta_3} h$ (note $|\beta_3| \le |\beta| - 1$):
\begin{itemize}
\item \emph{Case A ($\beta_2 \neq 0$):} The loss term vanishes since $\partial_v^{\beta_2}(1) = 0$, leaving
\[
\langle \mathcal{C}_{\beta_1, \beta_2, \beta_3}(h),\, g \rangle_{L^2} = \iiint \widetilde{B}_p(|v - v_*|, \cos\theta)\, M_{\beta_1}(v'_*)\, (-2\alpha d)^{\beta_2} e^{-\alpha X} u_3(v') g(v)\dd\sigma\dd v_*\dd v.
\]
By~\eqref{eq:sec2-global-gauss}, $|M_{\beta_1}(v'_*) e^{-\alpha X}| \le C e^{-\frac{\eta_0}{4}(|v_*|^2 + |v'_*|^2)}$. Since $|d| = |v'_* - v_*| \le |v_*| + |v'_*|$ and $|d| = r\sin(\theta/2) \le r\theta$, splitting at $|d| \le 1$ versus $|d| > 1$ yields $|M_{\beta_1}(v'_*) (-2\alpha d)^{\beta_2} e^{-\alpha X}| \le C\min(1, r\theta)\, e^{-\frac{\eta_0}{8}(|v_*|^2 + |v'_*|^2)}$. Because this weight is pre-post symmetric, Cauchy--Schwarz and the angular bound $\int_0^{\pi/2} r^{\gamma_p}\theta^{-1 - 2 s_p}\min(1, r\theta)\dd\theta \lesssim r^{\gamma_p + 2 s_p}$ ($2 s_p < 1$) bound Case~A by $C \|u_3\|_{L^2_{s_p + \gamma_p/2}} \|g\|_{L^2_{s_p + \gamma_p/2}}$.

\item \emph{Case B ($\beta_2 = 0$, $\beta_1 \neq 0$):} Write
\begin{align*}
M_{\beta_1}(v'_*) e^{-\alpha X} u_3(v') - M_{\beta_1}(v_*) u_3(v)
&= M_{\beta_1}(v'_*) e^{-\alpha X}\big(u_3(v') - u_3(v)\big) \\
&\quad + \big(M_{\beta_1}(v'_*) e^{-\alpha X} - M_{\beta_1}(v_*)\big) u_3(v).
\end{align*}
In the second term, splitting at $\theta_* := \min(\frac{\pi}{2}, \frac{1}{r\vbr{v_*}})$ (using $|M_{\beta_1}(v'_*) e^{-\alpha X} - M_{\beta_1}(v_*)| \lesssim r\vbr{v_*}\theta\, e^{-\frac{\eta_0}{4}|v_*|^2}$ on $\theta \le \theta_*$ and $\lesssim e^{-\frac{\eta_0}{4}|v_*|^2}$ on $\theta \ge \theta_*$) and integrating against $r^{\gamma_p}\theta^{-1 - 2 s_p}$ ($2 s_p < 1$) gives $C \|u_3\|_{L^2_{s_p + \gamma_p/2}}\|g\|_{L^2_{s_p + \gamma_p/2}}$.

In the first term, fix $\eta \in (0, 1]$ and introduce the pre-post symmetric cutoff $\theta_\eta := \min\!\big(\frac{\pi}{2}, \frac{\eta}{r(\vbr{v_*} + \vbr{v'_*})}\big)$:
\begin{itemize}
\item On $\theta \ge \theta_\eta$: whenever $r\theta(\vbr{v_*} + \vbr{v'_*}) \ge \eta$ with $\eta \in (0, 1]$, the bound $\vbr{v'_*} \le \vbr{v_*} + \frac{1}{2} r\theta$ implies either $r\theta \ge \eta$ (so $r\theta\vbr{v_*} \ge \eta$) or $r\theta < \eta \le 1$ (so $\vbr{v'_*} \le \frac{3}{2}\vbr{v_*}$ and hence $r\theta\vbr{v_*} \ge \frac{2}{5}\eta > \frac{\eta}{3}$). Thus $\{\theta \ge \theta_\eta\}$ is contained in the $\theta$-independent sector $\{\theta \ge \min(\frac{\pi}{2}, \frac{\eta}{3 r\vbr{v_*}})\}$ (and symmetrically $\{\theta \ge \min(\frac{\pi}{2}, \frac{\eta}{3 r\vbr{v'_*}})\}$). Using $|u_3(v') - u_3(v)| \le |u_3(v')| + |u_3(v)|$, $|M_{\beta_1}(v'_*) e^{-\alpha X}| \le C e^{-\frac{\eta_0}{4}(|v_*|^2 + |v'_*|^2)}$, pre-post involution on the $|u_3(v')|^2$ piece, and
\[
\int_{\min(\pi/2,\, \eta/(3 r\vbr{v_*}))}^{\pi/2}\theta^{-1 - 2 s_p}\dd\theta \lesssim \eta^{-2 s_p} r^{2 s_p}\vbr{v_*}^{2 s_p},
\]
Cauchy--Schwarz yields a bound of $C\eta^{-2 s_p}\|u_3\|_{L^2_{s_p + \gamma_p/2}}\|g\|_{L^2_{s_p + \gamma_p/2}}$.
\item On $\theta \le \theta_\eta$: write $u_3(v') - u_3(v) = \int_0^1 (v' - v)\cdot (\nabla_v u_3)(v_\tau)\dd\tau$ with $v_\tau := v + \tau(v' - v)$ and $|v' - v| \le \frac{1}{2} r\theta$. By Cauchy--Schwarz,
\[
\left|\iiint_{\theta \le \theta_\eta} \widetilde{B}_p M_{\beta_1}(v'_*) e^{-\alpha X}\big(u_3(v') - u_3(v)\big) g(v)\right| \le C \left(\int_0^1 I_\tau[u_3]\dd\tau\right)^{1/2} \left(J[g]\right)^{1/2},
\]
where
\begin{align*}
J[g] &:= \iiint_{\theta \le \theta_\eta} \widetilde{B}_p\,(r\theta)\, e^{-\frac{\eta_0}{4}|v_*|^2}|g(v)|^2\dd\sigma\dd v_*\dd v, \\
I_\tau[u_3] &:= \iiint_{\theta \le \theta_\eta} \widetilde{B}_p\,(r\theta)\, e^{-\frac{\eta_0}{4}|v_*|^2}|\nabla_v u_3(v_\tau)|^2\dd\sigma\dd v_*\dd v.
\end{align*}
Direct integration over $\theta \le \theta_\eta$ gives $J[g] \le C\eta^{1 - 2 s_p}\|g\|_{L^2_{s_p + \gamma_p/2}}^2$. In $I_\tau[u_3]$, at fixed $(v_*, \sigma, \tau)$, change variables $v \mapsto v_\tau$: writing $z = v - v_*$, we have $v_\tau - v_* = (1 - \frac{\tau}{2}) z + \frac{\tau}{2}|z|\sigma$, so $\frac{\partial v_\tau}{\partial v} = (1 - \frac{\tau}{2}) I + \frac{\tau}{2}\sigma \otimes \hat z$ has Jacobian $(1 - \frac{\tau}{2})^2(1 - \tau\sin^2\frac{\theta}{2}) \in [\frac{1}{8}, 1]$ on $\tau \in [0, 1]$, $\theta \in [0, \pi/2]$. Moreover, $|v_\tau - v_*| \in [\frac{1}{\sqrt{2}} r, r]$, and the polar angle $\psi \in [0, \pi/2]$ between $\widehat{v_\tau - v_*}$ and $\sigma$ obeys $\sin\psi = \frac{(1 - \tau/2)\sin\theta}{|v_\tau - v_*|/r} \in [\frac{1}{2}\sin\theta, \sin\theta]$, hence $\frac{1}{\pi}\theta \le \psi \le \theta$ and $b_p^{\mathrm{sym}}(\cos\theta)\,\theta \asymp \psi^{-1 - 2 s_p}$. Integrating $\psi^{-1 - 2 s_p}\sin\psi\dd\psi \le \psi^{-2 s_p}\dd\psi$ over $\psi \le \min(\frac{\pi}{2}, \frac{\eta}{|v_\tau - v_*|\vbr{v_*}})$ and then over $v_*$ yields $I_\tau[u_3] \le C\eta^{1 - 2 s_p}\|\nabla_v u_3\|_{L^2_{s_p + \gamma_p/2}}^2$ uniformly in $\tau \in [0, 1]$.
\end{itemize}
Since $1 - 2 s_p > 0$ and $|\beta_3| + 1 \le |\beta|$, choosing $\eta > 0$ sufficiently small proves~\eqref{eq:sec2-L1w-comm}. Replacing $M$ by any $G$ obeying $|\partial_v^\gamma G| \le A_{|\gamma|} e^{-\beta_{\mathrm{dec}}|v - \bar u|^2}$ ($\beta_{\mathrm{dec}} > \alpha_{\max}$) repeats the argument verbatim with $\eta_1 = \min(\alpha_{\min}, \beta_{\mathrm{dec}} - \alpha_{\max})$ in place of $\eta_0$ (using derivatives of $G$ through order $|\beta| + 1$ in the gradient bound of Case~B, and choosing $\eta$ small relative to $\sum_{|\gamma| \le |\beta| + 1} A_{|\gamma|}$ so the top-order coefficient remains $\delta$).
\end{itemize}

\emph{Proof of~(2).}
Choose $R_1 \ge R_0$ large enough that $e^{-2 c_2|v - u_0|^2} \le \frac{\delta}{2}\vbr{v}^{\gamma_p}$ on $|v - u_0| > R_1$ (possible for all $\gamma_p \in (-1, 1)$ by Gaussian decay), which bounds the tail $\| \mathbf{1}_{|v - u_0| > R_1} e^{-c_2|v - u_0|^2} \partial_v^\beta h\|_{L^2}^2 \le \frac{\delta}{2}\|\partial_v^\beta h\|_{L^2_{\gamma_p/2}}^2 \le \frac{\delta}{2}\|\partial_v^\beta h\|_{H^{s_p}_{\gamma_p/2}}^2$. On the compact ball $|v - u_0| \le R_1$, pick $\chi \in C^\infty_c(B_{2 R_1}(u_0))$ with $0 \le \chi \le 1$ and $\chi \equiv 1$ on $B_{R_1}(u_0)$. Since multiplication by $\chi(v)\vbr{v}^{-\gamma_p/2} \in C^\infty_c(\R^3_v)$ is bounded on $H^{s_p}(\R^3_v)$, interpolating $L^2(\R^3_v)$ between $H^{s_p}(\R^3_v)$ and $H^{-1}(\R^3_v)$ (writing $\beta = \beta' + e_j$ so $\|\chi \partial_v^\beta h\|_{H^{-1}_v} \lesssim_{R_1} \|\partial_v^{\beta'} h\|_{L^2_v}$) yields
\[
\|\chi \partial_v^\beta h\|_{L^2_v}^2 \le \frac{\delta}{4 C(R_1)}\|\chi \partial_v^\beta h\|_{H^{s_p}_v}^2 + C_{\delta, R_1}\|\chi \partial_v^\beta h\|_{H^{-1}_v}^2 \le \frac{\delta}{4}\|\partial_v^\beta h\|_{H^{s_p}_{\gamma_p/2}}^2 + C'_{\delta, R_1}\sum_{|\beta'| = |\beta| - 1}\|\partial_v^{\beta'} h\|_{L^2_v}^2,
\]
proving~\eqref{eq:sec2-compact-interp}.

\emph{Proof of~(3).}
Direct substitution $v = \bar u + \sqrt{\bar T}\, V$, $v_* = \bar u + \sqrt{\bar T}\, V_*$ ($\dd v_* = \bar T^{3/2}\dd V_*$, $|v - v_*|^{\gamma_p} = \bar T^{\gamma_p/2}|V - V_*|^{\gamma_p}$, $M(v) = \bar\rho \bar T^{-3/2} M_1(V)$) establishes~\eqref{eq:sec2-TM-identities} identically. To check the equivalence $\trnorm{g}{M}^2 \asymp \bar\rho\bar T^{\gamma_p/2}|||\mathcal{T}_M g|||_{\Phi_{\gamma_p}}^2$, note that the difference terms match identically after scaling by $\bar\rho\bar T^{\gamma_p/2}$, while in the second term of $|||\tilde g|||_{\Phi_{\gamma_p}}^2$, splitting at $\theta_* = \min(\frac{\pi}{2}, |V - V_*|^{-1})$ (using $|M_1(V')^{1/2} - M_1(V)^{1/2}|^2 \lesssim |V - V_*|^2\theta^2 e^{-c|V|^2}$ on $\theta \le \theta_*$ and $\le 2 M_1(V') + 2 M_1(V)$ with $V \mapsto V'$ on $\theta \ge \theta_*$) yields $\iiint \widetilde{B}_p \tilde g(V_*)^2(M_1'^{1/2} - M_1^{1/2})^2 \lesssim \|\tilde g\|_{L^2_{s_p + \gamma_p/2}}^2$; conversely,~\cite[Proposition~2.2]{AMUXY2012Soft} gives $\|\tilde g\|_{H^{s_p}_{\gamma_p/2}}^2 + \|\tilde g\|_{L^2_{s_p + \gamma_p/2}}^2 \lesssim |||\tilde g|||_{\Phi_{\gamma_p}}^2$. Transferring~\cite[Propositions~2.1 and~2.2]{AMUXY2012Soft} via~\eqref{eq:sec2-TM-identities} yields~\eqref{eq:sec2-LM-gap} (note that the symmetric quadratic form $\langle L_p \tilde g, \tilde g\rangle$ coincides identically with that of the positive full-sphere inverse-power kernel $b_p$ of~\cite[Proposition~2.1]{NoncutoffNewton2027}, or equivalently the even extension $b_{\mathrm{even}}(t) := \frac{1}{2} b_p^{\mathrm{sym}}(|t|)$ on $[-1, 1]$, which satisfies the positive angular lower bound required by the $L^2_{\gamma_p/2}$ spectral-gap step in~\cite[p.~20]{AMUXY2012Soft} and~\cite[Theorem~1.1]{Mouhot2006} without one-hemisphere overlap degeneracy). Uniform equivalence of $\trnorm{\cdot}{M}$ with the fixed unit-Maxwellian norm $\trnorm{\cdot}{M_1}$ over~\eqref{eq:sec2-param-box} follows from Proposition~\ref{prop:kummer-coercivity} Step~5. Finally, since $L_{1, M}$ and $-L_{2, M}$ are precisely $\mathcal{L}_{1, w}$ and $\mathcal{K}_{2, w}$ at $u_0 = \bar u$ and $\alpha = \frac{1}{2}\beta_0 < \beta_0$, combining~\eqref{eq:sec2-L1w-comm}, \eqref{eq:sec2-K2-deriv-bound} (at the strict interior decay rate $\beta_{\mathrm{dec}} := \frac{3}{4}\beta_0 \in (\frac{1}{2}\beta_0, \beta_0)$ for $M$), \eqref{eq:sec2-compact-interp}, and~\eqref{eq:sec2-LM-gap} gives a self-contained proof of~\eqref{eq:sec2-LM-comm} (absorbing the top-order $\partial_v^\beta(L_{2, M} g)$ term via~\eqref{eq:sec2-compact-interp}).
\end{proof}

\subsection{Gaussian-weighted inversion of $L_p$ and high-order Hilbert expansion}\label{subsec:hilbert-expansion}

We next establish Gaussian-weighted $H^k(\R^3_V)$ Fredholm inversion of the unit-Maxwellian operator $L_p$.

\begin{lemma}[Gaussian-weighted $H^k$ Fredholm inversion of $L_p$]\label{lem:Lp-gaussian-inv}
Fix $p > 2$, $\delta \in (0, \frac{1}{2})$, and an integer $k \ge 0$. Set $\alpha_\delta := \frac{1 - \delta}{2} \in (\frac{1}{4}, \frac{1}{2})$ and $w_\delta(V) := e^{\alpha_\delta |V|^2}$. For every $S \in (\ker L_p)^\perp$ satisfying $w_\delta M_1^{1/2} S \in H^k(\R^3_V)$, the unique solution $f := L_p^{-1} S \in (\ker L_p)^\perp$ satisfies $w_\delta M_1^{1/2} f \in H^k(\R^3_V)$ with the quantitative estimate
\begin{equation}\label{eq:sec2-Lp-inv-bound}
\sum_{|\beta| \le k} \trnorm{\partial_V^\beta(w_\delta M_1^{1/2} f)}{M_1}^2 \le C_{\delta, k}\, \big\|w_\delta M_1^{1/2} S\big\|_{H^k(\R^3_V)}^2,
\end{equation}
where $C_{\delta, k} > 0$ depends only on $(p, \delta, k)$.
\end{lemma}

\begin{proof}
Set $H := w_\delta M_1^{1/2} f$ and $G := w_\delta M_1^{1/2} S$. Multiplying $L_p f = S$ by $w_\delta M_1^{1/2}$ yields $\mathcal{A}_w H = G$, where $\mathcal{A}_w := \mathcal{L}_{1, w} - \mathcal{K}_{2, w}$ with $M = M_1$ ($\beta_0 = \frac{1}{2}$, $\bar u = u_0 = 0$, $\lambda_{\mathrm{tot}} = 0$) and $\alpha = \alpha_\delta \in (\frac{1}{4}, \frac{1}{2}) \subset (0, \beta_0)$.

Let $\mathcal{V}_w$ be the Hilbert space completion of $C^\infty_c(\R^3_V)$ under $\|H\|_{\mathcal{V}_w}^2 := \mathcal{D}_w[H] + \trnorm{H}{M_1}^2$, and let $\mathcal{V}_w^k$ be the completion of $C^\infty_c(\R^3_V)$ under $\|H\|_{\mathcal{V}_w^k}^2 := \sum_{|\beta| \le k} \|\partial_V^\beta H\|_{\mathcal{V}_w}^2$. Taking the strict interior decay rate $\beta_{\mathrm{dec}} := \frac{1}{2}(\alpha_\delta + \frac{1}{2}) \in (\alpha_\delta, \frac{1}{2})$ so that all derivatives of $M_1$ obey $|\partial_V^\gamma M_1(V)| \le A_{|\gamma|} e^{-\beta_{\mathrm{dec}} |V|^2}$, Propositions~\ref{prop:kummer-coercivity}(3) and~\ref{prop:I2-compact} show that the bilinear form $a_w(H_1, H_2) := \langle \mathcal{A}_w H_1, H_2 \rangle_{L^2(\R^3_V)}$ extends continuously to $\mathcal{V}_w \times \mathcal{V}_w$; moreover, smooth cutoff approximation together with~\eqref{eq:sec2-povzner-id}, \eqref{eq:sec2-Mdelta-upper}, and~\eqref{eq:sec2-K-pointwise} implies $\mathcal{S}(\R^3_V) \subset \mathcal{V}_w^k$. Equip $H^k(\R^3_V)$ with the hierarchically weighted inner product $\langle H_1, H_2\rangle_{\widetilde H^k} := \sum_{j = 0}^k \mu_j \sum_{|\beta| = j} \langle \partial_V^\beta H_1, \partial_V^\beta H_2\rangle_{L^2}$ ($1 = \mu_0 \ge \mu_1 \ge \dots \ge \mu_k > 0$), and define for $\Lambda_0 > 0$ the continuous bilinear form on $\mathcal{V}_w^k \times \mathcal{V}_w^k$:
\begin{align*}
a_w^{(k)}(H_1, H_2) := \sum_{j = 0}^k \mu_j \sum_{|\beta| = j} \Big(&a_w(\partial_V^\beta H_1, \partial_V^\beta H_2) + \langle [\partial_V^\beta, \mathcal{L}_{1, w}] H_1,\, \partial_V^\beta H_2\rangle_{L^2} \\
&- \langle [\partial_V^\beta, \mathcal{K}_{2, w}] H_1,\, \partial_V^\beta H_2\rangle_{L^2} + \Lambda_0\langle \partial_V^\beta H_1, \partial_V^\beta H_2\rangle_{L^2}\Big),
\end{align*}
which coincides with $\langle (\mathcal{A}_w + \Lambda_0 I) H_1, H_2\rangle_{\widetilde H^k}$ on $\mathcal{S}(\R^3_V)$ (continuity follows from Propositions~\ref{prop:kummer-coercivity}(3), \ref{prop:I2-compact}, and~\ref{prop:vel-commutators}(1) at the interior rate $\beta_{\mathrm{dec}}$). Combining Propositions~\ref{prop:kummer-coercivity}(2), \ref{prop:I2-compact}, and~\ref{prop:vel-commutators}(1)--(2), choosing $\delta_0 > 0$ in~\eqref{eq:sec2-L1w-comm} small enough at each level $j$, choosing $\mu_0 \gg \mu_1 \gg \dots \gg \mu_k > 0$ recursively to absorb all lower-order commutators from level $j$ into levels $\le j - 1$, and finally taking $\Lambda_0 > 0$ sufficiently large gives
\[
a_w^{(k)}(H, H) \ge c_k \|H\|_{\mathcal{V}_w^k}^2 \qquad \forall\, H \in \mathcal{V}_w^k.
\]
By the Lax--Milgram theorem, for every $G \in H^k(\R^3_V)$ there exists a unique $H =: T_k G \in \mathcal{V}_w^k$ satisfying $a_w^{(k)}(H, \Phi) = \langle G, \Phi\rangle_{\widetilde H^k}$ for all $\Phi \in \mathcal{V}_w^k$, with $\|T_k G\|_{\mathcal{V}_w^k} \le C_k \|G\|_{H^k}$. Because the constant-coefficient Riesz operator $R_k := \sum_{j = 0}^k \mu_j \sum_{|\beta| = j} (-1)^j \partial_V^{2\beta} : \mathcal{S}(\R^3_V) \to \mathcal{S}(\R^3_V)$ is bijective (with Fourier symbol $\sum_{j = 0}^k \mu_j \sum_{|\beta| = j} \xi^{2\beta} \ge 1$), testing with $\Phi := R_k^{-1}\varphi \in \mathcal{S}(\R^3_V) \subset \mathcal{V}_w^k$ (and approximating $H$ by $C^\infty_c$ functions in $\mathcal{V}_w^k$ to integrate by parts) yields
\[
a_w(T_k G, \varphi) + \Lambda_0 \langle T_k G, \varphi\rangle_{L^2} = \langle G, \varphi\rangle_{L^2} \qquad \forall\,\varphi \in \mathcal{S}(\R^3_V),
\]
so $T_k : H^k(\R^3_V) \to H^k(\R^3_V)$ is injective with range $D_k := \operatorname{Ran}(T_k) \subset \mathcal{V}_w^k$ (the domain of the unbounded realization $\mathcal{A}_w|_{D_k}$ in $H^k(\R^3_V)$), and $(\mathcal{A}_w + \Lambda_0 I) T_k G = G$ in $\mathcal{S}'(\R^3_V)$.

By~\eqref{eq:sec2-LM-gap}, $\mathcal{V}_w^k \hookrightarrow H^{k + s_p}_{\gamma_p/2}(\R^3_V) \cap H^k_{s_p + \gamma_p/2}(\R^3_V)$ with $s_p > 0$ and $s_p + \frac{\gamma_p}{2} = \frac{1}{2} - \frac{1}{p} > 0$, so Rellich--Kondrachov compactness on bounded balls together with uniform tail decay $\vbr{R}^{-(s_p + \gamma_p/2)} \to 0$ implies that $T_k : H^k(\R^3_V) \to H^k(\R^3_V)$ is compact. Solving $\mathcal{A}_w H = G$ ($H \in D_k$) is equivalent to $(I - \Lambda_0 T_k) H = T_k G$ in $H^k(\R^3_V)$. If $H \in \ker(I - \Lambda_0 T_k) = \ker(\mathcal{A}_w|_{D_k})$, then since $\alpha_\delta > \frac{1}{4}$, the decaying Gaussian multiplier $\eta(V) := M_1(V)^{-1/2} w_\delta(V)^{-1} = (2\pi)^{3/4} e^{-(\alpha_\delta - 1/4)|V|^2}$ belongs to $C^1_b(\R^3_V)$, so $f := \eta H$ lies in $L^2(\R^3_V)$ with $\trnorm{f}{M_1} \lesssim \trnorm{H}{M_1} < \infty$ (by the elementary $C^1_b$-multiplier bound of Lemma~\ref{lem:triple-multiplier} below, which depends only on~\eqref{eq:triple-norm-def}) and solves $L_p f = 0$, giving $f \in \ker L_p$. Conversely, each of the five weighted Maxwellian modes $H_\psi := w_\delta M_1 \psi$ ($\psi \in \{1, V_1, V_2, V_3, |V|^2\}$) lies in $\mathcal{S}(\R^3_V) \subset \mathcal{V}_w^k$ (since $\alpha_\delta < \frac{1}{2}$) and satisfies $\mathcal{A}_w H_\psi = 0$ identically, hence $a_w^{(k)}(H_\psi, \Phi) = \Lambda_0\langle H_\psi, \Phi\rangle_{\widetilde H^k}$ for all $\Phi \in \mathcal{V}_w^k$, so $H_\psi = T_k(\Lambda_0 H_\psi) \in D_k$ and $H_\psi \in \ker(I - \Lambda_0 T_k)$. Thus $\dim\ker(I - \Lambda_0 T_k) = 5$. By the Fredholm alternative for the compact operator $\Lambda_0 T_k$ on $(H^k(\R^3_V), \langle\cdot,\cdot\rangle_{\widetilde H^k})$, $\dim\ker(I - \Lambda_0 T_k^*) = 5$, and $T_k G \in \operatorname{Ran}(I - \Lambda_0 T_k)$ if and only if $0 = \langle T_k G, \phi\rangle_{\widetilde H^k} = \langle G, T_k^*\phi\rangle_{\widetilde H^k} = \Lambda_0^{-1}\langle G, \phi\rangle_{\widetilde H^k}$ for all $\phi \in \ker(I - \Lambda_0 T_k^*)$. Hence $\operatorname{Ran}(\mathcal{A}_w|_{D_k})$ is a closed subspace of codimension $5$ in $H^k(\R^3_V)$. Since collision-invariant orthogonality $\langle \mathcal{A}_w H, w_\delta^{-1}\psi\rangle_{L^2} = 0$ ($\psi \in \{1, V_i, |V|^2\}$) implies $\operatorname{Ran}(\mathcal{A}_w|_{D_k}) \subseteq \mathcal{Z}_k := \{G \in H^k(\R^3_V) : \int_{\R^3} w_\delta^{-1}\psi G\dd V = 0\;\forall\psi \in \{1, V_i, |V|^2\}\}$, which also has codimension $5$, we conclude $\operatorname{Ran}(\mathcal{A}_w|_{D_k}) = \mathcal{Z}_k$.

For any $S \in (\ker L_p)^\perp$ with $G := w_\delta M_1^{1/2} S \in H^k(\R^3_V)$, we have $G \in \mathcal{Z}_k = \operatorname{Ran}(\mathcal{A}_w|_{D_k})$. By the bounded inverse theorem on the complement of $\ker(\mathcal{A}_w|_{D_k})$, there exists a unique $H \in D_k \subset \mathcal{V}_w^k$ solving $\mathcal{A}_w H = G$ with $f := M_1^{-1/2} w_\delta^{-1} H \in (\ker L_p)^\perp$ (coinciding with $L_p^{-1} S$ by uniqueness), obeying $\|H\|_{H^k} \le C_{\delta, k}\|G\|_{H^k}$. Finally, $H = T_k(G + \Lambda_0 H)$ gives $\|H\|_{\mathcal{V}_w^k} \le C_k(\|G\|_{H^k} + \Lambda_0 \|H\|_{H^k}) \le C'_{\delta, k}\|G\|_{H^k}$, proving~\eqref{eq:sec2-Lp-inv-bound}.
\end{proof}

We now construct the high-order non-cutoff Hilbert expansion to arbitrary order $K \ge 1$ on any pre-shock lifespan $[0, \tau]$ of~\eqref{eq:euler-pde-intro}, completing the proof of Theorem~\ref{thm:povzner-hilbert}.

\begin{theorem}[High-order non-cutoff Hilbert expansion with $M^{1 - \delta}$ Gaussian decay]\label{thm:hilbert-expansion}
Fix $p > 2$, an expansion order $K \ge 1$ (we take $K = 8$ in Section~\ref{sec:semiclassical-closure}), and a Sobolev index $S \ge 2 K + 2$ (for $K = 8$ and remainder order $k = 6$, any $S \ge 24$, in particular $S = 26$, suffices). Let $(\bar\rho, \bar u, \bar T)$ be a classical solution of the 3D compressible Euler equations~\eqref{eq:euler-pde-intro} on $[0, \tau] \times \R^3$ relaxing to a constant state $(\rho_\infty, u_0, T_\infty) \in (0, \infty) \times \R^3 \times (0, \infty)$, with $\inf_{[0, \tau] \times \R^3} \bar\rho > 0$, $\inf_{[0, \tau] \times \R^3} \bar T > 0$, and $(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty) \in C([0, \tau]; H^S(\R^3)) \cap C^1([0, \tau]; H^{S - 1}(\R^3))$ (which via~\eqref{eq:euler-pde-intro} implies $(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty) \in \bigcap_{j = 0}^{S - 1} C^j([0, \tau]; H^{S - j}(\R^3))$). Set $F_0 := M[\bar\rho, \bar u, \bar T]$. Then there exist unique Hilbert coefficients $F_1, \dots, F_K$ on $[0, \tau] \times \R^3 \times \R^3$ of the Sobolev--Gaussian regularity~\eqref{eq:sec2-Fn-L2}--\eqref{eq:sec2-Fn-Linf} (infinitely differentiable in $v$, and $C^\infty$ in $(t, x, v)$ whenever the Euler background is smooth), uniquely determined by zero initial macroscopic projections $\PM(M^{-1/2} F_n)|_{t = 0} = 0$ for $1 \le n \le K - 1$ and $\PM(M^{-1/2} F_K) \equiv 0$, solving the Hilbert hierarchy
\begin{equation}\label{eq:sec2-hilbert-hierarchy}
(\partial_t + v \cdot \nabla_x) F_{n - 1} = \Qncsym(M, F_n) + \Qncsym(F_n, M) + \sum_{\substack{i + j = n \\ 1 \le i, j \le n - 1}} \Qncsym(F_i, F_j) \qquad (n = 1, \dots, K),
\end{equation}
such that the following hold:
\begin{enumerate}[label=(\arabic*)]
\item \emph{$M^{1 - \delta}$ Gaussian decay in $L^2(\R^6)$ and $L^\infty(\R^6)$:} For every $1 \le n \le K$, every $\delta \in (0, \frac{1}{2})$, every integer $r \ge 0$, and all $(j, \alpha, \beta)$ with $j + |\alpha| \le S - 2 n$ (and $j + |\alpha| \le S - 2 K + 1$ when $n = K$) and $|\beta| \le r$,
\begin{equation}\label{eq:sec2-Fn-L2}
\sup_{t \in [0, \tau]} \big\|M(t, x, v)^{-(1 - \delta)}\, \partial_t^j \partial_x^\alpha \partial_v^\beta F_n(t, x, v)\big\|_{L^2(\R^3_x \times \R^3_v)} \le C_{\delta, r, n} < \infty.
\end{equation}
Moreover, $t \mapsto M(t)^{-(1 - \delta)} F_n(t)$ is continuous from $[0, \tau]$ into $H^{S - 2 n}_x H^r_v(\R^6)$, vanishes as $|x| \to \infty$ uniformly in $t \in [0, \tau]$, and whenever $j + |\alpha| \le S - 2 n - 2$ (and $j + |\alpha| \le S - 2 K - 1$ when $n = K$), Sobolev embedding yields
\begin{equation}\label{eq:sec2-Fn-Linf}
\sup_{(t, x, v) \in [0, \tau] \times \R^6} M(t, x, v)^{-(1 - \delta)}\,\big|\partial_t^j \partial_x^\alpha \partial_v^\beta F_n(t, x, v)\big| \le C'_{\delta, r, n} < \infty.
\end{equation}
\item \emph{Hilbert truncation residual estimate:} For $\mathcal{R}_K^{\Kn}$ defined in~\eqref{eq:RK-def-intro}, for every $\delta \in (0, \frac{1}{2})$, every integer $r \ge 0$, and all $(j, \alpha, \beta)$ with $j + |\alpha| \le S - 2 K$ and $|\beta| \le r$,
\begin{equation}\label{eq:sec2-RK-bound}
\sup_{\Kn \in (0, 1]}\,\sup_{t \in [0, \tau]} \big\|M(t, x, v)^{-(1 - \delta)}\,\partial_t^j \partial_x^\alpha \partial_v^\beta \mathcal{R}_K^{\Kn}(t, x, v)\big\|_{L^2(\R^3_x \times \R^3_v)} \le C_{\delta, r, K} < \infty.
\end{equation}
\item \emph{Global-Maxwellian compatibility:} Under the Caflisch temperature ratio~\textup{(H2)} with $T_M \in (\frac{1}{2} T_{\max}, T_{\min})$ and $\mu_M$ in~\eqref{eq:muM-def}, choosing $\delta \in (0, 1 - \frac{T_{\max}}{2 T_M})$ gives $c_0 > 0$ such that $\mu_M(v)^{-1/2} M(t, x, v)^{1 - \delta} \le C e^{-c_0 |v - u_0|^2}$ uniformly on $[0, \tau] \times \R^6$. Hence~\eqref{eq:sec2-Fn-L2}--\eqref{eq:sec2-RK-bound} hold with $M^{-(1 - \delta)}$ replaced by $e^{c_0 |v - u_0|^2}\mu_M^{-1/2}$ (as well as $M^{-1/2}$), completing the proof of Theorem~\ref{thm:povzner-hilbert}\textup{(ii)}.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty) \in C([0, \tau]; H^S(\R^3))$ solves~\eqref{eq:euler-pde-intro}, $H^r(\R^3)$ is a Banach algebra for every $r \ge 2$, and $H^2(\R^3) \cdot H^1(\R^3) \hookrightarrow H^1(\R^3)$ in three dimensions, iterating~\eqref{eq:euler-pde-intro} in time yields $(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty) \in \bigcap_{j = 0}^{S - 1} C^j([0, \tau]; H^{S - j}(\R^3))$. Write $f_n := M^{-1/2} F_n = \PM f_n + f_{n, \perp}$ with $f_{n, \perp} := (\IM - \PM) f_n$. In the rescaled velocity frame $V := (v - \bar u(t, x))/\sqrt{\bar T(t, x)}$, set $\widetilde F(t, x, V) := \bar T(t, x)^{3/2} F(t, x, \bar u(t, x) + \sqrt{\bar T(t, x)}\, V)$ and $w_\delta(V) := e^{\frac{1 - \delta}{2}|V|^2}$. For each integer $m \in [2, S - 1]$, define the Fr\'echet space
\[
\mathcal{X}_m := \bigcap_{\delta \in (0, 1/2),\, r \in \N_0} \Big\{F : M^{-(1 - \delta)} \partial_t^j \partial_x^\alpha \partial_v^\beta F \in C\big([0, \tau]; L^2(\R^6)\big) \quad \forall\, j + |\alpha| \le m,\; |\beta| \le r\Big\}.
\]
We record two stability properties:
\begin{itemize}
\item \emph{Frame equivalence and transport:} By the chain rule and the three-dimensional Sobolev product estimates $H^{m - i}(\R^3_x) \cdot H^{m - j}(\R^3_x) \hookrightarrow H^{m - i - j}(\R^3_x)$ ($i + j \le m$, $m \ge 2$), $F \in \mathcal{X}_m$ if and only if $w_\delta \partial_t^j \partial_x^\alpha \partial_V^\beta \widetilde F \in C([0, \tau]; L^2(\R^6))$ for all $\delta \in (0, \frac{1}{2})$, $j + |\alpha| \le m$, and all $\beta \in \N_0^3$ (passing between $\partial_{x_i} F$ and $\partial_{x_i}\widetilde F$ pulls down smooth functions of $(\bar\rho, \bar u, \bar T)$ and linear polynomials in $V$ times $\partial_V$-derivatives, absorbed by tightening $\delta$ to $\frac{\delta}{2}$ and raising $|\beta|$ by $1$). For the same reason, $(\partial_t + v \cdot \nabla_x)$ maps $\mathcal{X}_m \to \mathcal{X}_{m - 1}$ continuously for every $m \ge 3$.

\item \emph{Bilinear Gaussian stability of $\Qncsym$:} For any $\delta \in (0, \frac{1}{2})$ and any integer $r \ge 0$, put $\delta' := \frac{\delta}{4}$ and write $F_i = M^{1 - \delta'} G_i$, $F_j = M^{1 - \delta'} G_j$. By collisional energy conservation $M(v'_*) M(v') = M(v_*) M(v)$, we have $M(v)^{-(1 - \delta)} M(v'_*)^{\,1 - \delta'} M(v')^{\,1 - \delta'} = M(v)^{\frac{3\delta}{4}} M(v_*)^{1 - \frac{\delta}{4}}$, so
\begin{align*}
M(v)^{-(1 - \delta)}\Qncsym(F_i, F_j)(v) = M(v)^{\frac{3\delta}{4}} \iint &\widetilde{B}_p(|v - v_*|, \cos\theta) M(v_*)^{1 - \frac{\delta}{4}} \\
&\times \big(G_i(v'_*) G_j(v') - G_i(v_*) G_j(v)\big)\dd\sigma\dd v_*.
\end{align*}
Shifting $v_* = v - u$ (so $d = v' - v$ and $d_* = v - v'_*$ are independent of $v$), differentiating in $v$, writing $G_{i,*}' G_j' - G_{i,*} G_j = G_{i,*}'(G_j' - G_j) + (G_{i,*}' - G_{i,*}) G_j$, and using $|G_j(v') - G_j(v)| \le |u|\theta\|\nabla_v G_j\|_{L^\infty_v}$, $|G_i(v'_*) - G_i(v_*)| \le |u|\theta\|\nabla_v G_i\|_{L^\infty_v}$, $\int_0^{\pi/2} |u|^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta\,(|u|\theta)\dd\theta \lesssim |u|^{\gamma_p + 1}$ ($s_p < \frac{1}{2}$, $\gamma_p + 1 > 0$), and $H^3(\R^3_v) \hookrightarrow W^{1, \infty}(\R^3_v)$ yields pointwise in $(t, x)$:
\[
\big\|M^{-(1 - \delta)}\Qncsym(F_i, F_j)\big\|_{H^r(\R^3_v)} \le C_{\delta, r}\big\|M^{-(1 - \delta/4)} F_i\big\|_{H^{r + 3}(\R^3_v)} \big\|M^{-(1 - \delta/4)} F_j\big\|_{H^{r + 3}(\R^3_v)}.
\]
By Leibniz's rule in $(t, x)$ and the product estimate $H^{m - i}(\R^3_x) \cdot H^{m - j}(\R^3_x) \hookrightarrow H^{m - i - j}(\R^3_x)$ ($i + j \le m$, $m \ge 2$), $\Qncsym$ maps $\mathcal{X}_{m_1} \times \mathcal{X}_{m_2} \to \mathcal{X}_{\min(m_1, m_2)}$ continuously whenever $\min(m_1, m_2) \ge 2$.
\end{itemize}

We now construct $F_1, \dots, F_K$ inductively, proving $M^{1/2} f_{n, \perp} \in \mathcal{X}_{S - 2 n + 1}$ for $1 \le n \le K$ and $M^{1/2}\PM f_n \in \mathcal{X}_{S - 2 n}$ for $1 \le n \le K - 1$.

\medskip
\noindent\emph{Step 1: Base case $n = 1$ (microscopic part $f_{1, \perp}$).}
Because $(\bar\rho, \bar u, \bar T)$ solves~\eqref{eq:euler-pde-intro}, $S_1 := -M^{-1/2}(\partial_t + v \cdot \nabla_x) M$ lies in $(\ker L_M)^\perp$, with
\begin{align*}
M(v)^{1/2} S_1 = -M(v)\Bigg(&\frac{1}{\bar T}\Big((v - \bar u) \otimes (v - \bar u) - \frac{|v - \bar u|^2}{3} I\Big) : \nabla_x \bar u \\
&+ \frac{|v - \bar u|^2 - 5\bar T}{2\bar T^2}(v - \bar u)\cdot \nabla_x \bar T\Bigg) \in \mathcal{X}_{S - 1}
\end{align*}
(noting $S - 1 \ge 3$). By~\eqref{eq:sec2-TM-identities}, $L_M f_{1, \perp} = S_1$ is equivalent in the $(t, x, V)$-frame to
\[
L_p \tilde f_{1, \perp}(t, x, \cdot) = \widetilde S_1(t, x, \cdot) := \bar\rho(t, x)^{-1}\bar T(t, x)^{-\gamma_p/2}(\mathcal{T}_M S_1)(t, x, \cdot) \in (\ker L_p)^\perp.
\]
Since $L_p$ and $\ker L_p$ are independent of $(t, x)$, $\partial_t^j \partial_x^\alpha \tilde f_{1, \perp} = L_p^{-1}(\partial_t^j \partial_x^\alpha \widetilde S_1)$ holds identically for every $j + |\alpha| \le S - 1$. Applying Lemma~\ref{lem:Lp-gaussian-inv} pointwise in $(t, x)$ and integrating over $x \in \R^3$ yields $M^{1/2} f_{1, \perp} \in \mathcal{X}_{S - 1}$.

\medskip
\noindent\emph{Step 2: Macroscopic part $\PM f_n$ ($1 \le n \le K - 1$) via linearized symmetric-hyperbolic Euler.}
Suppose $M^{1/2} f_{n, \perp} \in \mathcal{X}_{S - 2 n + 1}$ ($1 \le n \le K - 1$). Parameterize $\PM f_n$ by $W_n := (\rho_n, u_n, \theta_n)^T$ via
\[
M^{1/2}\PM f_n := \left(\frac{\rho_n}{\bar\rho} + \frac{u_n \cdot (v - \bar u)}{\bar T} + \frac{\theta_n}{2\bar T}\left(\frac{|v - \bar u|^2}{\bar T} - 3\right)\right) M.
\]
Because the symmetrized collision sum
\[
\sum_{\substack{i + j = n + 1 \\ 1 \le i, j \le n}} \Qncsym(F_i, F_j) = \frac{1}{2}\sum_{\substack{i + j = n + 1 \\ 1 \le i, j \le n}} \big(\Qncsym(F_i, F_j) + \Qncsym(F_j, F_i)\big)
\]
(coinciding with $\sum_{i + j = n + 1,\, 1 \le i, j \le n} \Qnc(F_i, F_j)$ by polarization, whereas individual ordered terms $\Qncsym(F_i, F_j)$ for $i \neq j$ need not conserve momentum or energy) is orthogonal to $\{1, v, \frac{1}{2}|v|^2\}$, the solvability condition $\PM S_{n + 1} = 0$ at level $n + 1$, where
\[
S_{n + 1} := -M^{-1/2}(\partial_t + v\cdot\nabla_x) F_n + \sum_{\substack{i + j = n + 1 \\ 1 \le i, j \le n}} \Gamma_M(f_i, f_j),
\]
is equivalent to
\[
\int_{\R^3}\Big(1,\, v,\, \tfrac{1}{2}|v|^2\Big)(\partial_t + v\cdot\nabla_x)\big(M^{1/2}\PM f_n + M^{1/2} f_{n, \perp}\big)\dd v = 0.
\]
Using $\int (1, v, |v|^2) M^{1/2} f_{n, \perp}\dd v = 0$ and subtracting $\bar u$ times the momentum equation from the energy equation yields the linear symmetric-hyperbolic system
\begin{equation}\label{eq:sec2-lin-euler}
\begin{cases}
\partial_t \rho_n + \divx(\bar\rho u_n + \rho_n \bar u) = 0, \\
\bar\rho\big(\partial_t u_n + (\bar u \cdot \nabla_x) u_n + (u_n \cdot \nabla_x)\bar u\big) + \rho_n\big(\partial_t \bar u + (\bar u \cdot \nabla_x)\bar u\big) + \nabla_x(\bar\rho \theta_n + \bar T \rho_n) = -\divx \mathbb{S}_n, \\
\frac{3}{2}\bar\rho\big(\partial_t \theta_n + (\bar u \cdot \nabla_x)\theta_n + (u_n \cdot \nabla_x)\bar T\big) + \frac{3}{2}\rho_n\big(\partial_t \bar T + (\bar u \cdot \nabla_x)\bar T\big) \\
\qquad\qquad\qquad + \bar\rho\bar T\,\divx u_n + (\bar\rho \theta_n + \bar T \rho_n)\,\divx \bar u = -\divx q_n - \mathbb{S}_n : \nabla_x \bar u,
\end{cases}
\end{equation}
with $(\mathbb{S}_n)_{ij} := \int_{\R^3} (v_i - \bar u_i)(v_j - \bar u_j) M^{1/2} f_{n, \perp}\dd v$ and $q_{n, j} := \int_{\R^3} \frac{1}{2}|v - \bar u|^2 (v_j - \bar u_j) M^{1/2} f_{n, \perp}\dd v$. Set $k := S - 2 n \ge 4$ (since $n \le K - 1$ and $S \ge 2 K + 2$). Since $M^{1/2} f_{n, \perp} \in \mathcal{X}_{k + 1}$, the forcing $H_n := (0, -\divx\mathbb{S}_n, -\frac{1}{\bar T}(\divx q_n + \mathbb{S}_n : \nabla_x\bar u))^T$ belongs to $\bigcap_{j = 0}^k C^j([0, \tau]; H^{k - j}(\R^3))$. Multiplying the three rows of~\eqref{eq:sec2-lin-euler} by $\frac{\bar T}{\bar\rho}$, $I_3$, and $\frac{1}{\bar T}$ puts~\eqref{eq:sec2-lin-euler} into linear symmetric-hyperbolic form
\[
A_0(\bar\rho, \bar T)\partial_t W_n + \sum_{j = 1}^3 A_j(\bar\rho, \bar u, \bar T)\partial_{x_j} W_n + B\, W_n = H_n,
\]
with strictly positive-definite diagonal Friedrichs symmetrizer $A_0(\bar\rho, \bar T) = \operatorname{diag}(\frac{\bar T}{\bar\rho}, \bar\rho I_3, \frac{3\bar\rho}{2\bar T})$ and symmetric flux matrices $A_j$ whose off-diagonal blocks match identically ($\bar T$ on $(\rho_n, u_{n, j})$ and $\bar\rho$ on $(u_{n, j}, \theta_n)$). Writing $A_i^\infty := A_i(\rho_\infty, u_0, T_\infty)$ ($i = 0, 1, 2, 3$) for the constant far-field matrices, composition on the compact positive state range and~\eqref{eq:euler-pde-intro} yield
\begin{gather*}
A_i - A_i^\infty \in C\big([0, \tau]; H^S(\R^3)\big) \;\; (i = 0, 1, 2, 3),
\qquad
B \in C\big([0, \tau]; H^{S - 1}(\R^3)\big), \\
\partial_t A_0,\, \nabla_x A_j \in C\big([0, \tau]; L^\infty(\R^3)\big).
\end{gather*}
In particular, since $k = S - 2 n \ge 4 > \frac{3}{2}$ and $S \ge k + 2$, the $H^k(\R^3)$ Banach-algebra property bounds the zero-order product directly as $\|B W_n\|_{H^k(\R^3)} \le C_k \|B\|_{H^k(\R^3)} \|W_n\|_{H^k(\R^3)}$ (using $\|B\|_{H^k} \le \|B\|_{H^{S - 1}}$, without requiring $\nabla_x^k B \in L^\infty$), the PDE gives $\|\partial_t W_n\|_{H^{k - 1}(\R^3)} \le C_k(\|W_n\|_{H^k(\R^3)} + \|H_n\|_{H^{k - 1}(\R^3)})$, and in every principal commutator $[\partial_x^\alpha, A_0]\partial_t W_n$ and $[\partial_x^\alpha, A_j]\partial_{x_j} W_n$ ($|\alpha| \le k$) at least one derivative falls on $A_i - A_i^\infty \in C([0, \tau]; H^S)$ (whose derivatives of orders $1 \le |\gamma| \le k$ all lie in $H^{S - k}(\R^3) \hookrightarrow H^2(\R^3) \hookrightarrow L^\infty(\R^3)$), leaving at most $k - 1$ derivatives on $\partial_t W_n$ or $\partial_{x_j} W_n$. Differentiating the linear system up to $|\alpha| \le k$ and testing against $\partial_x^\alpha W_n$ therefore yields the closed linear energy inequality
\[
\frac{\dd}{\dd t}\sum_{|\alpha| \le k} \big\langle A_0 \partial_x^\alpha W_n,\, \partial_x^\alpha W_n \big\rangle_{L^2(\R^3)} \le C_k \|W_n\|_{H^k(\R^3)}^2 + C_k \|H_n\|_{H^k(\R^3)}^2.
\]
With initial datum $W_n|_{t = 0} = 0$, standard linear Friedrichs symmetric-hyperbolic theory (mollifier approximation, Gr\"onwall's inequality, and strong time continuity from the differentiated energy identity) yields a unique solution $W_n \in C([0, \tau]; H^k(\R^3))$ on $[0, \tau]$, and iterating the PDE in time recovers $W_n \in \bigcap_{j = 0}^k C^j([0, \tau]; H^{k - j}(\R^3))$, so $M^{1/2}\PM f_n \in \mathcal{X}_{S - 2 n}$ and $F_n \in \mathcal{X}_{S - 2 n}$.

\medskip
\noindent\emph{Step 3: Induction to $n + 1 \le K$, compactness/decay as $|x| \to \infty$, and remainder bounds.}
Given $F_1, \dots, F_n$ with $F_\ell \in \mathcal{X}_{S - 2\ell}$ ($1 \le \ell \le n$) and $\PM S_{n + 1} = 0$, transport and bilinear Gaussian stability give $M^{1/2} S_{n + 1} = -(\partial_t + v\cdot\nabla_x) F_n + \sum_{i + j = n + 1,\, 1 \le i, j \le n} \Qncsym(F_i, F_j) \in \mathcal{X}_{S - 2 n - 1}$. Applying Lemma~\ref{lem:Lp-gaussian-inv} in the $(t, x, V)$-frame as in Step~1 gives $M^{1/2} f_{n + 1, \perp} \in \mathcal{X}_{S - 2(n + 1) + 1}$. Repeating Steps~2--3 through $n = K - 1$ and setting $\PM f_K \equiv 0$ so $F_K := M^{1/2} f_{K, \perp} \in \mathcal{X}_{S - 2 K + 1}$ proves~\eqref{eq:sec2-Fn-L2}--\eqref{eq:sec2-Fn-Linf}. Moreover, because $[0, \tau]$ is compact and $t \mapsto M(t)^{-(1 - \delta)} F_n(t)$ is continuous into $H^{S - 2 n}_x H^r_v(\R^6)$, its trajectory image is compact in $H^{S - 2 n}_x H^r_v(\R^6)$, so $M^{-(1 - \delta)} F_n$ vanishes as $|x| \to \infty$ uniformly in $t \in [0, \tau]$.

For~(2), since $F_K \in \mathcal{X}_{S - 2 K + 1}$ and $F_i \in \mathcal{X}_{S - 2 i} \subset \mathcal{X}_{S - 2 K}$ ($1 \le i \le K$, $S - 2 K \ge 2$), transport and bilinear Gaussian stability give $\mathcal{R}_K^{\Kn} \in \mathcal{X}_{S - 2 K}$ uniformly in $\Kn \in (0, 1]$, proving~\eqref{eq:sec2-RK-bound}. For~(3), since $\inf_{[0, \tau]\times\R^3}\frac{1}{2\bar T} = \frac{1}{2 T_{\max}} > \frac{1}{4 T_M}$, choosing $\delta \in (0, 1 - \frac{T_{\max}}{2 T_M})$ ensures $\frac{1 - \delta}{2\bar T} - \frac{1}{4 T_M} \ge 2 c_0 > 0$, whence completing the square gives $\mu_M(v)^{-1/2} M(t, x, v)^{1 - \delta} \le C e^{-c_0 |v - u_0|^2}$ uniformly on $[0, \tau] \times \R^6$.
\end{proof}

\section{Semiclassical two-Maxwellian energy closure and proof of Theorem~\ref{thm:euler-boltz}}\label{sec:semiclassical-closure}

In this section we prove Theorem~\ref{thm:euler-boltz}, establishing the large-amplitude compressible Euler limit for the three-dimensional non-cutoff Boltzmann equation~\eqref{eq:noncutoff-intro} for every $p > 2$. Throughout this section, we fix $p > 2$, $\tau > 0$, a classical compressible Euler solution $(\bar\rho, \bar u, \bar T)$ on $[0, \tau] \times \R^3$ obeying hypotheses~(\textup{H}1)--(\textup{H}3) of Theorem~\ref{thm:povzner-hilbert} with $S = 26$, global reference temperature $T_M \in (\frac{1}{2} T_{\max}, T_{\min})$, local Maxwellian $M = M[\bar\rho, \bar u, \bar T]$, global Maxwellian $\mu_M$ in~\eqref{eq:muM-def}, and the Hilbert expansion $F_0 = M, F_1, \dots, F_K$ ($K = 8$) with truncation residual $\mathcal{R}_K^{\Kn}$ given by Theorem~\ref{thm:povzner-hilbert}. We write
\[
\beta_0(t, x) := \frac{1}{2 \bar T(t, x)},
\qquad
\beta_{\min} := \frac{1}{2 T_{\max}},
\qquad
\beta_{\max} := \frac{1}{2 T_{\min}},
\qquad
\alpha := \frac{1}{4 T_M},
\]
so that the Caflisch temperature ratio $T_{\max} < 2 T_{\min}$ and choice $T_M \in (\frac{1}{2} T_{\max}, T_{\min})$ yield the two strict inequalities
\begin{equation}\label{eq:sec3-weight-gap}
\frac{1}{2}\beta_{\max} < \alpha < \beta_{\min} \le \beta_0(t, x) \le \beta_{\max} \qquad \forall\, (t, x) \in [0, \tau] \times \R^3.
\end{equation}
In particular, both exponential ratios obey uniform Gaussian decay: there exist constants $c_1 > 0$ and $C_1 < \infty$ (depending only on $\rho_{\min}, \sup\bar\rho, T_{\min}, T_{\max}, T_M, |u_0|, \sup|\bar u - u_0|$, and $\sup_{t \in [0, \tau]}\|(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty)(t)\|_{H^S(\R^3)}$) such that for all $(t, x, v) \in [0, \tau] \times \R^3 \times \R^3$ and all multi-indices $|\alpha'| + |\beta'| \le 7$,
\begin{equation}\label{eq:sec3-ratio-decay}
\left|\partial_x^{\alpha'} \partial_v^{\beta'} \!\left(\frac{\mu_M(v)^{1/2}}{M(t, x, v)^{1/2}}\right)\right| \le C_1\, e^{-c_1 |v - u_0|^2},
\qquad
\frac{\mu_M(v)}{M(t, x, v)} \le C_1\, e^{-2 c_1 |v - u_0|^2}.
\end{equation}
The second bound in~\eqref{eq:sec3-ratio-decay} and the definition~\eqref{eq:triple-norm-def} imply that the fixed-Maxwellian triple norm is pointwise dominated by the local-Maxwellian triple norm uniformly on $[0, \tau] \times \R^3$:
\begin{equation}\label{eq:sec3-trnorm-dom}
\trnorm{g}{\mu_M} \le C_2 \trnorm{g}{M} \qquad \forall\, g : \R^3_v \to \R.
\end{equation}

We set $m := 6$ and $k := 6$, write the Hilbert-remainder ansatz as
\begin{equation}\label{eq:sec3-ansatz}
F^{\Kn} = \sum_{n = 0}^K \Kn^n F_n + \Kn^m F_R^{\Kn},
\qquad
f := M^{-1/2} F_R^{\Kn} = \PM f + f_\perp,
\qquad
h := \mu_M^{-1/2} F_R^{\Kn},
\end{equation}
where $f_\perp := (\IM - \PM) f$, and denote semiclassical spatial derivatives by $\DKn^\alpha := (\Kn \partial_x)^\alpha$ for $\alpha \in \N_0^3$. By the Hilbert hierarchy of Theorem~\ref{thm:povzner-hilbert}(ii), $F^{\Kn}$ solves~\eqref{eq:noncutoff-intro} if and only if $F_R^{\Kn}$ solves
\begin{equation}\label{eq:sec3-FR-pde}
\begin{aligned}
(\partial_t + v \cdot \nabla_x) F_R^{\Kn}
&= \frac{1}{\Kn}\Big(\Qncsym(M, F_R^{\Kn}) + \Qncsym(F_R^{\Kn}, M)\Big) \\
&\quad + \sum_{n = 1}^K \Kn^{n - 1}\Big(\Qncsym(F_n, F_R^{\Kn}) + \Qncsym(F_R^{\Kn}, F_n)\Big) \\
&\quad + \Kn^{m - 1}\Qncsym(F_R^{\Kn}, F_R^{\Kn}) - \Kn^{K - m}\mathcal{R}_K^{\Kn}.
\end{aligned}
\end{equation}
In the local-Maxwellian variable $f = M^{-1/2} F_R^{\Kn}$ and global-Maxwellian variable $h = \mu_M^{-1/2} F_R^{\Kn}$, with
\begin{gather*}
\Gamma_M(g_1, g_2) := M^{-1/2}\Qncsym(M^{1/2} g_1, M^{1/2} g_2),
\qquad
\Gamma_M^{\mathrm{sym}}(g_1, g_2) := \Gamma_M(g_1, g_2) + \Gamma_M(g_2, g_1), \\
\Gamma_{\mu_M}(h_1, h_2) := \mu_M^{-1/2}\Qncsym(\mu_M^{1/2} h_1, \mu_M^{1/2} h_2),
\qquad
L_h^{(1)} g := -\mu_M^{-1/2}\Qncsym(M, \mu_M^{1/2} g),
\end{gather*}
equation~\eqref{eq:sec3-FR-pde} takes the two coupled forms
\begin{equation}\label{eq:sec3-f-pde}
\begin{aligned}
(\partial_t + v \cdot \nabla_x) f + \frac{1}{\Kn} L_M f
&= -\Phi_M f + \sum_{n = 1}^K \Kn^{n - 1} \Gamma_M^{\mathrm{sym}}(M^{-1/2} F_n, f) \\
&\quad + \Kn^{m - 1} \Gamma_M(f, f) - \Kn^{K - m} M^{-1/2} \mathcal{R}_K^{\Kn},
\end{aligned}
\end{equation}
where $\Phi_M := \frac{(\partial_t + v \cdot \nabla_x) M}{2 M}$, and (since $\mu_M$ is independent of $(t, x)$)
\begin{equation}\label{eq:sec3-h-pde}
\begin{aligned}
(\partial_t + v \cdot \nabla_x) h + \frac{1}{\Kn} L_h^{(1)} h
&= \frac{1}{\Kn}\mu_M^{-1/2}\Qncsym(\mu_M^{1/2} h, M) \\
&\quad + \sum_{n = 1}^K \Kn^{n - 1} \mu_M^{-1/2}\Big(\Qncsym(F_n, \mu_M^{1/2} h) + \Qncsym(\mu_M^{1/2} h, F_n)\Big) \\
&\quad + \Kn^{m - 1} \Gamma_{\mu_M}(h, h) - \Kn^{K - m} \mu_M^{-1/2} \mathcal{R}_K^{\Kn}.
\end{aligned}
\end{equation}
Furthermore, we have $\PM L_M = 0$ and $\PM \Gamma_M(f, f) = 0$, and by polarization of collision invariants also $\PM \Gamma_M^{\mathrm{sym}}(M^{-1/2} F_n, f) = 0$. Hence applying $\PM$ to~\eqref{eq:sec3-f-pde} gives
\[
\PM\big((\partial_t + v\cdot\nabla_x) f\big) = -\PM(\Phi_M f) - \Kn^{K - m}\PM(M^{-1/2}\mathcal{R}_K^{\Kn}).
\]
Substituting $\partial_t(\PM f) = (\partial_t \PM) f + \PM(\partial_t f)$ into $(\partial_t + v\cdot\nabla_x) f_\perp = (\partial_t + v\cdot\nabla_x) f - (\partial_t + v\cdot\nabla_x)(\PM f)$ yields the exact microscopic PDE free of $\partial_t f$:
\begin{equation}\label{eq:sec3-fperp-pde}
\begin{aligned}
(\partial_t + v \cdot \nabla_x) f_\perp + \frac{1}{\Kn} L_M f_\perp
&= -(\IM - \PM)\big(v \cdot \nabla_x (\PM f)\big) + \PM(v \cdot \nabla_x f_\perp) - (\partial_t \PM) f \\
&\quad - (\IM - \PM)(\Phi_M f) + \sum_{n = 1}^K \Kn^{n - 1} \Gamma_M^{\mathrm{sym}}(M^{-1/2} F_n, f) \\
&\quad + \Kn^{m - 1} \Gamma_M(f, f) - \Kn^{K - m} (\IM - \PM)(M^{-1/2} \mathcal{R}_K^{\Kn}).
\end{aligned}
\end{equation}

\subsection{Triple-norm multiplier bound and strictly positive logarithmic initial truncation}\label{subsec:sec3-prelims}

We first record an elementary $C^1_b$ multiplier property for the anisotropic triple norm $\trnorm{\cdot}{M}$ valid uniformly for all $p > 2$ (both soft $2 < p < 4$ and hard $p \ge 4$).

\begin{lemma}[Triple-norm multiplier lemma for all $p > 2$]\label{lem:triple-multiplier}
Let $p > 2$ and let $M = M[\bar\rho, \bar u, \bar T]$ satisfy~\textup{(H1)--(H2)}. There exists a constant $C = C(p, \sup\bar\rho, T_{\min}, T_{\max}, |u_0|, \sup|\bar u - u_0|) < \infty$ such that for every $\eta \in C^1_b(\R^3_v)$ and every $u : \R^3_v \to \R$,
\begin{equation}\label{eq:sec3-multiplier}
\trnorm{\eta u}{M} \le C \big(\|\eta\|_{L^\infty(\R^3_v)} + \|\nabla_v \eta\|_{L^\infty(\R^3_v)}\big)\,\trnorm{u}{M}.
\end{equation}
\end{lemma}

\begin{proof}
The weighted $L^2$ part of~\eqref{eq:triple-norm-def} satisfies $\int \vbr{v}^{1 - 2/p}|\eta(v) u(v)|^2\dd v \le \|\eta\|_{L^\infty}^2 \trnorm{u}{M}^2$. For the fractional part, writing $\eta(v') u(v') - \eta(v) u(v) = \eta(v')(u(v') - u(v)) + (\eta(v') - \eta(v)) u(v)$ gives
\[
\big(\eta(v') u(v') - \eta(v) u(v)\big)^2 \le 2 \|\eta\|_{L^\infty}^2 \big(u(v') - u(v)\big)^2 + 2 |u(v)|^2 |\eta(v') - \eta(v)|^2.
\]
The first term contributes at most $2\|\eta\|_{L^\infty}^2 \trnorm{u}{M}^2$. For the second term, since $|v' - v| = |v - v_*|\sin(\theta/2)$, we have $|\eta(v') - \eta(v)| \le \min\big(2\|\eta\|_{L^\infty},\; \|\nabla_v \eta\|_{L^\infty} |v - v_*|\sin(\theta/2)\big)$. Set $\theta_* := \vbr{v - v_*}^{-1} \in (0, 1] \subset (0, \pi/2)$ and recall $\widetilde B_p(|v - v_*|, \cos\theta) = |v - v_*|^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)$ with $b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \lesssim \theta^{-1 - 2 s_p}$ on $(0, \pi/2]$ and $\gamma_p + 2 s_p = 1 - 2/p \in (0, 1)$. Splitting the polar integral at $\theta_*$:
\begin{itemize}
\item On $(0, \theta_*]$, since $2 - 2 s_p > 1 > 0$ and $\gamma_p + 2 > 1 > 0$,
\[
\int_0^{\theta_*} |v - v_*|^{\gamma_p + 2} \theta^{1 - 2 s_p}\dd\theta \lesssim |v - v_*|^{\gamma_p + 2} \theta_*^{2 - 2 s_p} \le \vbr{v - v_*}^{\gamma_p + 2 s_p}.
\]
\item On $(\theta_*, \pi/2]$,
\[
\int_{\theta_*}^{\pi/2} |v - v_*|^{\gamma_p} \theta^{-1 - 2 s_p}\dd\theta \lesssim |v - v_*|^{\gamma_p} \theta_*^{-2 s_p} = |v - v_*|^{\gamma_p}\vbr{v - v_*}^{2 s_p}.
\]
\end{itemize}
Integrating against $M(v_*)\dd v_*$ (splitting $|v - v_*| \le 1$, where $|v - v_*|^{\gamma_p}$ is locally integrable since $\gamma_p = 1 - 4/p > -1 > -3$, and $|v - v_*| > 1$, where $|v - v_*|^{\gamma_p}\vbr{v - v_*}^{2 s_p} \lesssim \vbr{v - v_*}^{1 - 2/p}$) yields $\iint \widetilde B_p M(v_*)|\eta(v') - \eta(v)|^2\dd\sigma\dd v_* \le C(\|\eta\|_{L^\infty}^2 + \|\nabla_v \eta\|_{L^\infty}^2)\vbr{v}^{1 - 2/p}$, proving~\eqref{eq:sec3-multiplier}.
\end{proof}

We next verify that the logarithmically truncated Hilbert datum~\eqref{eq:log-init-intro} is strictly positive everywhere while keeping the initial remainder arbitrarily high order in both local- and global-Maxwellian Sobolev norms.

\begin{lemma}[Strictly positive logarithmic initial truncation]\label{lem:log-truncation}
Under the hypotheses of Theorem~\ref{thm:povzner-hilbert}, let $\chi_1 \in C^\infty_c([0, \infty))$ satisfy $0 \le \chi_1 \le 1$, $\chi_1 \equiv 1$ on $[0, 1]$, and $\supp\chi_1 \subset [0, 2]$. Set $\eta_0 := \frac{1}{4}(\beta_{\min} - \alpha) > 0$ and $A_0 := 24 / \eta_0$ (any larger fixed constant works as well). Then there exist $\Kn_1 \in (0, \frac{1}{2}]$ and $C_{\mathrm{in}} < \infty$ (depending only on $p, \tau, S, |u_0|, \|\chi_1\|_{C^6}$, the margins of~\textup{(H1)--(H3)}, and $\sup_{[0, \tau]}\|(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty)\|_{H^S}$) such that for every $\Kn \in (0, \Kn_1]$, the initial datum $F_0^{\Kn}$ in~\eqref{eq:log-init-intro} satisfies:
\begin{enumerate}[label=(\roman*)]
\item $F_0^{\Kn}(x, v) \ge \frac{1}{2} M(0, x, v) > 0$ for all $(x, v) \in \R^3 \times \R^3$;
\item the initial remainder $F_R^{\Kn}(0) := \Kn^{-m}\big(F_0^{\Kn} - \sum_{n = 0}^K \Kn^n F_n(0)\big)$ obeys
\begin{equation}\label{eq:sec3-init-rem}
\begin{aligned}
\sum_{|\alpha'| + |\beta'| \le 6} \Big(&\big\|\DKn^{\alpha'} \partial_v^{\beta'} \big(M(0)^{-1/2} F_R^{\Kn}(0)\big)\big\|_{L^2(\R^6)} \\
&+ \big\|W_3 \DKn^{\alpha'} \partial_v^{\beta'} \big(\mu_M^{-1/2} F_R^{\Kn}(0)\big)\big\|_{L^2(\R^6)}\Big) \le C_{\mathrm{in}}\,\Kn^{19};
\end{aligned}
\end{equation}
where $W_3(v) := \vbr{v - u_0}^3$;
\item for every $2\beta + \delta_0 \in (0, \frac{1}{4 T_M})$, $\|\nabla_x F_0^{\Kn}\|_{\infty, 2\beta + \delta_0} \le C_{\mathrm{in}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $\delta \in (0, \frac{1}{4})$ small enough that both
\[
(1 - \delta)\beta_{\min} - \alpha \ge 2\eta_0
\qquad\text{and}\qquad
4\delta \beta_{\max} A_0 \le \frac{1}{4}.
\]
By Theorem~\ref{thm:povzner-hilbert}(ii), each $F_n(0)$ ($1 \le n \le K$) obeys
\[
\sum_{|\alpha'| + |\beta'| \le 6} \big\|\partial_x^{\alpha'}\partial_v^{\beta'}\big(M(0)^{-(1 - \delta)} F_n(0)\big)\big\|_{L^2_x L^\infty_v \cap L^\infty_{x, v}} \le C_\delta.
\]
Set $V_{\Kn} := \sqrt{A_0 \log(1 / \Kn)}$ (shrinking $\Kn_1 \in (0, \frac{1}{2}]$ if needed so that $V_{\Kn} \ge 1$ for all $\Kn \in (0, \Kn_1]$).

For~(i), on the support $\{|v - \bar u(0, x)| \le 2 V_{\Kn}\}$ of $\chi_1(|v - \bar u(0, x)| / V_{\Kn})$, we have
\[
\begin{aligned}
\frac{|F_n(0, x, v)|}{M(0, x, v)}
&\le C_\delta M(0, x, v)^{-\delta}
\le C'_\delta \exp\!\big(\delta \beta_{\max} |v - \bar u(0, x)|^2\big) \\
&\le C'_\delta \exp\!\big(4 \delta \beta_{\max} A_0 \log(1/\Kn)\big)
\le C'_\delta \Kn^{-1/4}.
\end{aligned}
\]
Multiplying by $\Kn^n$ ($n \ge 1$) and summing $1 \le n \le K$ yields
\[
\left|\chi_1\!\left(\frac{|v - \bar u(0, x)|}{V_{\Kn}}\right) \sum_{n = 1}^K \Kn^n F_n(0)\right| \le K C'_\delta \Kn^{3/4} M(0) \le \frac{1}{2} M(0)
\]
whenever $\Kn \le \Kn_1$, giving $F_0^{\Kn} \ge \frac{1}{2} M(0) > 0$.

For~(ii), observe that
\[
F_R^{\Kn}(0, x, v) = -\Kn^{-m}\left(1 - \chi_1\!\left(\frac{|v - \bar u(0, x)|}{V_{\Kn}}\right)\right) \sum_{n = 1}^K \Kn^n F_n(0, x, v)
\]
is supported in $\{|v - \bar u(0, x)| \ge V_{\Kn}\}$. Choose $\theta_1 > 0$ small enough that $\alpha(1 + \theta_1) \le (1 - \delta)\beta_{\min} - \frac{3}{2}\eta_0$. Using $|v - u_0|^2 \le (1 + \theta_1)|v - \bar u(0, x)|^2 + (1 + \theta_1^{-1})\|\bar u(0) - u_0\|_{L^\infty}^2$, on $\{|v - \bar u(0, x)| \ge V_{\Kn}\}$ we obtain
\begin{align*}
\mu_M(v)^{-1/2} M(0, x, v)^{1 - \delta}
&\le C \exp\!\Big(\alpha |v - u_0|^2 - (1 - \delta)\beta_{\min}|v - \bar u(0, x)|^2\Big) \\
&\le C' \exp\!\Big(-\tfrac{3}{2}\eta_0 |v - \bar u(0, x)|^2\Big) \\
&\le C' e^{-\eta_0 V_{\Kn}^2} e^{-\frac{1}{2}\eta_0 |v - \bar u(0, x)|^2}
= C' \Kn^{24} e^{-\frac{1}{2}\eta_0 |v - \bar u(0, x)|^2}
\end{align*}
since $\eta_0 A_0 = 24$. Differentiating $\DKn^{\alpha'}\partial_v^{\beta'}$ ($|\alpha'| + |\beta'| \le 6$) produces factors bounded by $C(\|\chi_1\|_{C^6}) V_{\Kn}^{-r} \le C(\|\chi_1\|_{C^6})$ (where $r \ge 0$ is the number of derivatives hitting the radial cutoff profile $\chi_1$, with $V_{\Kn} \ge 1$) and polynomial factors in $v$ (together with $W_3(v) = \vbr{v - u_0}^3$) absorbed into $e^{-\frac{1}{4}\eta_0 |v - \bar u(0, x)|^2}$. Since $\Kn^{n - m} \le \Kn^{-5}$ for $n \ge 1$ and $m = 6$, we obtain $\|W_3 \DKn^{\alpha'}\partial_v^{\beta'}(\mu_M^{-1/2} F_R^{\Kn}(0))\|_{L^2(\R^6)} \le C_{\mathrm{in}}\Kn^{24 - 5} = C_{\mathrm{in}}\Kn^{19}$. The same bound for $M(0)^{-1/2} F_R^{\Kn}(0) = (\mu_M^{1/2} / M(0)^{1/2})(\mu_M^{-1/2} F_R^{\Kn}(0))$ follows immediately from~\eqref{eq:sec3-ratio-decay}, proving~\eqref{eq:sec3-init-rem}.

For~(iii), differentiating~\eqref{eq:log-init-intro} in $x$, the term $\nabla_x M(0)$ is uniformly bounded in $\|\cdot\|_{\infty, 2\beta + \delta_0}$ because $2\beta + \delta_0 < \frac{1}{4 T_M} < \frac{1}{2 T_{\max}}$, and the remaining terms involve $\Kn^n F_n(0)$ (bounded in $\|\cdot\|_{\infty, 2\beta + \delta_0}$ by $C \Kn$) and derivatives of $\chi_1$ bounded by $C V_{\Kn}^{-1} \|\nabla_x \bar u(0)\|_{L^\infty} \le C$, giving $\|\nabla_x F_0^{\Kn}\|_{\infty, 2\beta + \delta_0} \le C_{\mathrm{in}}$.
\end{proof}

\subsection{Semiclassical two-Maxwellian a priori energy closure}\label{subsec:sec3-apriori}

To close the remainder system~\eqref{eq:sec3-f-pde}--\eqref{eq:sec3-fperp-pde} uniformly in $\Kn$, we set the polynomial velocity weight $W_3(v) := \vbr{v - u_0}^3$ (note that $\ell = 3 > \frac{3}{2} + 2 s_p + \gamma_p = \frac{5}{2} - \frac{2}{p}$ for all $p > 2$, matching the threshold of~\cite[Proposition~3.2]{AMUXY2011Hard}), introduce two descending hierarchies of positive weights $1 = \lambda_0 \gg \lambda_1 \gg \dots \gg \lambda_6 > 0$ and $1 = \tilde\lambda_0 \gg \tilde\lambda_1 \gg \dots \gg \tilde\lambda_6 > 0$ (chosen independently of $\Kn$), and define the semiclassical two-Maxwellian energy and dissipation functionals
\begin{equation}\label{eq:sec3-energy-def}
\begin{aligned}
\mathcal{E}_{\Kn}(t) &:= \sum_{|\alpha| \le 6} \|\DKn^\alpha f(t)\|_{L^2(\R^6)}^2
+ \Kn^2 \sum_{\substack{|\alpha| + |\beta| \le 6 \\ |\beta| \ge 1}} \lambda_{|\beta|} \|\DKn^\alpha \partial_v^\beta f_\perp(t)\|_{L^2(\R^6)}^2 \\
&\quad + \Kn^3 \sum_{|\alpha| + |\beta| \le 6} \tilde\lambda_{|\beta|} \|W_3 \DKn^\alpha \partial_v^\beta h(t)\|_{L^2(\R^6)}^2, \\
\mathcal{D}_{\Kn}(t) &:= \frac{1}{\Kn} \sum_{|\alpha| \le 6} \big\|(\IM - \PM) \DKn^\alpha f(t)\big\|_{L^2_x B^0_0(M)}^2
+ \Kn \sum_{\substack{|\alpha| + |\beta| \le 6 \\ |\beta| \ge 1}} \lambda_{|\beta|} \big\|\DKn^\alpha \partial_v^\beta f_\perp(t)\big\|_{L^2_x B^0_0(M)}^2 \\
&\quad + \Kn^2 \sum_{|\alpha| + |\beta| \le 6} \tilde\lambda_{|\beta|} \big\|W_3 \DKn^\alpha \partial_v^\beta h(t)\big\|_{L^2_x B^0_0(M)}^2,
\end{aligned}
\end{equation}
where $\|g\|_{L^2_x B^0_0(M)}^2 := \int_{\R^3} \trnorm{g(x, \cdot)}{M(t, x, \cdot)}^2 \dd x$ (uniformly equivalent on $[0, \tau] \times \R^3$ to the fixed unit-Maxwellian Hilbert norm $\|g\|_{L^2_x B^0_0(M_1)}^2$ by Propositions~\ref{prop:kummer-coercivity} and~\ref{prop:vel-commutators}(3)), and we denote the three dissipation tiers in~\eqref{eq:sec3-energy-def} by
\begin{gather*}
\mathcal{D}_f(t) := \sum_{|\alpha| \le 6} \big\|(\IM - \PM)\DKn^\alpha f(t)\big\|_{L^2_x B^0_0(M)}^2,
\qquad
\mathcal{D}_{f_\perp}(t) := \sum_{\substack{|\alpha| + |\beta| \le 6 \\ |\beta| \ge 1}} \lambda_{|\beta|} \big\|\DKn^\alpha \partial_v^\beta f_\perp(t)\big\|_{L^2_x B^0_0(M)}^2, \\
\mathcal{D}_h(t) := \sum_{|\alpha| + |\beta| \le 6} \tilde\lambda_{|\beta|} \big\|W_3 \DKn^\alpha \partial_v^\beta h(t)\big\|_{L^2_x B^0_0(M)}^2.
\end{gather*}
We write
\[
\|h\|_{H^6_{3, \Kn}}^2 := \sum_{|\alpha| + |\beta| \le 6} \|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2(\R^6)}^2,
\qquad
\|h\|_{B^6_{3, \Kn}}^2 := \sum_{|\alpha| + |\beta| \le 6} \|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2_x B^0_0(M)}^2,
\]
and define the unscaled fixed-frame spaces $H^6_3(\R^6)$ and $B^6_3(\R^6)$ by the same sums with $\partial_x^\alpha$ in place of $\DKn^\alpha$ and the fixed equivalent form norm $B^0_0(M_1)$ in place of $B^0_0(M)$ (so $C([0, T_1]; H^6_3(\R^6))$ and $L^2([0, T_1]; B^6_3(\R^6))$ are standard Bochner spaces on a fixed Hilbert space).

\begin{proposition}[Semiclassical two-Maxwellian a priori energy closure]\label{prop:semiclassical-apriori}
Under the hypotheses of Theorem~\ref{thm:povzner-hilbert}, there exist fixed hierarchical weights $1 = \lambda_0 > \lambda_1 > \dots > \lambda_6 > 0$ and $1 = \tilde\lambda_0 > \tilde\lambda_1 > \dots > \tilde\lambda_6 > 0$, a threshold $\Kn_2 \in (0, \Kn_1]$, and constants $c_*, C_* > 0$---all depending only on $p, \tau, S, |u_0|, \|\chi_1\|_{C^6}$, the margins of~\textup{(H1)--(H3)}, and $\sup_{t \in [0, \tau]} \|(\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty)(t)\|_{H^S(\R^3)}$---such that for every $\Kn \in (0, \Kn_2]$ and every solution $F_R^{\Kn}$ of~\eqref{eq:sec3-FR-pde} on an interval $[0, T_1] \subset [0, \tau]$ with $h = \mu_M^{-1/2} F_R^{\Kn} \in C([0, T_1]; H^6_3(\R^6)) \cap L^2([0, T_1]; B^6_3(\R^6))$, the energy~\eqref{eq:sec3-energy-def} satisfies the differential inequality
\begin{equation}\label{eq:sec3-energy-ineq}
\frac{\dd}{\dd t} \mathcal{E}_{\Kn}(t) + c_* \mathcal{D}_{\Kn}(t)
\le C_* \mathcal{E}_{\Kn}(t) + C_* \Kn\,\mathcal{E}_{\Kn}(t)^{1/2} \mathcal{D}_{\Kn}(t) + C_* \Kn^{2(K - m)}
\end{equation}
(in the integral sense on $[0, T_1]$, where $2(K - m) = 4$). In particular, if $\mathcal{E}_{\Kn}(0) \le C_{\mathrm{in}}^2 \Kn^{20}$ and $\Kn \in (0, \Kn_0]$ with $\Kn_0 \le \Kn_2$ small enough, then
\begin{equation}\label{eq:sec3-apriori-closed}
\sup_{t \in [0, T_1]} \mathcal{E}_{\Kn}(t) + \frac{c_*}{2} \int_0^{T_1} \mathcal{D}_{\Kn}(t)\dd t \le C_{\mathrm{cl}}\,\Kn^4,
\end{equation}
where $C_{\mathrm{cl}} := 2 e^{C_* \tau}(C_{\mathrm{in}}^2 + C_* \tau)$ is independent of $\Kn$ and $T_1 \in (0, \tau]$.
\end{proposition}

\begin{proof}
Throughout the proof, $C$ denotes a constant independent of $\Kn$ (and independent of the yet-to-be-chosen hierarchical ratios $\lambda_r / \lambda_{r - 1}$, $\tilde\lambda_r / \tilde\lambda_{r - 1}$ and radius $R_0$ throughout the linear absorption steps; in the nonlinear bounds, converting between unweighted sums and the weighted energy/dissipation introduces factors of $\tilde\lambda_6^{-1}$ and $\lambda_6^{-1}$, which are absorbed because $\Kn_0$ is chosen last after the hierarchy is fixed). We fix the high-velocity cutoff radius
\[
\Lambda_0 := \Kn^{-1/4},
\qquad
\chi_{\Lambda_0}(v) := \chi_1\!\left(\frac{|v - u_0|}{\Lambda_0}\right),
\]
so that $\chi_{\Lambda_0} \equiv 1$ on $\{|v - u_0| \le \Lambda_0\}$ and $\supp(1 - \chi_{\Lambda_0}) \subset \{|v - u_0| \ge \Lambda_0\}$. Note also the semiclassical 3D Sobolev embedding: for any $u \in H^2(\R^3_x)$, scaling $x = \Kn y$ gives
\begin{equation}\label{eq:sec3-semi-sobolev}
\|u\|_{L^\infty(\R^3_x)} \le C \Kn^{-3/2} \sum_{|\gamma| \le 2} \|\DKn^\gamma u\|_{L^2(\R^3_x)}.
\end{equation}
In particular, by~\eqref{eq:sec3-energy-def} and $\trnorm{u}{\mu_M} \le C \|W_3 u\|_{H^1_v}$ (since $s_p < \frac{1}{2} < 1$ and $\frac{\gamma_p}{2} + s_p = \frac{1}{2} - \frac{1}{p} < 3$), for every $|\alpha_1| + |\beta_1| \le 3$ (so $|\alpha_1| + 2 + |\beta_1| + 1 \le 6$),
\begin{equation}\label{eq:sec3-h-LinfL2}
\big\|\DKn^{\alpha_1} \partial_v^{\beta_1} h\big\|_{L^\infty_x B^0_0(\mu_M)} + \big\|W_3 \DKn^{\alpha_1} \partial_v^{\beta_1} h\big\|_{L^\infty_x L^2_v}
\le C \Kn^{-3/2} \|h\|_{H^6_{3, \Kn}}
\le C \Kn^{-3} \mathcal{E}_{\Kn}^{1/2},
\end{equation}
while for every $|\alpha_2| + |\beta_2| \le 6$, $\|W_3 \DKn^{\alpha_2}\partial_v^{\beta_2} h\|_{L^2_x B^0_0(M)} \le \tilde\lambda_{|\beta_2|}^{-1/2} \Kn^{-1} \mathcal{D}_{\Kn}^{1/2}$.

Note also the projection-commutator identity for $|\alpha| \le 6$: because $\DKn^{\alpha_1} = \Kn^{|\alpha_1|} \partial_x^{\alpha_1}$ carries at least one factor of $\Kn$ for $|\alpha_1| \ge 1$ and $\partial_x^{\alpha_1} \PM$ acts via smooth Gaussian moments,
\begin{equation}\label{eq:sec3-PM-comm}
\DKn^\alpha f_\perp = (\IM - \PM) \DKn^\alpha f - [\DKn^\alpha, \PM] f,
\qquad
\big\|[\DKn^\alpha, \PM] f\big\|_{L^2_x B^0_0(M)} \le C \Kn \sum_{\alpha' < \alpha} \|\DKn^{\alpha'} f\|_{L^2(\R^6)}.
\end{equation}

We estimate the three energy tiers in turn.

\medskip
\noindent\emph{Step 1: Pure spatial hierarchy $\DKn^\alpha f$ ($|\alpha| \le 6$, $|\beta| = 0$).}
Apply $\DKn^\alpha$ to~\eqref{eq:sec3-f-pde} and take the $L^2(\R^6)$ inner product with $\DKn^\alpha f$. Since $\langle v \cdot \nabla_x \DKn^\alpha f, \DKn^\alpha f \rangle = 0$, we obtain
\begin{equation}\label{eq:sec3-step1-id}
\frac{1}{2}\frac{\dd}{\dd t}\|\DKn^\alpha f\|_{L^2}^2 + \frac{1}{\Kn}\big\langle L_M(\DKn^\alpha f),\, \DKn^\alpha f \big\rangle
= I_{\alpha}^{\mathrm{comm}} + I_{\alpha}^{\Phi} + I_{\alpha}^{\mathrm{Hilb}} + I_{\alpha}^{\mathrm{nl}} + I_{\alpha}^{\mathrm{rem}},
\end{equation}
where the five right-hand terms correspond respectively to $-\frac{1}{\Kn}[\DKn^\alpha, L_M] f$, $-\DKn^\alpha(\Phi_M f)$, the $F_n$-linearized sum, the quadratic nonlinearity, and the Hilbert residual.
\begin{itemize}
\item \emph{Spectral-gap coercivity:} By Proposition~\ref{prop:vel-commutators}(3) (equivalently~\cite[Proposition~2.1]{AMUXY2012Soft}, transported via $V = (v - \bar u) / \sqrt{\bar T}$ with uniform bounds from~(H1)--(H2)),
\[
\frac{1}{\Kn}\big\langle L_M(\DKn^\alpha f),\, \DKn^\alpha f \big\rangle \ge \frac{c_0}{\Kn} \big\|(\IM - \PM) \DKn^\alpha f\big\|_{L^2_x B^0_0(M)}^2.
\]
\item \emph{Spatial $L_M$-commutator $I_{\alpha}^{\mathrm{comm}}$:} Expanding $I_{\alpha}^{\mathrm{comm}} = -\sum_{0 < \alpha_1 \le \alpha} \binom{\alpha}{\alpha_1} \Kn^{|\alpha_1| - 1} \langle (\partial_x^{\alpha_1} L_M) g,\, \phi \rangle$ with $g := \DKn^{\alpha - \alpha_1} f$ and $\phi := \DKn^\alpha f$, write $j := |\alpha_1| \ge 1$ and split $g = \PM g + g_\perp$, $\phi = \PM \phi + \phi_\perp$ (here $g_\perp := (\IM - \PM) g$, $\phi_\perp := (\IM - \PM) \phi$).
\begin{itemize}
\item For $j = 1$ ($\alpha_1 = e_i$): differentiating the identity $L_M(\PM g) \equiv 0$ in $x_i$ gives $(\partial_{x_i} L_M)(\PM g) = -L_M((\partial_{x_i} \PM) g) \perp \ker L_M$. Hence the $(\PM g, \PM \phi)$ pairing vanishes identically. Moreover, by symmetry of $L_M$ and the standard upper bound $|\langle L_M u, w \rangle| \le C \trnorm{u}{M} \trnorm{w}{M}$, both mixed pairings obey
\[
\big|\langle (\partial_{x_i} L_M)(\PM g),\, \phi_\perp \rangle\big| + \big|\langle (\partial_{x_i} L_M) g_\perp,\, \PM \phi \rangle\big|
\le C\big(\|g\|_{L^2} \|\phi_\perp\|_{L^2_x B^0_0} + \|g_\perp\|_{L^2_x B^0_0} \|\phi\|_{L^2}\big),
\]
bounded by $\frac{\delta}{\Kn}(\|g_\perp\|_{L^2_x B^0_0}^2 + \|\phi_\perp\|_{L^2_x B^0_0}^2) + C_\delta \Kn(\|g\|_{L^2}^2 + \|\phi\|_{L^2}^2)$.
\item For general $j = |\alpha_1| \ge 1$ on the $(\perp, \perp)$ pairing (and all pairings for $j \ge 2$): writing $L_M u = M^{-1/2}\mathcal{B}(x)(M^{1/2} u)$ with $\mathcal{B}(x) F := -\Qncsym(M, F) - \Qncsym(F, M)$, Leibniz's rule gives
\[
(\partial_x^{\alpha_1} L_M) u = \sum_{\gamma_1 + \gamma_2 + \gamma_3 = \alpha_1} \binom{\alpha_1}{\gamma_1, \gamma_2, \gamma_3} w_{\gamma_1} \Big(M^{-1/2}(\partial_x^{\gamma_2}\mathcal{B}) M^{1/2}\Big)(w_{\gamma_3} u),
\]
where $w_\gamma := M^{-1/2}\partial_x^\gamma(M^{1/2})$ (or $M^{1/2}\partial_x^\gamma(M^{-1/2})$) is a smooth polynomial of degree $\le 2|\gamma|$ in $v$, while $\partial_x^{\gamma_2} M / M^{1/2}$ decays like $M^{1/3}$ so $|\langle M^{-1/2}(\partial_x^{\gamma_2}\mathcal{B}) M^{1/2} u_1, u_2 \rangle| \le C \trnorm{u_1}{M} \trnorm{u_2}{M}$ by~\cite[Proposition~2.3]{AMUXY2011Hard}. For $j \ge 2$, any $\PM g$ or $\PM \phi$ factor has Gaussian decay $M^{1/2}$ that absorbs its polynomial factor $w_{\gamma_i}$, so on $\{|v - u_0| \le 2\Lambda_0\}$ only the remaining factor acts on the perpendicular slot (with $\Kn^{j - 1} \Lambda_0^{2 j} = \Kn^{j/2 - 1} \le 1$ since $j \ge 2$), giving $\frac{\delta}{\Kn}(\|g_\perp\|_{L^2_x B^0_0}^2 + \|\phi_\perp\|_{L^2_x B^0_0}^2) + C_\delta \Kn(\|g\|_{L^2}^2 + \|\phi\|_{L^2}^2)$ plus exponentially small tails from $\{|v - u_0| \ge \Lambda_0\}$. To bound $\Kn^{j - 1} \trnorm{w_{\gamma_3} g_\perp}{M} \trnorm{w_{\gamma_1} \phi_\perp}{M}$ for every $j \ge 1$, split $g_\perp = \chi_{\Lambda_0} g_\perp + (1 - \chi_{\Lambda_0}) g_\perp$ and $\phi_\perp = \chi_{\Lambda_0} \phi_\perp + (1 - \chi_{\Lambda_0}) \phi_\perp$:
\begin{enumerate}[label=(\alph*)]
\item On $\{|v - u_0| \le 2\Lambda_0\}$, $\eta_1 := w_{\gamma_3} \chi_{\Lambda_0}$ obeys $\|\eta_1\|_{L^\infty} + \|\nabla_v \eta_1\|_{L^\infty} \le C \Lambda_0^{2|\gamma_3|}$ (since $|\nabla_v \chi_{\Lambda_0}| \lesssim \Lambda_0^{-1}$), so Lemma~\ref{lem:triple-multiplier} gives $\trnorm{w_{\gamma_3} \chi_{\Lambda_0} g_\perp}{M} \le C \Lambda_0^{2|\gamma_3|} \trnorm{g_\perp}{M}$, and similarly for $\phi_\perp$. Multiplying by $\Kn^{j - 1}$ and using $|\gamma_1| + |\gamma_3| \le j$ with $\Lambda_0 = \Kn^{-1/4}$ gives
\[
C \Kn^{j - 1} \Lambda_0^{2 j} \|g_\perp\|_{L^2_x B^0_0} \|\phi_\perp\|_{L^2_x B^0_0}
= C \Kn^{\frac{j}{2} - 1} \|g_\perp\|_{L^2_x B^0_0} \|\phi_\perp\|_{L^2_x B^0_0}
\le C \Kn^{-1/2}\big(\|g_\perp\|_{L^2_x B^0_0}^2 + \|\phi_\perp\|_{L^2_x B^0_0}^2\big),
\]
which for $\Kn \le \Kn_2$ is absorbed into $\frac{\delta}{\Kn}(\|g_\perp\|_{L^2_x B^0_0}^2 + \|\phi_\perp\|_{L^2_x B^0_0}^2)$ with at least $\Kn^{1/2}$ to spare.
\item On $\{|v - u_0| \ge \Lambda_0\}$, write $\phi_\perp = \DKn^\alpha\big(\frac{\mu_M^{1/2}}{M^{1/2}} h\big) - \PM \DKn^\alpha f$. By~\eqref{eq:sec3-ratio-decay}, every coefficient $\tilde\eta := (1 - \chi_{\Lambda_0}) w_{\gamma_1} \DKn^{\alpha'}(\mu_M^{1/2} / M^{1/2})$ satisfies $\|\tilde\eta\|_{L^\infty} + \|\nabla_v \tilde\eta\|_{L^\infty} \le C e^{-\frac{c_1}{2}\Lambda_0^2} = C e^{-\frac{c_1}{2}\Kn^{-1/2}}$ (and similarly $(1 - \chi_{\Lambda_0}) w_{\gamma_1} \PM \phi$ has $B^0_0$ norm $\le C e^{-\frac{\beta_{\min}}{4}\Kn^{-1/2}}\|\phi\|_{L^2}$). Applying Lemma~\ref{lem:triple-multiplier} (together with $W_3^{-1} \in C^1_b(\R^3_v)$, so $\|\DKn^{\alpha'} h\|_{L^2_x B^0_0} \le C \|W_3 \DKn^{\alpha'} h\|_{L^2_x B^0_0}$) yields
\[
\big\|w_{\gamma_1}(1 - \chi_{\Lambda_0})\phi_\perp\big\|_{L^2_x B^0_0}
\le C e^{-\frac{c_1}{2}\Kn^{-1/2}} \sum_{\alpha' \le \alpha} \|W_3 \DKn^{\alpha'} h\|_{L^2_x B^0_0} + C e^{-\frac{\beta_{\min}}{4}\Kn^{-1/2}}\|\phi\|_{L^2},
\]
and analogously for $g_\perp$. Since $e^{-\frac{c_1}{2}\Kn^{-1/2}}$ decays faster than any power of $\Kn$, Cauchy--Schwarz absorbs every tail pairing into $\frac{\delta}{\Kn}(\|g_\perp\|_{L^2_x B^0_0}^2 + \|\phi_\perp\|_{L^2_x B^0_0}^2) + \delta \Kn^2 \sum_{\alpha' \le \alpha} \|W_3 \DKn^{\alpha'} h\|_{L^2_x B^0_0}^2 + C \mathcal{E}_{\Kn}$.
\end{enumerate}
\end{itemize}
\item \emph{Cubic streaming weight $I_{\alpha}^{\Phi}$:} Write $I_{\alpha}^{\Phi} = -\sum_{\alpha_1 + \alpha_2 = \alpha} \binom{\alpha}{\alpha_1} \langle (\DKn^{\alpha_1}\Phi_M) \DKn^{\alpha_2} f,\, \DKn^\alpha f \rangle$, noting $|\DKn^{\alpha_1}\Phi_M(t, x, v)| \le C \Kn^{|\alpha_1|}\vbr{v}^3$. Splitting $\DKn^{\alpha_2} f$ and $\DKn^\alpha f$ via $\PM + (\IM - \PM)$, every pairing involving $\PM$ has Gaussian decay $M^{1/2}$ absorbing $\vbr{v}^3$, giving $\le C \mathcal{E}_{\Kn}$. On the $(\perp, \perp)$ pairing, split at $|v - u_0| = \Lambda_0 = \Kn^{-1/4}$:
\begin{itemize}
\item On $\{|v - u_0| \le \Lambda_0\}$, since $1 - \frac{2}{p} \in (0, 1)$, we have $\vbr{v}^3 \le C \Lambda_0^{2 + 2/p} \vbr{v}^{1 - 2/p} = C \Kn^{-\frac{1}{2} - \frac{1}{2p}} \vbr{v}^{1 - 2/p} \le C \Kn^{-3/4}\vbr{v}^{1 - 2/p} \ll \frac{\delta}{\Kn}\vbr{v}^{1 - 2/p}$, absorbed directly into $\frac{\delta}{\Kn}\mathcal{D}_f$.
\item On $\{|v - u_0| > \Lambda_0\}$, converting via~\eqref{eq:sec3-ratio-decay} and integrating in $v$ at each fixed $x \in \R^3$ gives
\[
\begin{aligned}
\int_{|v - u_0| > \Lambda_0} \vbr{v}^3 |(\IM - \PM)\DKn^{\alpha'} f|^2\dd v
&\le C e^{-c_1 \Kn^{-1/2}}\sum_{\alpha'' \le \alpha'} \|\DKn^{\alpha''} h\|_{L^2_v}^2 \\
&\quad + C e^{-\frac{\beta_{\min}}{2}\Kn^{-1/2}}\|\DKn^{\alpha'} f\|_{L^2_v}^2,
\end{aligned}
\]
which after $x$-integration is absorbed into $C \mathcal{E}_{\Kn}$ since $e^{-c_1 \Kn^{-1/2}} \ll \Kn^3$.
\end{itemize}
\item \emph{Hilbert cross-terms $I_{\alpha}^{\mathrm{Hilb}}$:} For $n = 1$ with zero derivatives on $M$ and $F_1$, conservation of collision invariants gives $\Gamma_M^{\mathrm{sym}}(M^{-1/2} F_1, \DKn^\alpha f) \perp \ker L_M$, so it pairs solely with $(\IM - \PM)\DKn^\alpha f$. Since $M^{-1/2} F_1$ obeys uniform $M^{1/3}$ Gaussian bounds by Theorem~\ref{thm:povzner-hilbert}(ii),~\cite[Proposition~2.3]{AMUXY2011Hard} gives
\[
\begin{aligned}
\big|\langle \Gamma_M^{\mathrm{sym}}(M^{-1/2} F_1, \DKn^\alpha f),\, (\IM - \PM)\DKn^\alpha f \rangle\big|
&\le C\big(\|\DKn^\alpha f\|_{L^2} + \|(\IM - \PM)\DKn^\alpha f\|_{L^2_x B^0_0}\big) \\
&\quad \times \|(\IM - \PM)\DKn^\alpha f\|_{L^2_x B^0_0},
\end{aligned}
\]
which is bounded by $\frac{\delta}{\Kn}\|(\IM - \PM)\DKn^\alpha f\|_{L^2_x B^0_0}^2 + C_\delta \Kn \|\DKn^\alpha f\|_{L^2}^2$ (for $\Kn \le \Kn_2$). All terms with $n \ge 2$ or with at least one spatial derivative hitting $M$ or $F_n$ carry an explicit factor $\Kn^r$ ($r \ge 1$) and polynomial weight $\vbr{v}^{2 r}$, and are absorbed identically to $I_{\alpha}^{\mathrm{comm}}$ via the $\Lambda_0 = \Kn^{-1/4}$ cutoff.
\item \emph{Nonlinear term $I_{\alpha}^{\mathrm{nl}}$:} Rewrite the nonlinearity via the exact global-Maxwellian identity $\Gamma_M(f, f) = \psi_0 \Gamma_{\mu_M}(h, h)$, where $\psi_0 := \mu_M^{1/2} / M^{1/2}$ obeys~\eqref{eq:sec3-ratio-decay}. Expanding $\DKn^\alpha\big(\psi_0 \Gamma_{\mu_M}(h, h)\big)$ by Leibniz's rule gives a sum of terms
\[
\Kn^{m - 1 + |\gamma_0|} \big\langle \Gamma_{\mu_M}(\DKn^{\alpha_1} h,\, \DKn^{\alpha_2} h),\, \psi_{\gamma_0} \DKn^\alpha f \big\rangle
\]
with $\gamma_0 + \alpha_1 + \alpha_2 = \alpha$ and $\psi_{\gamma_0} := \partial_x^{\gamma_0}\psi_0$ obeying $\|\psi_{\gamma_0}\|_{L^\infty} + \|\nabla_v \psi_{\gamma_0}\|_{L^\infty} \le C$. We apply the symmetric AMUXY trilinear bound for the fixed global Maxwellian $\mu_M$~\cite[Proposition~2.3]{AMUXY2011Hard} (valid for all $p > 2$ since $s_p \in (0, \frac{1}{2})$ and $\gamma_p + 2 s_p > 0$),
\begin{equation}\label{eq:sec3-amuxy-trilin}
\big|\langle \Gamma_{\mu_M}(g_1, g_2),\, g_3 \rangle_{L^2(\R^3_v)}\big| \le C \Big(\|g_1\|_{L^2_{s_p + \gamma_p/2}} \trnorm{g_2}{\mu_M} + \trnorm{g_1}{\mu_M} \|g_2\|_{L^2_{s_p + \gamma_p/2}}\Big) \trnorm{g_3}{\mu_M}.
\end{equation}
By symmetry of~\eqref{eq:sec3-amuxy-trilin} in $(g_1, g_2)$, we may assume without loss of generality that $|\alpha_1| \le 3$. Using~\eqref{eq:sec3-h-LinfL2} for $\DKn^{\alpha_1} h$ (which bounds both $L^\infty_x L^2_{s_p + \gamma_p/2}$ and $L^\infty_x B^0_0(\mu_M)$ by $C \Kn^{-3}\mathcal{E}_{\Kn}^{1/2}$) and~\eqref{eq:sec3-trnorm-dom} for $\DKn^{\alpha_2} h$ (bounding both $L^2_x B^0_0(\mu_M)$ and $L^2_x L^2_{s_p + \gamma_p/2}$ by $C \|W_3 \DKn^{\alpha_2} h\|_{L^2_x B^0_0(M)} \le C \Kn^{-1}\mathcal{D}_{\Kn}^{1/2}$), the product of the first two factors is $\le C \Kn^{-4}\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn}^{1/2}$. For the third slot:
\begin{itemize}
\item When $\gamma_0 = 0$, pairing each $(\alpha_1, \alpha_2)$ with $(\alpha_2, \alpha_1)$ (which carry equal binomial coefficients $\binom{\alpha}{\alpha_1} = \binom{\alpha}{\alpha_2}$), conservation of collision invariants implies that the symmetrized sum $\psi_0\big(\Gamma_{\mu_M}(\DKn^{\alpha_1} h, \DKn^{\alpha_2} h) + \Gamma_{\mu_M}(\DKn^{\alpha_2} h, \DKn^{\alpha_1} h)\big) \perp \ker L_M$, so $\DKn^\alpha f$ may be replaced by $(\IM - \PM)\DKn^\alpha f$, and Lemma~\ref{lem:triple-multiplier} with~\eqref{eq:sec3-trnorm-dom} gives $\|\psi_0 (\IM - \PM)\DKn^\alpha f\|_{L^2_x B^0_0(\mu_M)} \le C \|(\IM - \PM)\DKn^\alpha f\|_{L^2_x B^0_0(M)} \le C \Kn^{1/2}\mathcal{D}_{\Kn}^{1/2}$. Multiplying by $\Kn^{m - 1}$ gives $C \Kn^{m - 9/2}\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn} = C \Kn^{3/2}\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn}$.
\item When $|\gamma_0| \ge 1$, writing $\DKn^\alpha f = \DKn^\alpha(\psi_0 h)$ and applying Lemma~\ref{lem:triple-multiplier} with~\eqref{eq:sec3-trnorm-dom} gives $\|\psi_{\gamma_0}\DKn^\alpha f\|_{L^2_x B^0_0(\mu_M)} \le C \sum_{\alpha' \le \alpha}\|W_3 \DKn^{\alpha'} h\|_{L^2_x B^0_0(M)} \le C \Kn^{-1}\mathcal{D}_{\Kn}^{1/2}$; using the extra $\Kn^{|\gamma_0|} \le \Kn$ (for $\Kn \in (0, 1]$) yields $C \Kn^{m - 5}\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn} = C \Kn\,\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn}$.
\end{itemize}
\item \emph{Hilbert residual $I_{\alpha}^{\mathrm{rem}}$:} By Theorem~\ref{thm:povzner-hilbert}(ii), $\|\DKn^\alpha(M^{-1/2}\mathcal{R}_K^{\Kn})\|_{L^2(\R^6)} \le C$, so $|I_{\alpha}^{\mathrm{rem}}| \le \frac{1}{2}\|\DKn^\alpha f\|_{L^2}^2 + C \Kn^{2(K - m)}$.
\end{itemize}

\medskip
\noindent\emph{Step 2: Microscopic mixed-derivative hierarchy $\Kn^2 \lambda_{|\beta|} \DKn^\alpha \partial_v^\beta f_\perp$ ($|\alpha| + |\beta| \le 6$, $|\beta| \ge 1$).}
Apply $\DKn^\alpha \partial_v^\beta$ to~\eqref{eq:sec3-fperp-pde} and take the $L^2(\R^6)$ inner product with $\Kn^2 \lambda_{|\beta|} \DKn^\alpha \partial_v^\beta f_\perp$.
\begin{itemize}
\item \emph{Transport commutator:} Because $[\partial_v^\beta, v \cdot \nabla_x]\DKn^\alpha f_\perp = \Kn^{-1} \sum_{j : \beta_j \ge 1} \beta_j \DKn^{\alpha + e_j}\partial_v^{\beta - e_j} f_\perp$ (preserving $|\alpha + e_j| + |\beta - e_j| = |\alpha| + |\beta| \le 6$ while lowering $|\beta|$ by~$1$), multiplying by $\Kn^2 \lambda_{|\beta|} \DKn^\alpha \partial_v^\beta f_\perp$ gives
\[
\begin{aligned}
\Kn \lambda_{|\beta|} \sum_{j : \beta_j \ge 1} \beta_j \big|\langle \DKn^{\alpha + e_j}\partial_v^{\beta - e_j} f_\perp,\, \DKn^\alpha \partial_v^\beta f_\perp \rangle\big|
&\le \delta \Kn \lambda_{|\beta|} \|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2}^2 \\
&\quad + C_\delta \Kn \lambda_{|\beta|} \sum_{j : \beta_j \ge 1} \|\DKn^{\alpha + e_j}\partial_v^{\beta - e_j} f_\perp\|_{L^2}^2.
\end{aligned}
\]
When $|\beta| \ge 2$, $|\beta - e_j| = |\beta| - 1 \ge 1$, so choosing $\lambda_{|\beta|} / \lambda_{|\beta| - 1}$ sufficiently small absorbs the second term into $c_0 \Kn \lambda_{|\beta| - 1} \|\DKn^{\alpha + e_j}\partial_v^{\beta - e_j} f_\perp\|_{L^2_x B^0_0}^2$. When $|\beta| = 1$, using~\eqref{eq:sec3-PM-comm} bounds $\|\DKn^{\alpha + e_j} f_\perp\|_{L^2}^2 \le 2\|(\IM - \PM)\DKn^{\alpha + e_j} f\|_{L^2}^2 + C \Kn^2 \mathcal{E}_{\Kn}$, so multiplying by $\Kn \lambda_1$ is absorbed into $\frac{c_0}{\Kn}\|(\IM - \PM)\DKn^{\alpha + e_j} f\|_{L^2_x B^0_0}^2$ (with $\Kn^2$ to spare) plus $C \Kn^3 \mathcal{E}_{\Kn}$.
\item \emph{Coercivity of $\Kn \lambda_{|\beta|} L_M(\DKn^\alpha \partial_v^\beta f_\perp)$:} Unlike $f_\perp$, the velocity derivative $\DKn^\alpha \partial_v^\beta f_\perp$ need not lie in $(\ker L_M)^\perp$. However, integrating $\partial_v^\beta$ by parts onto each smooth Gaussian basis function $\psi_r M^{1/2}$ of $\ker L_M$ gives
\[
\big\|\PM(\DKn^\alpha \partial_v^\beta f_\perp)\big\|_{L^2_v}
\le C_\beta \|\DKn^\alpha f_\perp\|_{L^2_v}
\le C_\beta \|(\IM - \PM)\DKn^\alpha f\|_{L^2_v} + C_\beta \Kn \sum_{\alpha' < \alpha} \|\DKn^{\alpha'} f\|_{L^2_v}
\]
by~\eqref{eq:sec3-PM-comm}. Since $\trnorm{u}{M}^2 \le 2\trnorm{(\IM - \PM) u}{M}^2 + C\|\PM u\|_{L^2_v}^2$, we deduce
\begin{align*}
\Kn \lambda_{|\beta|} \big\langle L_M(\DKn^\alpha \partial_v^\beta f_\perp),\, \DKn^\alpha \partial_v^\beta f_\perp \big\rangle
&\ge \frac{c_0}{2} \Kn \lambda_{|\beta|} \|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2_x B^0_0}^2 \\
&\quad - C_\beta \Kn \lambda_{|\beta|} \|(\IM - \PM)\DKn^\alpha f\|_{L^2}^2 - C_\beta \Kn^3 \lambda_{|\beta|} \mathcal{E}_{\Kn},
\end{align*}
where the second term is absorbed by $\frac{c_0}{\Kn}\|(\IM - \PM)\DKn^\alpha f\|_{L^2_x B^0_0}^2$ and the third is $O(\Kn^3)\mathcal{E}_{\Kn}$.
\item \emph{Velocity and spatial commutators with $L_M$:} By Proposition~\ref{prop:vel-commutators}(3) (the self-contained local-Maxwellian velocity commutator~\eqref{eq:sec2-LM-comm}),
\[
\begin{aligned}
\Kn \lambda_{|\beta|} \big|\langle [\partial_v^\beta, L_M]\DKn^\alpha f_\perp,\, \DKn^\alpha \partial_v^\beta f_\perp \rangle\big|
&\le \delta \Kn \lambda_{|\beta|} \sum_{|\beta'| = |\beta|} \|\DKn^\alpha \partial_v^{\beta'} f_\perp\|_{L^2_x B^0_0}^2 \\
&\quad + C_\delta \Kn \lambda_{|\beta|} \sum_{|\beta'| < |\beta|} \|\DKn^\alpha \partial_v^{\beta'} f_\perp\|_{L^2_x B^0_0}^2.
\end{aligned}
\]
The lower-order terms with $1 \le |\beta'| < |\beta|$ are absorbed by choosing $\lambda_{|\beta|} \ll \lambda_{|\beta'|}$, while the $|\beta'| = 0$ term is bounded via~\eqref{eq:sec3-PM-comm} by $C_\delta \Kn \lambda_{|\beta|} \|(\IM - \PM)\DKn^\alpha f\|_{L^2_x B^0_0}^2 + C_\delta \Kn^3 \lambda_{|\beta|} \mathcal{E}_{\Kn}$ and absorbed by Step~1. For spatial and mixed commutators in $\Kn \lambda_{|\beta|} [\DKn^\alpha, L_M]\partial_v^\beta f_\perp$ and $\Kn \lambda_{|\beta|} [\DKn^\alpha, [\partial_v^\beta, L_M]] f_\perp$ (as well as the differentiated local Hilbert cross-terms below), we use the exact detailed-balance form $\Gamma_M(g_1, g_2)(v) = \iint \widetilde B_p M(v_*)^{1/2}\big(g_1(v'_*) g_2(v') - g_1(v_*) g_2(v)\big)\dd\sigma\dd v_*$: differentiating $\DKn^\alpha \partial_v^\beta$ at fixed relative velocity $u = v - v_*$ moves every derivative hitting the coefficient onto $M(v_*)^{1/2}$ (producing polynomials of bounded degree in $(v_* - \bar u)/\sqrt{\bar T}$ times $M(v_*)^{1/2}$, with each spatial derivative $\DKn^{e_i}$ carrying a full factor $\Kn$). Rescaling to the unit frame $V = (v - \bar u)/\sqrt{\bar T}$, expanding each polynomial times $M_1^{1/2}$ in the finite Hermite basis $\{\partial_V^\gamma M_1^{1/2}\}$, and invoking the differentiated-Maxwellian trilinear estimate~\cite[Section~6.1, Eq.~(6.6)]{GressmanStrain2011} (valid for all $p > 2$ since $\gamma_p + 2 s_p > 0$), where for any fixed multi-index $\gamma \in \N_0^3$ the operator $\Gamma_\gamma(g_1, g_2)(V) := \iint \widetilde B_p(|V - V_*|, \cos\theta)\, (\partial_V^\gamma M_1^{1/2})(V_*)\big(g_1(V'_*) g_2(V') - g_1(V_*) g_2(V)\big)\dd\sigma\dd V_*$ obeys
\begin{equation}\label{eq:sec3-GS-diff}
\big|\langle \Gamma_\gamma(g_1, g_2),\, g_3 \rangle_{L^2(\R^3_V)}\big| \le C_\gamma \|g_1\|_{L^2(\R^3_V)} \trnorm{g_2}{M_1} \trnorm{g_3}{M_1},
\end{equation}
together with the affine triple-norm equivalence of Proposition~\ref{prop:kummer-coercivity}(3) / Proposition~\ref{prop:vel-commutators}(3), bounds every spatial or mixed commutator term directly by
\[
C \Kn^2 \lambda_{|\beta|} \sum_{|\alpha'| + |\beta'| \le 6} \|\DKn^{\alpha'}\partial_v^{\beta'} f_\perp\|_{L^2_x B^0_0}\, \|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2_x B^0_0}
\]
(using~\eqref{eq:sec3-PM-comm} for any $|\beta'| = 0$ term), which sits a full power of $\Kn$ below $\Kn \lambda_{|\beta|}$ and is absorbed for $\Kn \le \Kn_2$.
\item \emph{Macroscopic streaming sources in~\eqref{eq:sec3-fperp-pde}:} Since $|\beta| \ge 1$ implies $|\alpha| + 1 \le 6$, we write $v \cdot \nabla_x(\PM f) = \Kn^{-1}\sum_{j = 1}^3 v_j \DKn^{e_j}(\PM f)$ and $\PM(v \cdot \nabla_x f_\perp) = \Kn^{-1}\sum_{j = 1}^3 \PM(v_j \DKn^{e_j} f_\perp)$. In both terms, $\partial_v^\beta$ acts exclusively on the smooth Gaussian basis of $\ker L_M$ (and the explicit factor $v_j$), so multiplying by $\Kn^2 \lambda_{|\beta|} \DKn^\alpha \partial_v^\beta f_\perp$ gives
\begin{align*}
&\Kn^2 \lambda_{|\beta|} \Big|\Big\langle \DKn^\alpha \partial_v^\beta\Big(-(\IM - \PM)(v \cdot \nabla_x \PM f) + \PM(v \cdot \nabla_x f_\perp) - (\partial_t \PM) f\Big),\, \DKn^\alpha \partial_v^\beta f_\perp \Big\rangle\Big| \\
&\quad \le C \Kn \lambda_{|\beta|} \Big(\sum_{|\alpha'| \le 6} \|\DKn^{\alpha'} f\|_{L^2}\Big)\|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2}
\le \delta \Kn \lambda_{|\beta|} \|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2}^2 + C_\delta \Kn \lambda_{|\beta|} \mathcal{E}_{\Kn}.
\end{align*}
\item \emph{Streaming weight, Hilbert cross-terms, nonlinearity, and residual:} For the streaming weight term $-\Kn^2 \lambda_{|\beta|}\langle \DKn^\alpha \partial_v^\beta((\IM - \PM)(\Phi_M f)),\, \DKn^\alpha \partial_v^\beta f_\perp \rangle$, the $\PM$ part and the $\PM f$ piece carry smooth Gaussian decay (producing at most $C \Kn^2 \lambda_{|\beta|} \mathcal{E}_{\Kn}^{1/2} \|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2} \le \delta \Kn \lambda_{|\beta|}\|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2}^2 + C_\delta \Kn^3 \lambda_{|\beta|}\mathcal{E}_{\Kn}$); on $f_\perp$, we split at $\Lambda_0 = \Kn^{-1/4}$, and this gives $\Kn^2 \lambda_{|\beta|} \Lambda_0^{2 + 2/p} \le \Kn^{5/4}\lambda_{|\beta|} \ll \delta \Kn \lambda_{|\beta|}$ inside $\{|v - u_0| \le \Lambda_0\}$ and exponentially small $h$-tails outside. For the differentiated Hilbert cross-terms ($n \ge 1$), the factor $\Kn^2 \lambda_{|\beta|}$ sits a full power of $\Kn$ below the dissipation $\Kn \lambda_{|\beta|}$, so the differentiated trilinear bound~\eqref{eq:sec3-GS-diff} (using the $M^{1 - \delta}$ Gaussian decay of $F_n$ from Theorem~\ref{thm:povzner-hilbert}(ii), splitting $f = \PM f + f_\perp$ where $\PM f$ contributes $C \Kn^2 \lambda_{|\beta|} \mathcal{E}_{\Kn}^{1/2} \|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2_x B^0_0}$, and using~\eqref{eq:sec3-PM-comm} when $|\beta'| = 0$) absorbs every term directly for $\Kn \le \Kn_2$. For the nonlinear term $\Kn^{m + 1} \lambda_{|\beta|} \langle \DKn^\alpha \partial_v^\beta (\psi_0 \Gamma_{\mu_M}(h, h)),\, \DKn^\alpha \partial_v^\beta f_\perp \rangle$, expand
\[
\DKn^\alpha \partial_v^\beta\big(\psi_0 \Gamma_{\mu_M}(h, h)\big) = \sum_{\alpha_0 \le \alpha,\, \beta_0 \le \beta} \binom{\alpha}{\alpha_0}\binom{\beta}{\beta_0}\big(\DKn^{\alpha_0}\partial_v^{\beta_0}\psi_0\big)\, \DKn^{\alpha - \alpha_0}\partial_v^{\beta - \beta_0}\Gamma_{\mu_M}(h, h)
\]
and place the bounded $C^1_b$ multiplier $\eta_{\alpha_0, \beta_0} := W_3^{-1}(\DKn^{\alpha_0}\partial_v^{\beta_0}\psi_0)$ (controlled via~\eqref{eq:sec3-ratio-decay}) onto the test function $\DKn^\alpha \partial_v^\beta f_\perp$. Applying~\cite[Proposition~3.2]{AMUXY2011Hard} directly (rescaled by $y = x / \Kn$ at order $N = 6$ and weight $\ell = 3 > \frac{5}{2} - \frac{2}{p}$, using Lemma~\ref{lem:triple-multiplier} and~\eqref{eq:sec3-trnorm-dom} to bound
\[
\big\|\eta_{\alpha_0, \beta_0} \DKn^\alpha \partial_v^\beta f_\perp\big\|_{L^2_x B^0_0(\mu_M)}
\le C \big\|\DKn^\alpha \partial_v^\beta f_\perp\big\|_{L^2_x B^0_0(M)}
\le C \lambda_{|\beta|}^{-1/2}\Kn^{-1/2}\mathcal{D}_{\Kn}^{1/2}
\]
on the test slot) yields
\[
\begin{aligned}
C \Kn^{m + 1} \cdot \Kn^{-3/2} \|h\|_{H^6_{3, \Kn}} \|h\|_{B^6_{3, \Kn}} \cdot \Kn^{-1/2} \mathcal{D}_{\Kn}^{1/2}
&\le C \Kn^{m - 1} \cdot \Kn^{-3/2}\mathcal{E}_{\Kn}^{1/2} \cdot \Kn^{-1}\mathcal{D}_{\Kn}^{1/2} \cdot \mathcal{D}_{\Kn}^{1/2} \\
&= C \Kn^{m - 7/2}\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn} = C \Kn^{5/2}\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn}.
\end{aligned}
\]
Finally, the residual contributes $\le \Kn^2 \lambda_{|\beta|} \|\DKn^\alpha \partial_v^\beta f_\perp\|_{L^2}^2 + C \Kn^{2 + 2(K - m)}$.
\end{itemize}

\medskip
\noindent\emph{Step 3: Global-Maxwellian hierarchy $\Kn^3 \tilde\lambda_{|\beta|} W_3 \DKn^\alpha \partial_v^\beta h$ ($|\alpha| + |\beta| \le 6$).}
Apply $W_3 \DKn^\alpha \partial_v^\beta$ to~\eqref{eq:sec3-h-pde} and take the $L^2(\R^6)$ inner product with $\Kn^3 \tilde\lambda_{|\beta|} W_3 \DKn^\alpha \partial_v^\beta h$.
\begin{itemize}
\item \emph{Transport commutator:} Just as in Step~2, the commutator
\[
W_3 [\partial_v^\beta, v \cdot \nabla_x]\DKn^\alpha h = \Kn^{-1}\sum_{j : \beta_j \ge 1} \beta_j W_3 \DKn^{\alpha + e_j}\partial_v^{\beta - e_j} h
\]
produces $\Kn^2 \tilde\lambda_{|\beta|} |\langle W_3 \DKn^{\alpha + e_j}\partial_v^{\beta - e_j} h,\, W_3 \DKn^\alpha \partial_v^\beta h \rangle|$, which is bounded by
\[
\delta \Kn^2 \tilde\lambda_{|\beta|}\|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2}^2 + C_\delta \Kn^2 \tilde\lambda_{|\beta|}\|W_3 \DKn^{\alpha + e_j}\partial_v^{\beta - e_j} h\|_{L^2}^2
\]
and absorbed into $c_1 \Kn^2 \tilde\lambda_{|\beta| - 1}\|W_3 \DKn^{\alpha + e_j}\partial_v^{\beta - e_j} h\|_{L^2_x B^0_0}^2$ by choosing $\tilde\lambda_{|\beta|} \ll \tilde\lambda_{|\beta| - 1}$.
\item \emph{Kummer/Povzner coercivity and low-velocity absorption:} Using the exact algebraic identity $W_3 L_h^{(1)}(\DKn^\alpha \partial_v^\beta h) = \mathcal{L}_{1, W_3 w}(W_3 \DKn^\alpha \partial_v^\beta h)$, Proposition~\ref{prop:kummer-coercivity}(2) and Remark~\ref{rem:poly-weight-coercivity} yield
\begin{equation}\label{eq:sec3-h-coerc}
\begin{aligned}
\Kn^2 \tilde\lambda_{|\beta|} \big\langle W_3 L_h^{(1)}(\DKn^\alpha \partial_v^\beta h),\, W_3 \DKn^\alpha \partial_v^\beta h \big\rangle
&\ge c_1 \Kn^2 \tilde\lambda_{|\beta|} \|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2_x B^0_0}^2 \\
&\quad - C_1 \Kn^2 \tilde\lambda_{|\beta|} \|\mathbf{1}_{|v - u_0| \le R_0} W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2}^2,
\end{aligned}
\end{equation}
for a $\Kn$-independent constant radius $R_0 \ge 1$. On the bounded ball $\{|v - u_0| \le R_0\}$, $W_3(v) \le \vbr{R_0}^3$, and converting back via $h = (M^{1/2} / \mu_M^{1/2}) f$ (where the ratio $M^{1/2} / \mu_M^{1/2}$ has bounded $(x, v)$-derivatives up to order $6$ on $\{|v - u_0| \le R_0\}$ by a $\Kn$-independent constant $C(R_0)$) gives
\[
C_1 \Kn^2 \tilde\lambda_{|\beta|} \int_{\R^3} \int_{|v - u_0| \le R_0} |W_3 \DKn^\alpha \partial_v^\beta h|^2\dd v\dd x
\le C(R_0) \Kn^2 \sum_{\alpha' \le \alpha,\, \beta' \le \beta} \|\DKn^{\alpha'} \partial_v^{\beta'} f\|_{L^2(\R^6)}^2.
\]
Splitting $f = \PM f + f_\perp$: on $\PM f$, $\partial_v^{\beta'}$ hits only the smooth Gaussian basis, giving $\le C(R_0) \Kn^2 \mathcal{E}_{\Kn}$; on $f_\perp$ with $|\beta'| = 0$,~\eqref{eq:sec3-PM-comm} yields $C(R_0) \Kn^2 \|(\IM - \PM)\DKn^{\alpha'} f\|_{L^2}^2 + C(R_0) \Kn^4 \mathcal{E}_{\Kn}$, absorbed by $\frac{c_0}{\Kn}\|(\IM - \PM)\DKn^{\alpha'} f\|_{L^2_x B^0_0}^2$; and on $f_\perp$ with $|\beta'| \ge 1$, the term $C(R_0)\Kn^2 \|\DKn^{\alpha'}\partial_v^{\beta'} f_\perp\|_{L^2}^2$ is absorbed by $c_0 \Kn \lambda_{|\beta'|} \|\DKn^{\alpha'}\partial_v^{\beta'} f_\perp\|_{L^2_x B^0_0}^2$ once $\Kn \le \Kn_2$ satisfies $C(R_0)\Kn_2 \le \frac{c_0}{20}\lambda_6$.
\item \emph{Velocity and spatial commutators with $L_h^{(1)}$:} By Proposition~\ref{prop:vel-commutators}(1) and Remark~\ref{rem:poly-weight-coercivity} (equation~\eqref{eq:sec2-L1w-comm-poly}),
\[
\begin{aligned}
\Kn^2 \tilde\lambda_{|\beta|} \big|\langle W_3 [\partial_v^\beta, L_h^{(1)}]\DKn^\alpha h,\, W_3 \DKn^\alpha \partial_v^\beta h \rangle\big|
&\le \delta \Kn^2 \tilde\lambda_{|\beta|} \sum_{|\beta'| = |\beta|} \|W_3 \DKn^\alpha \partial_v^{\beta'} h\|_{L^2_x B^0_0}^2 \\
&\quad + C_\delta \Kn^2 \tilde\lambda_{|\beta|} \sum_{|\beta'| < |\beta|} \|W_3 \DKn^\alpha \partial_v^{\beta'} h\|_{L^2_x B^0_0}^2,
\end{aligned}
\]
absorbed by choosing $\delta$ small and $\tilde\lambda_{|\beta|} \ll \tilde\lambda_{|\beta'|}$. For spatial commutators $W_3 [\DKn^\alpha, L_h^{(1)}]\partial_v^\beta h$ (and mixed $W_3 [\DKn^\alpha, [\partial_v^\beta, L_h^{(1)}]] h$), because $\mu_M$ is independent of $x$, $\DKn^{\alpha_1}$ ($|\alpha_1| \ge 1$) acts exclusively on $M(t, x, v_*)$ inside $\Qncsym(M, \mu_M^{1/2} h)$, yielding $\Kn^{|\alpha_1|} \partial_x^{\alpha_1} M$ which obeys $\sum_{|\nu| \le |\beta| + 1}|\partial_v^\nu \partial_x^{\alpha_1} M| \le C_{\delta} e^{-\beta_{\mathrm{dec}}|v - \bar u|^2}$ for the interior decay rate $\beta_{\mathrm{dec}} := \frac{1}{2}(\alpha + \beta_{\min}) \in (\alpha, \beta_{\min})$. By Proposition~\ref{prop:kummer-coercivity}(3), Proposition~\ref{prop:vel-commutators}(1), and Remark~\ref{rem:poly-weight-coercivity}, every such term is bounded by
\[
C \Kn^3 \tilde\lambda_{|\beta|} \sum_{|\beta'| \le |\beta|} \|W_3 \DKn^{\alpha - \alpha_1}\partial_v^{\beta'} h\|_{L^2_x B^0_0} \|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2_x B^0_0},
\]
which is absorbed into $\delta \Kn^2 \tilde\lambda_{|\beta'|} \|W_3 \DKn^{\alpha'}\partial_v^{\beta'} h\|_{L^2_x B^0_0}^2$ for $\Kn \le \Kn_2$.
\item \emph{Second linearized operator $I_2$:} By Proposition~\ref{prop:I2-compact} (applied at the interior decay rate $\beta_{\mathrm{dec}} = \frac{1}{2}(\alpha + \beta_{\min}) \in (\alpha, \beta_{\min})$) and Remark~\ref{rem:poly-weight-coercivity}, there exists $c_2 > 0$ such that for all $|\alpha| + |\beta| \le 6$,
\begin{equation}\label{eq:sec3-I2-bound}
\begin{aligned}
\Kn^2 \tilde\lambda_{|\beta|} \Big|\Big\langle W_3 \DKn^\alpha \partial_v^\beta &\big(\mu_M^{-1/2}\Qncsym(\mu_M^{1/2} h, M)\big),\, W_3 \DKn^\alpha \partial_v^\beta h \Big\rangle\Big| \\
&\le C \Kn^2 \tilde\lambda_{|\beta|} \sum_{\alpha' \le \alpha,\, |\beta'| \le |\beta|} \|e^{-\frac{c_2}{2} |v - u_0|^2} W_3 \DKn^{\alpha'} \partial_v^{\beta'} h\|_{L^2}^2.
\end{aligned}
\end{equation}
Splitting each $L^2$ integral at $|v - u_0| = R_0$ (enlarging the $\Kn$-independent constant $R_0$ so that $C e^{-c_2 R_0^2} \le \frac{c_1}{20}$ and choosing $\tilde\lambda_{|\beta|} \ll \tilde\lambda_{|\beta'|}$ for $|\beta'| < |\beta|$), the tail $\{|v - u_0| > R_0\}$ is absorbed into $\frac{c_1}{20} \Kn^2 \tilde\lambda_{|\beta'|} \|W_3 \DKn^{\alpha'}\partial_v^{\beta'} h\|_{L^2_x B^0_0}^2$, while the ball $\{|v - u_0| \le R_0\}$ converts to $C(R_0) \Kn^2 \|\DKn^{\alpha'}\partial_v^{\beta'} f\|_{L^2}^2$ and is absorbed identically to the low-velocity part of~\eqref{eq:sec3-h-coerc} into $\frac{c_0}{\Kn}\mathcal{D}_f + c_0 \Kn \mathcal{D}_{f_\perp} + C(R_0)\Kn^2 \mathcal{E}_{\Kn}$.
\item \emph{Hilbert cross-terms, nonlinearity, and residual in~\eqref{eq:sec3-h-pde}:} Since $\partial_x^{\alpha_1} F_n$ ($1 \le n \le K$) obeys Gaussian bounds through velocity derivative order $|\beta| + 1$ at the interior rate $\beta_{\mathrm{dec}} = \frac{1}{2}(\alpha + \beta_{\min}) > \alpha$ (Theorem~\ref{thm:povzner-hilbert}(ii) with small $\delta$), Propositions~\ref{prop:kummer-coercivity}(3), \ref{prop:I2-compact}, and~\ref{prop:vel-commutators}, together with Remark~\ref{rem:poly-weight-coercivity}, bound every $F_n$-term ($1 \le n \le K$) by
\[
C \Kn^{2 + n} \tilde\lambda_{|\beta|} \sum_{\alpha' \le \alpha,\, |\beta'| \le |\beta|} \|W_3 \DKn^{\alpha'}\partial_v^{\beta'} h\|_{L^2_x B^0_0} \|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2_x B^0_0},
\]
absorbed into $\delta \Kn^2 \tilde\lambda_{|\beta'|}\|W_3 \DKn^{\alpha'}\partial_v^{\beta'} h\|_{L^2_x B^0_0}^2$ with a full power of $\Kn$ to spare. For the nonlinear term $\Kn^{m + 2} \tilde\lambda_{|\beta|} \langle W_3 \DKn^\alpha \partial_v^\beta \Gamma_{\mu_M}(h, h),\, W_3 \DKn^\alpha \partial_v^\beta h \rangle$, changing spatial variables $y = x / \Kn$ (so $\partial_y = \DKn$ and $\|u(\Kn\cdot)\|_{L^2_y} = \Kn^{-3/2}\|u\|_{L^2_x}$) and rescaling velocity to $V = (v - u_0)/\sqrt{T_M}$ (noting that $\vbr{\sqrt{T_M} V}^3 / \vbr{V}^3$ and its inverse are bounded $C^1_b$ multipliers, so Lemma~\ref{lem:triple-multiplier} transfers~\cite[Proposition~3.2]{AMUXY2011Hard} verbatim to $W_3(v) = \vbr{v - u_0}^3$ at order $N = 6$ and weight $\ell = 3 > \frac{3}{2} + 2 s_p + \gamma_p = \frac{5}{2} - \frac{2}{p}$, together with~\eqref{eq:sec3-trnorm-dom}) yields
\[
\begin{aligned}
C \Kn^{m + 2} \cdot \Kn^{-3/2} \|h\|_{H^6_{3, \Kn}} \|h\|_{B^6_{3, \Kn}}^2
&\le C \Kn^{m + 2} \cdot \Kn^{-3/2} \cdot \Kn^{-3/2}\mathcal{E}_{\Kn}^{1/2} \cdot \Kn^{-2}\mathcal{D}_{\Kn} \\
&= C \Kn^{m - 3}\mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn} = C \Kn^3 \mathcal{E}_{\Kn}^{1/2}\mathcal{D}_{\Kn}.
\end{aligned}
\]
Finally, by Theorem~\ref{thm:povzner-hilbert}(ii), the residual contributes at most
\[
\Kn^3 \tilde\lambda_{|\beta|}\|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2}^2 + C \Kn^{3 + 2(K - m)}.
\]
\end{itemize}

\medskip
\noindent\emph{Step 4: Closing the hierarchy and bootstrap.}
Fix the $\Kn$-independent constants in the following non-circular order:
\begin{enumerate}[label=(\arabic*)]
\item First choose $R_0 \ge 1$ large enough that the $\{|v - u_0| > R_0\}$ tails in~\eqref{eq:sec3-h-coerc} and~\eqref{eq:sec3-I2-bound} are absorbed into $\frac{c_1}{10}\Kn^2\tilde\lambda_{|\beta|} \|W_3 \DKn^\alpha \partial_v^\beta h\|_{L^2_x B^0_0}^2$.
\item Next choose $1 = \lambda_0 \gg \lambda_1 \gg \dots \gg \lambda_6 > 0$ and $1 = \tilde\lambda_0 \gg \tilde\lambda_1 \gg \dots \gg \tilde\lambda_6 > 0$ successively so that every lower-$|\beta'|$ commutator in Steps~2 and~3 is absorbed into the corresponding $|\beta'|$-level dissipation.
\item Finally choose $\Kn_2 \in (0, \Kn_1]$ small enough that all $O(\Kn^{1/2})$, $O(\Kn^{1/4})$, $O(C(R_0)\Kn)$, and $O(e^{-\frac{c_1}{2}\Kn^{-1/2}})$ terms are absorbed into the three dissipation tiers.
\end{enumerate}
Summing Steps~1--3 yields~\eqref{eq:sec3-energy-ineq}. Assuming $\mathcal{E}_{\Kn}(0) \le C_{\mathrm{in}}^2 \Kn^{20}$ and shrinking $\Kn_0 \le \Kn_2$ so that $C_* \Kn_0 (2 C_{\mathrm{cl}})^{1/2} \Kn_0^2 \le \frac{c_*}{2}$, a standard continuity bootstrap on $[0, T_1]$ (maintaining $\mathcal{E}_{\Kn}(t) \le 2 C_{\mathrm{cl}}\Kn^4$, whence $C_*\Kn \mathcal{E}_{\Kn}^{1/2} \le \frac{c_*}{2}$) yields via Gr\"onwall's inequality
\[
\sup_{t \in [0, T_1]} \mathcal{E}_{\Kn}(t) + \frac{c_*}{2}\int_0^{T_1} \mathcal{D}_{\Kn}(t)\dd t
\le 2 e^{C_* \tau}\big(C_{\mathrm{in}}^2 \Kn^{20} + C_* \tau \Kn^4\big)
\le C_{\mathrm{cl}}\,\Kn^4,
\]
proving~\eqref{eq:sec3-apriori-closed}.
\end{proof}

\subsection{Local-to-global construction, $C^2_v$ Gaussian bounds, nonnegativity, and proof of Theorem~\ref{thm:euler-boltz}}\label{subsec:sec3-existence}

We now construct the unique nonnegative classical solution $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$ at each fixed $\Kn \in (0, \Kn_0]$ and verify every property of Theorem~\ref{thm:euler-boltz}.

\begin{theorem}[Existence, continuation, regularity, asymptotic relaxation, nonnegativity, and uniqueness]\label{thm:local-global-nonneg}
Under the hypotheses of Theorem~\ref{thm:povzner-hilbert}, let $\Kn_0 > 0$ and $A_0 > 0$ be given by Lemma~\ref{lem:log-truncation} and Proposition~\ref{prop:semiclassical-apriori}. Then for every $\Kn \in (0, \Kn_0]$:
\begin{enumerate}[label=(\roman*)]
\item The remainder Cauchy problem~\eqref{eq:sec3-FR-pde} with initial datum $F_R^{\Kn}(0)$ from Lemma~\ref{lem:log-truncation} admits a solution $F_R^{\Kn}$ on $[0, \tau]$ with $h = \mu_M^{-1/2} F_R^{\Kn} \in C([0, \tau]; H^6_3(\R^6)) \cap L^2([0, \tau]; B^6_3(\R^6))$ satisfying the uniform energy bound~\eqref{eq:sec3-apriori-closed} on $[0, \tau]$.
\item The full distribution $F^{\Kn} = \sum_{n = 0}^K \Kn^n F_n + \Kn^m F_R^{\Kn}$ belongs to $C^1([0, \tau] \times \R^3 \times \R^3)$ and satisfies~\eqref{eq:thm12-C2v}--\eqref{eq:thm12-asymp}.
\item $F^{\Kn}(t, x, v) \ge 0$ everywhere on $[0, \tau] \times \R^3 \times \R^3$, and $F^{\Kn}$ is the unique classical solution of~\eqref{eq:noncutoff-intro} with $F^{\Kn}|_{t = 0} = F_0^{\Kn}$ obeying $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu F(t)\|_{\infty, 2\beta + \delta_0} < \infty$ for some $2\beta + \delta_0 \in (0, \frac{1}{4 T_M})$.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $\Kn \in (0, \Kn_0]$.

\medskip
\noindent\emph{Step 1: Fixed-$\Kn$ local Galerkin--Picard construction and global continuation on $[0, \tau]$.}
Equip $H^6_3(\R^6)$ with the equivalent inner product
\[
\langle u, w \rangle_{\widetilde H^6_3} := \sum_{|\alpha| + |\beta| \le 6} \tilde\lambda_{|\beta|} \big\langle W_3 \DKn^\alpha \partial_v^\beta u,\, W_3 \DKn^\alpha \partial_v^\beta w \big\rangle_{L^2(\R^6)},
\]
and write $\|u\|_{\widetilde B^6_3}^2 := \sum_{|\alpha| + |\beta| \le 6} \tilde\lambda_{|\beta|} \|W_3 \DKn^\alpha \partial_v^\beta u\|_{L^2_x B^0_0(M)}^2$. By the global elliptic bootstrap of~\cite[Lemma~5.3, Step~A]{NoncutoffNewton2027} (applied with order $6$ and weight $W_3(v) = \vbr{v - u_0}^3$), the associated Riesz differential operator $R_{\widetilde H^6_3} \varphi := \sum_{|\alpha| + |\beta| \le 6} \tilde\lambda_{|\beta|} (-1)^{|\alpha| + |\beta|} \DKn^\alpha \partial_v^\beta \big(W_3^2 \DKn^\alpha \partial_v^\beta \varphi\big)$ is surjective from $\mathcal{S}(\R^6)$ onto $\mathcal{S}(\R^6)$.

Set $M_{\mathrm{ap}} := \max(1, (2 C_{\mathrm{cl}})^{1/2} \Kn^{1/2})$, so that any state obeying $\mathcal{E}_{\Kn}(t_0) \le C_{\mathrm{cl}}\Kn^4$ automatically satisfies $\|h(t_0)\|_{\widetilde H^6_3} \le M_{\mathrm{ap}}$. Given any $t_0 \in [0, \tau)$ and initial trace $h_{\mathrm{in}} \in H^6_3(\R^6)$ with $\|h_{\mathrm{in}}\|_{\widetilde H^6_3} \le M_{\mathrm{ap}}$, and given any $g \in L^\infty([t_0, t_1]; H^6_3(\R^6)) \cap L^2([t_0, t_1]; B^6_3(\R^6))$ ($t_1 \in (t_0, \tau]$) obeying $\|g\|_{L^\infty \widetilde H^6_3} \le 2 M_{\mathrm{ap}}$ and $\int_{t_0}^{t_1} \|g\|_{\widetilde B^6_3}^2 \dd t \le \frac{8\Kn}{c_1} M_{\mathrm{ap}}^2$, consider the linear non-cutoff Cauchy problem for $h$ on $[t_0, t_1]$:
\begin{equation}\label{eq:sec3-lin-iter}
\begin{aligned}
(\partial_t + v \cdot \nabla_x) h + \frac{1}{\Kn} L_h^{(1)} h
&- \sum_{n = 1}^K \Kn^{n - 1} \mu_M^{-1/2}\Qncsym(F_n, \mu_M^{1/2} h) - \Kn^{m - 1} \Gamma_{\mu_M}(g, h) \\
&= \frac{1}{\Kn}\mu_M^{-1/2}\Qncsym(\mu_M^{1/2} g, M) \\
&\quad + \sum_{n = 1}^K \Kn^{n - 1} \mu_M^{-1/2}\Qncsym(\mu_M^{1/2} g, F_n) - \Kn^{K - m}\mu_M^{-1/2}\mathcal{R}_K^{\Kn},
\end{aligned}
\end{equation}
with $h|_{t = t_0} = h_{\mathrm{in}}$. Taking the $\widetilde H^6_3$ inner product of~\eqref{eq:sec3-lin-iter} with $h$:
\begin{itemize}
\item By Proposition~\ref{prop:kummer-coercivity}(2), Proposition~\ref{prop:vel-commutators}(1), and Remark~\ref{rem:poly-weight-coercivity} (exactly as in Step~3 of Proposition~\ref{prop:semiclassical-apriori}, with hierarchical weights $\tilde\lambda_{|\beta|}$), the left-hand side provides coercivity $\frac{c_1}{2\Kn}\|h\|_{\widetilde B^6_3}^2 - C_a(\Kn)\|h\|_{\widetilde H^6_3}^2$. (Here $C_a(\Kn)$ is allowed to depend on $\Kn$, which is fixed during local construction.)
\item The implicit $F_n$-terms carry $\Kn^{n - 1} \le 1 \ll \frac{c_1}{16\Kn}$ and are absorbed into $\frac{c_1}{16\Kn}\|h\|_{\widetilde B^6_3}^2 + C_b(\Kn)\|h\|_{\widetilde H^6_3}^2$ via Proposition~\ref{prop:kummer-coercivity}(3) and Remark~\ref{rem:poly-weight-coercivity}; the implicit $\Gamma_{\mu_M}(g, h)$ term is bounded by~\cite[Proposition~3.2]{AMUXY2011Hard} (rescaled by $y = x / \Kn$ at $\ell = 3 > \frac{5}{2} - \frac{2}{p}$) as
\[
C \Kn^{m - 5/2}\big(\|g\|_{\widetilde H^6_3}\|h\|_{\widetilde B^6_3}^2 + \|g\|_{\widetilde B^6_3}\|h\|_{\widetilde H^6_3}\|h\|_{\widetilde B^6_3}\big)
\le \frac{c_1}{8\Kn}\|h\|_{\widetilde B^6_3}^2 + \frac{4 C^2}{c_1}\Kn^{2 m - 4}\|g\|_{\widetilde B^6_3}^2\|h\|_{\widetilde H^6_3}^2,
\]
using $\|g\|_{\widetilde H^6_3} \le 2 M_{\mathrm{ap}}$ and $2 C M_{\mathrm{ap}} \Kn^{7/2} \le \frac{c_1}{16\Kn}$ for $\Kn \le \Kn_0$, where $C_* := \frac{8 C^2}{c_1}$ is \emph{independent of $\Kn$} and $\Kn^{2 m - 4} = \Kn^8$.
\item On the right-hand side, by Proposition~\ref{prop:I2-compact} and Remark~\ref{rem:poly-weight-coercivity} (boundedness of the star-first operators $\mu_M^{-1/2}\Qncsym(\mu_M^{1/2}\cdot, M)$ and $\mu_M^{-1/2}\Qncsym(\mu_M^{1/2}\cdot, F_n)$ from $\widetilde H^6_3$ to $\widetilde H^6_3$ without $B^6_3$ loss, because $s_p < \frac{1}{2}$), the explicit $g$-terms and residual are bounded by $C''(\Kn)(1 + \|g\|_{\widetilde H^6_3}^2 + \|h\|_{\widetilde H^6_3}^2)$.
\end{itemize}
Absorbing $\frac{3 c_1}{16\Kn}\|h\|_{\widetilde B^6_3}^2$ into $\frac{c_1}{2\Kn}\|h\|_{\widetilde B^6_3}^2$ (leaving $\frac{5 c_1}{16\Kn} > \frac{c_1}{4\Kn}$) and multiplying by $2$, every Galerkin approximation $h_N : [t_0, t_1] \to V_N := \operatorname{span}\{e_1, \dots, e_N\}$ (where $\{e_j\}_{j \ge 1} \subset \mathcal{S}(\R^6)$ is an $\widetilde H^6_3$-orthonormal basis whose finite span is dense in $\mathcal{S}(\R^6)$, with $h_N(t_0)$ the $\widetilde H^6_3$-orthogonal projection of $h_{\mathrm{in}}$ onto $V_N$) obeys
\begin{equation}\label{eq:sec3-galerkin-ap}
\frac{\dd}{\dd t}\|h_N\|_{\widetilde H^6_3}^2 + \frac{c_1}{2\Kn}\|h_N\|_{\widetilde B^6_3}^2 \le \big(C_3(\Kn) + C_* \Kn^8 \|g\|_{\widetilde B^6_3}^2\big)\|h_N\|_{\widetilde H^6_3}^2 + C_3(\Kn)\big(1 + \|g\|_{\widetilde H^6_3}^2\big).
\end{equation}
Shrinking $\Kn_0$ once (independently of $t_0, \Delta t_{\Kn}$) so that $\frac{8 C_*}{c_1}\Kn^9 M_{\mathrm{ap}}^2 \le \frac{1}{4}$ for all $\Kn \in (0, \Kn_0]$, and choosing $\Delta t_{\Kn} > 0$ (depending only on $\Kn, M_{\mathrm{ap}}$) so that $C_3(\Kn)\Delta t_{\Kn} \le \frac{1}{4}$ and $C_3(\Kn)\Delta t_{\Kn}(1 + 4 M_{\mathrm{ap}}^2) \le M_{\mathrm{ap}}^2$, the Gr\"onwall exponent satisfies $\Phi := \int_{t_0}^{t_1}(C_3(\Kn) + C_*\Kn^8 \|g\|_{\widetilde B^6_3}^2)\dd s \le \frac{1}{4} + \frac{1}{4} = \frac{1}{2}$. Hence $\|h_N(t)\|_{\widetilde H^6_3}^2 \le e^{1/2}(M_{\mathrm{ap}}^2 + M_{\mathrm{ap}}^2) < 4 M_{\mathrm{ap}}^2$ on $[t_0, t_1]$ ($t_1 := \min(\tau, t_0 + \Delta t_{\Kn})$), and integrating~\eqref{eq:sec3-galerkin-ap} directly yields
\[
\frac{c_1}{2\Kn}\int_{t_0}^{t_1}\|h_N\|_{\widetilde B^6_3}^2 \dd s \le M_{\mathrm{ap}}^2 + \Phi\cdot 4 M_{\mathrm{ap}}^2 + M_{\mathrm{ap}}^2 \le 4 M_{\mathrm{ap}}^2,
\qquad\text{i.e.,}\quad
\int_{t_0}^{t_1}\|h_N\|_{\widetilde B^6_3}^2 \dd s \le \frac{8\Kn}{c_1} M_{\mathrm{ap}}^2.
\]
Passing $N \to \infty$ (via the surjectivity $R_{\widetilde H^6_3} : \mathcal{S}(\R^6) \to \mathcal{S}(\R^6)$, verbatim as in~\cite[Lemma~5.3, Step~B]{NoncutoffNewton2027}) yields a distributional solution $h \in L^\infty([t_0, t_1]; H^6_3(\R^6)) \cap L^2([t_0, t_1]; B^6_3(\R^6))$ preserving both $\|h\|_{L^\infty \widetilde H^6_3} \le 2 M_{\mathrm{ap}}$ and $\int_{t_0}^{t_1} \|h\|_{\widetilde B^6_3}^2 \dd t \le \frac{8\Kn}{c_1} M_{\mathrm{ap}}^2$; uniqueness of this linear solution follows directly from the homogeneous $L^2(\R^6)$ difference energy identity at fixed $g$ (justified by~\cite[Lemma~5.3(1)]{NoncutoffNewton2027} in the fixed equivalent form space $L^2_x B^0_0(M_1)$).

Initialize $h^{(0)} \equiv 0$ (which trivially lies in the Picard ball without assuming $h_{\mathrm{in}} \in B^6_3(\R^6)$) and define $h^{(j + 1)}$ inductively for $j \ge 0$ as the unique solution of~\eqref{eq:sec3-lin-iter} with $g = h^{(j)}$ and $h^{(j + 1)}|_{t = t_0} = h_{\mathrm{in}}$. Taking $c_1 > 0$ no larger than both the unweighted and $W_3$-weighted coercivity constants of Proposition~\ref{prop:kummer-coercivity}(2) and Remark~\ref{rem:poly-weight-coercivity}, equip $[t_0, t_1]$ with the combined norm
\[
\|w\|_{X}^2 := \sup_{t \in [t_0, t_1]} \|w(t)\|_{L^2(\R^6)}^2 + \frac{c_1}{4\Kn} \int_{t_0}^{t_1} \|w(t)\|_{L^2_x B^0_0(M)}^2 \dd t.
\]
For every $j \ge 1$, set $w^{(j + 1)} := h^{(j + 1)} - h^{(j)}$ (so $w^{(j + 1)}(t_0) = 0$) and apply the transport renormalization identity~\cite[Lemma~5.3(1)]{NoncutoffNewton2027} (in the fixed equivalent form space $L^2_x B^0_0(M_1)$) to test its difference PDE against $w^{(j + 1)}$ in $L^2(\R^6)$: Proposition~\ref{prop:kummer-coercivity}(2)--(3) give coercivity $\frac{c_1}{2\Kn}\|w^{(j + 1)}\|_{L^2_x B^0_0}^2 - C_4(\Kn)\|w^{(j + 1)}\|_{L^2}^2$; Proposition~\ref{prop:I2-compact} bounds the star-first $M$ and $F_n$ difference terms by $C_4(\Kn)(\|w^{(j + 1)}\|_{L^2}^2 + \|w^{(j)}\|_{L^2}^2)$; and~\cite[Proposition~2.3]{AMUXY2011Hard} bounds the two nonlinear difference terms $\Gamma_{\mu_M}(h^{(j)}, w^{(j + 1)}) + \Gamma_{\mu_M}(w^{(j)}, h^{(j)})$ using $\|h^{(j)}\|_{L^\infty_x B^0_0(\mu_M)} + \|h^{(j)}\|_{L^\infty_x L^2_{s_p + \gamma_p/2}} \le C \Kn^{-3/2} M_{\mathrm{ap}}$ by
\[
C \Kn^{m - 5/2} M_{\mathrm{ap}} \Big(\|w^{(j + 1)}\|_{L^2_x B^0_0}^2 + \|w^{(j)}\|_{L^2_x B^0_0} \|w^{(j + 1)}\|_{L^2_x B^0_0}\Big)
\le \frac{c_1}{4\Kn}\|w^{(j + 1)}\|_{L^2_x B^0_0}^2 + \frac{c_1}{64\Kn}\|w^{(j)}\|_{L^2_x B^0_0}^2,
\]
since $\Kn^{m - 5/2} M_{\mathrm{ap}} = \Kn^{7/2} M_{\mathrm{ap}} \ll \Kn^{-1}$ for $\Kn \le \Kn_0$. Subtracting $\frac{c_1}{4\Kn}\|w^{(j + 1)}\|_{L^2_x B^0_0}^2$ and multiplying by $2$ gives
\[
\frac{\dd}{\dd t}\|w^{(j + 1)}\|_{L^2}^2 + \frac{c_1}{2\Kn}\|w^{(j + 1)}\|_{L^2_x B^0_0}^2 \le 4 C_4(\Kn)\|w^{(j + 1)}\|_{L^2}^2 + 2 C_4(\Kn)\|w^{(j)}\|_{L^2}^2 + \frac{c_1}{32\Kn}\|w^{(j)}\|_{L^2_x B^0_0}^2.
\]
Shrinking $\Delta t_{\Kn} > 0$ so that $4 C_4(\Kn)\Delta t_{\Kn} \le \frac{1}{8}$ (whence $e^{4 C_4(\Kn)\Delta t_{\Kn}} \le e^{1/8} < \frac{5}{4}$ and $1 + 4 C_4(\Kn)\Delta t_{\Kn} e^{4 C_4(\Kn)\Delta t_{\Kn}} < \frac{5}{4}$), Gr\"onwall's inequality followed by direct integration on $[t_0, t_1]$ yields
\[
\|w^{(j + 1)}\|_X^2 \le \left(\frac{5}{4} + \frac{5}{8}\right)\left(\frac{1}{8}\|w^{(j)}\|_{L^\infty L^2}^2 + \frac{1}{8}\cdot\frac{c_1}{4\Kn}\int_{t_0}^{t_1}\|w^{(j)}\|_{L^2_x B^0_0}^2\dd t\right) = \frac{15}{64}\|w^{(j)}\|_X^2,
\]
so $\{h^{(j)}\}_{j \ge 1}$ is a strict contraction in $X$ (with contraction factor $\frac{\sqrt{15}}{8} < \frac{1}{2}$). Passing $j \to \infty$ produces a solution $h \in L^\infty([t_0, t_1]; H^6_3(\R^6)) \cap L^2([t_0, t_1]; B^6_3(\R^6))$ of~\eqref{eq:sec3-h-pde} on $[t_0, t_1]$. Moreover, for every $|\alpha| + |\beta| \le 6$, the right-hand side of the equation for $U := W_3 \DKn^\alpha \partial_v^\beta h$ belongs to $L^2([t_0, t_1]; (L^2_x B^0_0(M_1))^*)$ (using Propositions~\ref{prop:kummer-coercivity}(3), \ref{prop:I2-compact}, \ref{prop:vel-commutators}, Remark~\ref{rem:poly-weight-coercivity}, and~\cite[Proposition~3.2]{AMUXY2011Hard} against arbitrary test functions in $L^2_x B^0_0(M_1)$); hence by the transport renormalization lemma~\cite[Lemma~5.3(1)]{NoncutoffNewton2027}, $U \in C([t_0, t_1]; L^2(\R^6))$ and satisfies the exact $L^2$ energy identity. Thus $h \in C([t_0, t_1]; H^6_3(\R^6))$. For the local-Maxwellian equations~\eqref{eq:sec3-f-pde} and~\eqref{eq:sec3-fperp-pde}, writing $F_R^{\Kn} = \mu_M^{1/2} h$ expresses every differentiated local collision output as bounded $C^1_b$ derivatives of $\psi_0 = \mu_M^{1/2} / M^{1/2}$ multiplying the corresponding global collision operators (which already lie in $L^2([t_0, t_1]; (L^2_x B^0_0(M_1))^*)$), while $\Phi_M f = (\Phi_M \psi_0) h$ with $\Phi_M \psi_0$ having uniformly bounded mixed $(x, v)$-derivatives through order $6$ and one additional $v$-derivative (since $S = 26$ provides $C([0, \tau]; C^{20}_b(\R^3_x))$ spatial regularity for $(\bar\rho, \bar u, \bar T)$ and $C([0, \tau]; C^{19}_b(\R^3_x))$ for $\partial_t(\bar\rho, \bar u, \bar T)$), and the $\PM$-terms act via Gaussian moments of the same finite spatial regularity; hence~\cite[Lemma~5.3(1)]{NoncutoffNewton2027} likewise gives $\DKn^\alpha f, \DKn^\alpha \partial_v^\beta f_\perp \in C([t_0, t_1]; L^2(\R^6))$ with exact $L^2$ energy identities.

Consequently, when extending a solution already constructed on $[0, t_0]$ to $[0, t_1]$ ($t_1 = \min(\tau, t_0 + \Delta t_{\Kn})$), Proposition~\ref{prop:semiclassical-apriori} applies rigorously on the entire concatenated interval $[0, t_1]$ from time $t = 0$, yielding $\mathcal{E}_{\Kn}(t_1) \le C_{\mathrm{cl}}\Kn^4$ (hence $\|h(t_1)\|_{\widetilde H^6_3} \le M_{\mathrm{ap}}$). Iterating the fixed step size $\Delta t_{\Kn} > 0$ across $[0, \tau]$ in $\lceil \tau / \Delta t_{\Kn} \rceil$ steps constructs the global-on-$[0, \tau]$ solution $h \in C([0, \tau]; H^6_3(\R^6)) \cap L^2([0, \tau]; B^6_3(\R^6))$ obeying~\eqref{eq:sec3-apriori-closed} on $[0, \tau]$, proving~(i).

\medskip
\noindent\emph{Step 2: Classical $C^1([0, \tau] \times \R^6)$ regularity, Gaussian $C^2_v$ bounds, and asymptotic relaxation.}
From~\eqref{eq:sec3-apriori-closed} we retain the polynomial weight $W_3(v) = \vbr{v - u_0}^3$:
\[
\Kn^3 \sum_{|\alpha| + |\beta| \le 6} \tilde\lambda_{|\beta|} \big\|W_3 \DKn^\alpha \partial_v^\beta h(t)\big\|_{L^2(\R^6)}^2 \le C_{\mathrm{cl}}\Kn^4,
\]
hence
\begin{equation}\label{eq:sec3-h-H6-rate}
\sup_{t \in [0, \tau]} \sum_{|\alpha| + |\beta| \le 6} \|W_3 \DKn^\alpha \partial_v^\beta h(t)\|_{L^2(\R^6)} \le C\,\Kn^{1/2}.
\end{equation}
Because $|\partial_v^\gamma W_3| \le C_\gamma W_3$, applying the 6D Sobolev embedding $H^2_x H^2_v(\R^6) \hookrightarrow L^\infty(\R^6)$ to $W_3 \partial_v^\nu h$ for every $|\nu| \le 2$ (which uses $|\alpha| \le 2$ and $|\beta| \le 2 + |\nu| \le 4$, so $|\alpha| + |\beta| \le 6$) combined with~\eqref{eq:sec3-semi-sobolev} gives
\begin{equation}\label{eq:sec3-h-C2v}
\begin{aligned}
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 2} \|W_3 \partial_v^\nu h(t)\|_{L^\infty(\R^6)}
&\le C \Kn^{-3/2} \sup_{t \in [0, \tau]} \sum_{|\alpha| + |\beta| \le 6} \|W_3 \DKn^\alpha \partial_v^\beta h(t)\|_{L^2(\R^6)} \\
&\le C'\,\Kn^{-1}.
\end{aligned}
\end{equation}
Since $\mu_M^{-1/2}\partial_v^\nu(\mu_M^{1/2} h)$ pulls down polynomials of degree $\le |\nu| \le 2$ in $(v - u_0)$ (which are absorbed into $W_3(v) = \vbr{v - u_0}^3$), multiplying by $\Kn^m = \Kn^6$ yields
\[
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 2} \big\|\mu_M^{-1/2} \partial_v^\nu\big(\Kn^m F_R^{\Kn}(t)\big)\big\|_{L^\infty(\R^6)} \le C''\,\Kn^5
\]
with zero loss in the Gaussian weight $\mu_M^{-1/2}$. Similarly, applying $H^2_x H^2_v(\R^6) \hookrightarrow L^\infty(\R^6)$ to $W_3 \partial_{x_j} \partial_v^\nu h$ for $|\nu| \le 1$ (using $|\alpha| \le 3$, $|\beta| \le 3$, $|\alpha| + |\beta| \le 6$, at cost $\Kn^{-1}$ from $\partial_x = \Kn^{-1}\DKn$) yields $h \in C([0, \tau]; C^2_b(\R^6))$ with continuous $\partial_v^\nu h$ ($|\nu| \le 2$) and $\nabla_x \partial_v^\nu h$ ($|\nu| \le 1$) and $\|\mu_M^{-1/2}\nabla_x(\Kn^m F_R^{\Kn})\|_{L^\infty} \le C''\Kn^4$. Combining this with the smooth Gaussian bounds on $F_0, F_1, \dots, F_K$ from Theorem~\ref{thm:povzner-hilbert}(ii) proves:
\begin{itemize}
\item $F^{\Kn} \in C([0, \tau]; C^1_x(\R^6) \cap C^2_v(\R^6))$ (with continuous $\nabla_x \partial_v^\nu F^{\Kn}$ for $|\nu| \le 1$) satisfies the shifted Gaussian bound in~\eqref{eq:thm12-C2v} for every $\gamma_* \in (0, \frac{1}{4 T_M})$ and, by completing the square (Lemma~\ref{lem:shifted-to-unshifted}), the lab-frame Gaussian bound in~\eqref{eq:thm12-C2v} for every $2\beta + \delta_0 \in (0, \frac{1}{4 T_M})$, together with the quantitative $O(\Kn)$ hydrodynamic convergence~\eqref{eq:thm12-rate}.
\item Because $F^{\Kn}$ and $\partial_v^\nu F^{\Kn}$ ($|\nu| \le 2$), $\nabla_x F^{\Kn}$ are continuous on $[0, \tau] \times \R^6$ with uniform Gaussian decay and $s_p = \frac{1}{p} < \frac{1}{2}$, the gain-minus-loss integrand in $\Qncsym(F^{\Kn}, F^{\Kn})$ is dominated by an integrable envelope uniformly on compact subsets of $[0, \tau] \times \R^6$ (cf.~\cite[Lemma~3.5]{NoncutoffNewton2027}), whence $\Qncsym(F^{\Kn}, F^{\Kn}) \in C([0, \tau] \times \R^6)$. From the PDE~\eqref{eq:noncutoff-intro},
\[
\partial_t F^{\Kn} = -v \cdot \nabla_x F^{\Kn} + \Kn^{-1}\Qncsym(F^{\Kn}, F^{\Kn}) \in C([0, \tau] \times \R^6),
\]
establishing $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$.
\item For uniform-in-$t$ asymptotic relaxation~\eqref{eq:thm12-asymp}, decompose $F^{\Kn} - M_\infty = (M - M_\infty) + \sum_{n = 1}^K \Kn^n F_n + \Kn^m \mu_M^{1/2} h$. Because $t \mapsto (\bar\rho - \rho_\infty, \bar u - u_0, \bar T - T_\infty)(t)$ is continuous into $H^S(\R^3)$ on compact $[0, \tau]$, its image is compact in $H^S(\R^3)$, so both $M - M_\infty$ and $\sum_{n = 1}^K \Kn^n F_n$ vanish uniformly in $t \in [0, \tau]$ as $|x| \to \infty$ in the weighted $C^2_v$ norm (Theorem~\ref{thm:povzner-hilbert}(ii)). Likewise, since $h \in C([0, \tau]; H^6_3(\R^6))$, the trajectory $\{h(t) : t \in [0, \tau]\}$ is compact in $H^6_3(\R^6)$, whence
\[
\lim_{\Rball \to \infty} \sup_{t \in [0, \tau]} \big\|\big(1 - \zeta(2 x / \Rball)\big) W_3 h(t)\big\|_{H^6(\R^6)} = 0
\]
(where $1 - \zeta(2 x / \Rball) \equiv 1$ on $\{|x| \ge \Rball\}$ has uniformly bounded derivatives for $\Rball \ge 1$, cf.~the proof of~\cite[Lemma~5.2]{NoncutoffNewton2027}). Applying the whole-space Sobolev embedding $H^2_x H^2_v(\R^6) \hookrightarrow L^\infty(\R^6)$ to $(1 - \zeta(2 x / \Rball)) W_3 \partial_v^\nu h$ ($|\nu| \le 2$) proves~\eqref{eq:thm12-asymp}.
\end{itemize}

\medskip
\noindent\emph{Step 3: Nonnegativity and uniqueness via cutoff removal.}
Fix any $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4 T_M}$. By Step~2 and Lemma~\ref{lem:log-truncation}(i), (iii), $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$ solves $(\partial_t + v \cdot \nabla_x) F^{\Kn} = \omega\,\Qnc(F^{\Kn}, F^{\Kn})$ with $\omega := \Kn^{-1}$, strictly positive initial datum $F_0^{\Kn} \ge \frac{1}{2} M(0) > 0$, $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$, and $\|\nabla_x F_0^{\Kn}\|_{\infty, 2\beta} \le M_F$. Applying the perturbed cutoff-removal continuation theorem~\cite[Theorem~4.3]{NoncutoffNewton2027} with $\omega = \Kn^{-1}$, $\widetilde F = F^{\Kn}$, and $\Res \equiv 0$ (which requires nonnegativity only for the initial datum $F_0^{\Kn}$, not for $\widetilde F(t)$ at $t > 0$) yields $R_1(\Kn) \ge 1$ and $C(\Kn) < \infty$ such that for every $R \ge R_1(\Kn)$, the truncated Boltzmann Cauchy problem
\[
(\partial_t + v \cdot \nabla_x) g_R = \frac{1}{\Kn}\, Q_R(g_R, g_R) \quad \text{on } [0, \tau] \times \R^6,
\qquad
g_R|_{t = 0} = F_0^{\Kn},
\]
admits a unique nonnegative classical solution $g_R \in C^1([0, \tau] \times \R^6)$, $g_R \ge 0$, obeying
\begin{equation}\label{eq:sec3-nonneg-limit}
\sup_{t \in [0, \tau]} \big\|g_R(t) - F^{\Kn}(t)\big\|_{\infty, 2\beta + \delta_0 / 4} \le C(\Kn)\, R^{2 - p}.
\end{equation}
Since $p > 2$, sending $R \to \infty$ in~\eqref{eq:sec3-nonneg-limit} gives $F^{\Kn}(t, x, v) = \lim_{R \to \infty} g_R(t, x, v) \ge 0$ everywhere on $[0, \tau] \times \R^3 \times \R^3$. Finally, if $\widetilde F \in C^1([0, \tau] \times \R^6)$ is any other classical solution of~\eqref{eq:noncutoff-intro} with $\widetilde F|_{t = 0} = F_0^{\Kn}$ satisfying $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F(t)\|_{\infty, 2\tilde\beta + \tilde\delta_0} < \infty$ for some $2\tilde\beta + \tilde\delta_0 \in (0, \frac{1}{4 T_M})$, then applying~\cite[Theorem~4.3]{NoncutoffNewton2027} at the smaller exponent $\min(2\beta + \delta_0, 2\tilde\beta + \tilde\delta_0)$ shows that the same unique truncated solution $g_R$ approximates both $F^{\Kn}$ and $\widetilde F$ within $O(R^{2 - p})$ as $R \to \infty$, whence $\widetilde F \equiv F^{\Kn}$. This completes the proof of Theorem~\ref{thm:local-global-nonneg}, and thereby of Theorem~\ref{thm:euler-boltz}.
\end{proof}

\section{Hyperbolic expanding-ball localization and Newtonian derivation of compressible Euler flows}\label{sec:newton-euler}

In this section we bridge the large-amplitude Gaussian-weighted non-cutoff Boltzmann family $F^{\Kn}$ constructed in Theorem~\ref{thm:euler-boltz} to deterministic three-dimensional grand-canonical Newtonian dynamics, proving Theorem~\ref{thm:euler-newton}. Throughout, we use the lab-frame Gaussian supremum and spatially summable Boltzmann norms
\[
\|h\|_{\infty, \gamma} := \sup_{(x, v) \in \R^3 \times \R^3} e^{\gamma |v|^2} |h(x, v)|,
\qquad
\|h\|_{C^1_{v, \gamma}} := \sum_{|\nu| \le 1} \|\partial_v^\nu h\|_{\infty, \gamma},
\]
\[
\|h\|_{\Bol_\gamma} := \sum_{k \in \Z^3} \sup_{|x - k| \le \sqrt{3}} \sup_{v \in \R^3} e^{\gamma |v|^2} |h(x, v)|,
\]
together with the shifted supremum norm $\|h\|_{\infty, \gamma; u_0} := \sup_{(x, v) \in \R^6} e^{\gamma |v - u_0|^2} |h(x, v)|$ centered at the far-field bulk velocity $u_0 \in \R^3$.

\subsection{Shifted-to-unshifted Gaussian weight comparison and hyperbolic expanding-ball localization}\label{subsec:euler-localization}

We first record the elementary strict-exponent comparison transferring Gaussian decay centered at $u_0$ into unshifted lab-frame weights (which are inequivalent at the same exponent when $u_0 \neq 0$) required by the cutoff-removal continuation theorem~\cite[Theorem~4.3]{NoncutoffNewton2027} and the short-range Boltzmann--Grad limit~\cite[Theorem~1.8]{DJW2026}.

\begin{lemma}[Shifted-to-unshifted Gaussian weight comparison]\label{lem:shifted-to-unshifted}
Let $u_0 \in \R^3$ and $0 < \gamma_1 < \gamma_2 < \infty$. Setting $\theta := \frac{\gamma_2 - \gamma_1}{\gamma_1} > 0$, one has the pointwise bound
\begin{equation}\label{eq:shift-to-lab}
e^{\gamma_1 |v|^2} \le \exp\!\left(\frac{\gamma_1 \gamma_2}{\gamma_2 - \gamma_1} |u_0|^2\right) e^{\gamma_2 |v - u_0|^2} \qquad \text{for all } v \in \R^3.
\end{equation}
\end{lemma}

\begin{proof}
By Cauchy--Schwarz and Young's inequality with parameter $\theta = (\gamma_2 - \gamma_1)/\gamma_1 > 0$,
\[
|v|^2 = |(v - u_0) + u_0|^2 \le (1 + \theta)|v - u_0|^2 + \left(1 + \frac{1}{\theta}\right)|u_0|^2 = \frac{\gamma_2}{\gamma_1} |v - u_0|^2 + \frac{\gamma_2}{\gamma_2 - \gamma_1} |u_0|^2.
\]
Multiplying by $\gamma_1$ and exponentiating yields~\eqref{eq:shift-to-lab}.
\end{proof}

Fix a smooth radial spatial cutoff $\zeta \in C^\infty_c(\R^3)$ with $0 \le \zeta \le 1$, $\zeta \equiv 1$ on $B_1$, $\supp(\zeta) \subset B_2$, and $|\nabla_x \zeta| \le C_\zeta$. For each localization radius $\Rball \ge 1$, set $\zeta_{\Rball}(x) := \zeta(x / \Rball)$ so that $\zeta_{\Rball} \equiv 1$ on $B_{\Rball}$, $\supp(\zeta_{\Rball}) \subset B_{2\Rball}$, and $|\nabla_x \zeta_{\Rball}| \le C_\zeta / \Rball$. Given a nonnegative classical solution $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$ of the hyperbolic Euler-scaled non-cutoff Boltzmann equation
\begin{equation}\label{eq:sec4-boltz-euler}
(\partial_t + v \cdot \nabla_x) F^{\Kn} = \Kn^{-1} \Qnc(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, \tau] \times \R^3_x \times \R^3_v,
\end{equation}
define the spatially localized density $\widetilde F_{\Rball}(t, x, v) := \zeta_{\Rball}(x) F^{\Kn}(t, x, v)$ and its initial total mass
\[
M_{\Kn, \Rball} := \iint_{\R^3 \times \R^3} \zeta_{\Rball}(x) F^{\Kn}(0, x, v) \dd x \dd v.
\]
By bilinearity of $\Qnc$ in the $v$-variable, $\widetilde F_{\Rball}$ solves the perturbed non-cutoff Boltzmann equation
\begin{equation}\label{eq:sec4-Ftilde-pde}
(\partial_t + v \cdot \nabla_x) \widetilde F_{\Rball} = \Kn^{-1} \Qnc(\widetilde F_{\Rball}, \widetilde F_{\Rball}) + \Res_{\Rball}, \qquad \widetilde F_{\Rball}|_{t = 0} = \zeta_{\Rball} F^{\Kn}(0),
\end{equation}
with localization residual
\begin{equation}\label{eq:sec4-Res-def}
\Res_{\Rball}(t, x, v) := (v \cdot \nabla_x \zeta_{\Rball}(x)) F^{\Kn}(t, x, v) + \Kn^{-1} \zeta_{\Rball}(x)\big(1 - \zeta_{\Rball}(x)\big) \Qnc(F^{\Kn}, F^{\Kn})(t, x, v).
\end{equation}

The following proposition extends the expanding-ball localization framework of~\cite[Proposition~5.1]{NoncutoffNewton2027} at $\sigma = 0$ from the unit-temperature equilibrium to an arbitrary constant far-field Maxwellian $M_\infty = M[\rho_\infty, u_0, T_\infty]$.

\begin{proposition}[Hyperbolic expanding-ball localization, cutoff approximation, and Newtonian rescaling for general $M_\infty$]\label{prop:euler-localization}
Let $p > 2$, let $\chi$ be an admissible $C^2$ cutoff satisfying~\cite[Assumption~1.1]{NoncutoffNewton2027} (with support radius $\Lambda \ge 2$, for example the universal $[0, 4]$ monotone plateau polynomial $\chi_0$ of~\cite[Lemma~2.2]{NoncutoffNewton2027}), and let $M_\infty(v) := \rho_\infty (2\pi T_\infty)^{-3/2} \exp(-|v - u_0|^2 / (2 T_\infty))$ with $\rho_\infty > 0$, $u_0 \in \R^3$, and $T_\infty > 0$. Fix $\Kn > 0$, $\tau > 0$, and $\beta, \delta_0 > 0$ obeying
\begin{equation}\label{eq:sec4-beta-window}
2\beta + \delta_0 < \frac{1}{2 T_\infty}.
\end{equation}
Set the linearly decreasing weight exponent $\gamma(t) := 2\beta + \frac{\delta_0}{2} - \frac{\delta_0}{4\tau} t$ for $t \in [0, \tau]$. Suppose $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$ is a nonnegative solution of~\eqref{eq:sec4-boltz-euler} satisfying:
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform lab-frame Gaussian $C^1_v$ regularity:}
\begin{equation}\label{eq:sec4-hyp-C1v}
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta + \delta_0} \le M_F < \infty,
\qquad
\|\nabla_x F^{\Kn}(0)\|_{\infty, 2\beta + \delta_0} < \infty;
\end{equation}
\item \emph{Uniform asymptotic relaxation to $M_\infty$:}
\begin{equation}\label{eq:sec4-hyp-asymp}
\lim_{\Rball \to \infty} \sup_{t \in [0, \tau]} \sup_{|x| \ge \Rball} \sum_{|\nu| \le 1} \sup_{v \in \R^3} e^{(2\beta + \delta_0)|v|^2} \big|\partial_v^\nu\big(F^{\Kn}(t, x, v) - M_\infty(v)\big)\big| = 0;
\end{equation}
\item \emph{Positive localized mass:} $M_{\Kn, \Rball} > 0$ for all $\Rball \ge 1$.
\end{enumerate}
Then the following hold:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform residual decay:} For every $\Rball \ge 1$, $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F_{\Rball}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$, and
\begin{equation}\label{eq:sec4-Res-vanish}
\lim_{\Rball \to \infty} \sup_{t \in [0, \tau]} \|\Res_{\Rball}(t)\|_{\infty, \gamma(t)} = 0.
\end{equation}
\item \emph{Cutoff-removal Boltzmann approximation:} There exist constants $C(\Kn, \tau) < \infty$ and $R_0 = R_0(\Kn, \tau) \ge 1$ (depending on $\Kn, \tau, p, \chi, \beta, \delta_0, M_F$, and completely independent of $\Rball$ and $R$), together with a localization threshold $\Rball_0 = \Rball_0(\Kn, \tau) \ge 1$ (which may additionally depend on the exterior relaxation modulus in~\eqref{eq:sec4-hyp-asymp} and the spatial cutoff $\zeta$, while remaining independent of $\Rball$ and $R$), such that for every $\Rball \ge \Rball_0$ and every $R \ge R_0$, the truncated Boltzmann Cauchy problem (with finite-range collision operator $Q_R$ defined in Section~\ref{subsec:setup} via~\cite[Eqs.~(1.9) and~(2.6)]{NoncutoffNewton2027})
\begin{equation}\label{eq:sec4-gRR-pde}
(\partial_t + v \cdot \nabla_x) g_{R, \Rball} = \Kn^{-1} Q_R(g_{R, \Rball}, g_{R, \Rball}), \qquad g_{R, \Rball}(0, x, v) = \zeta_{\Rball}(x) F^{\Kn}(0, x, v),
\end{equation}
admits a unique nonnegative classical solution $g_{R, \Rball} \in C^1([0, \tau] \times \R^3 \times \R^3)$ obeying $\sup_{t \in [0, \tau]} \|g_{R, \Rball}(t)\|_{\infty, \gamma(t)} \le 2 M_F$, $\sup_{t \in [0, \tau]} \iint_{\R^6} e^{\frac{\beta}{2}|v|^2} g_{R, \Rball}(t)\dd x\dd v < \infty$, exact mass and kinetic energy conservation
\begin{equation}\label{eq:sec4-gRR-cons}
\iint_{\R^6} g_{R, \Rball}(t)\dd x\dd v = M_{\Kn, \Rball},
\qquad
\iint_{\R^6} |v|^2 g_{R, \Rball}(t)\dd x\dd v = \iint_{\R^6} |v|^2 \zeta_{\Rball} F^{\Kn}(0)\dd x\dd v,
\end{equation}
and the quantitative weighted error bound
\begin{equation}\label{eq:sec4-gRR-err}
\sup_{t \in [0, \tau]} \|g_{R, \Rball}(t) - \widetilde F_{\Rball}(t)\|_{\infty, 2\beta + \delta_0/4} \le C(\Kn, \tau)\left(R^{2 - p} + \sup_{t \in [0, \tau]} \|\Res_{\Rball}(t)\|_{\infty, \gamma(t)}\right).
\end{equation}
\item \emph{Exact Newtonian rescaling, uniform marginal convergence, and energy-weighted one-particle convergence:} Fix $(\Kn, \Rball, R)$ as in~(2), and set
\begin{equation}\label{eq:sec4-rescaling}
L := \frac{1}{\Lambda R}\sqrt{\frac{\Kn}{M_{\Kn, \Rball}}}, \qquad y := L x, \qquad s_{\mathrm{kin}} := L t, \qquad \hat g(s_{\mathrm{kin}}, y, v) := \frac{1}{M_{\Kn, \Rball} L^3} g_{R, \Rball}(t, x, v).
\end{equation}
For each $\eps > 0$, set $\tilde\eps := \Lambda R L \eps = \eps \sqrt{\Kn / M_{\Kn, \Rball}}$, and consider the deterministic three-dimensional Newtonian particle system~\eqref{eq:newton-intro} with truncated pair potential $\phi_R(|x| / \eps) = (|x| / \eps)^{-p} \chi(|x| / (R\eps))$ (range $\Lambda R \eps$), started from the grand-canonical law~\eqref{eq:gc-law} with initial one-particle probability density $f_{0, \Rball} := M_{\Kn, \Rball}^{-1} \zeta_{\Rball} F^{\Kn}(0)$, initial exclusion $|x_i - x_j| \ge \Lambda R \eps$, and hyperbolic activity
\begin{equation}\label{eq:sec4-activity}
\mu_{\Kn, \Rball, \eps} := \frac{M_{\Kn, \Rball}}{\Kn\,\eps^2}.
\end{equation}
Let $F_k^{(\Rball)}(t, X_k, V_k) := M_{\Kn, \Rball}^k F_k^{\eps, R}(t, X_k, V_k)$ ($k \ge 1$) denote the density-normalized $k$-particle factorial marginal at physical time $t \in [0, \tau]$, characterized for every bounded measurable $a$ on $(\R^3 \times \R^3)^k$ by
\begin{equation}\label{eq:sec4-Fk-def}
\int_{(\R^6)^k} a(Z_k)\, F_k^{(\Rball)}(t, Z_k)\dd Z_k = (\Kn\,\eps^2)^k\,\E\Bigg[\sum_{\substack{1 \le i_1, \dots, i_k \le N \\ i_1, \dots, i_k \text{ distinct}}} a\big(z_{i_1}(t), \dots, z_{i_k}(t)\big)\Bigg].
\end{equation}
By monotone truncation,~\eqref{eq:sec4-Fk-def} extends immediately to all nonnegative measurable observables $a \ge 0$ (and hence to every measurable $a$ with $\int |a|\, F_k^{(\Rball)}\dd Z_k < \infty$).
Then there exist a universal exponent $\theta_{\mathrm{DJW}} = \theta_{\mathrm{DJW}}(3, C^0_\Phi) > 0$ and a threshold $\eps_0(\Kn, \Rball, R, \tau) > 0$ such that for every $0 < \eps \le \eps_0(\Kn, \Rball, R, \tau)$ and every integer $1 \le k \le |\log\tilde\eps|$,
\begin{equation}\label{eq:sec4-Fk-L1}
\sup_{t \in [0, \tau]} \big\|F_k^{(\Rball)}(t) - g_{R, \Rball}(t)^{\otimes k}\big\|_{L^1((\R^3 \times \R^3)^k)} \le M_{\Kn, \Rball}^k \tilde\eps^{\theta_{\mathrm{DJW}}},
\end{equation}
and the one-particle marginal satisfies both the mass upper bound $\iint_{\R^6} F_1^{(\Rball)}(t)\dd x\dd v \le M_{\Kn, \Rball}$ for all $t \in [0, \tau]$ and the energy-weighted $L^1$ convergence
\begin{equation}\label{eq:sec4-F1-weighted}
\lim_{\eps \downarrow 0} \sup_{t \in [0, \tau]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\,\big|F_1^{(\Rball)}(t, x, v) - g_{R, \Rball}(t, x, v)\big|\dd x\dd v = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Proof of~(1).}
Since $\zeta_{\Rball}$ depends only on $x$ and $0 \le \zeta_{\Rball} \le 1$, differentiating $\widetilde F_{\Rball} = \zeta_{\Rball} F^{\Kn}$ in $v$ gives $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F_{\Rball}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$ uniformly in $\Rball \ge 1$. For the transport term in~\eqref{eq:sec4-Res-def}, because $\gamma(t) \le 2\beta + \frac{\delta_0}{2}$ on $[0, \tau]$, we have $|v| e^{(\gamma(t) - 2\beta - \delta_0)|v|^2} \le |v| e^{-\frac{\delta_0}{2}|v|^2} \le C(\delta_0)$, so
\begin{equation}\label{eq:sec4-Res-trans}
\sup_{t \in [0, \tau]} \|(v \cdot \nabla_x \zeta_{\Rball}) F^{\Kn}(t)\|_{\infty, \gamma(t)} \le \frac{C_\zeta C(\delta_0) M_F}{\Rball} \xrightarrow{\;\Rball \to \infty\;} 0.
\end{equation}
For the annulus collision term, set $\eta^{\Kn} := F^{\Kn} - M_\infty$. Because $M_\infty$ is a constant Maxwellian, $\Qnc(M_\infty, M_\infty) = 0$ identically, so bilinearity gives
\[
\Qnc(F^{\Kn}, F^{\Kn}) = \Qnc(M_\infty, \eta^{\Kn}) + \Qnc(\eta^{\Kn}, M_\infty) + \Qnc(\eta^{\Kn}, \eta^{\Kn}).
\]
By~\eqref{eq:sec4-beta-window}, choose $\gamma_2 \in (2\beta + \delta_0, \frac{1}{2 T_\infty})$; Lemma~\ref{lem:shifted-to-unshifted} applied with $\gamma_1 = 2\beta + \delta_0$ implies that $e^{(2\beta + \delta_0)|v|^2} (1 + |v - u_0|) e^{-|v - u_0|^2 / (2 T_\infty)}$ is uniformly bounded on $\R^3_v$, whence $\|M_\infty\|_{C^1_{v, 2\beta + \delta_0}} \le C_\infty < \infty$. Since $\zeta_{\Rball}(1 - \zeta_{\Rball})$ is supported on the annulus $\Rball \le |x| \le 2\Rball$ with $0 \le \zeta_{\Rball}(1 - \zeta_{\Rball}) \le \frac{1}{4}$ and $\gamma(t) + \frac{\delta_0}{2} \le 2\beta + \delta_0$ on $[0, \tau]$, applying the weighted bilinear bound~\cite[Lemma~3.5]{NoncutoffNewton2027} (with $\tilde\delta_0 = \frac{\delta_0}{2}$) pointwise in $(t, x)$ over $\Rball \le |x| \le 2\Rball$ yields
\begin{align*}
&\sup_{t \in [0, \tau]} \left\|\Kn^{-1} \zeta_{\Rball}(1 - \zeta_{\Rball}) \Qnc(F^{\Kn}, F^{\Kn})(t)\right\|_{\infty, \gamma(t)} \\
&\quad \le \frac{C_{\mathrm{nc}}}{4\Kn}\big(2 C_\infty + M_F + C_\infty\big) \sup_{t \in [0, \tau]} \sup_{|x| \ge \Rball} \|\eta^{\Kn}(t, x, \cdot)\|_{C^1_{v, 2\beta + \delta_0}} \xrightarrow{\;\Rball \to \infty\;} 0
\end{align*}
by~\eqref{eq:sec4-hyp-asymp}. Combining this with~\eqref{eq:sec4-Res-trans} proves~\eqref{eq:sec4-Res-vanish}.

\medskip
\noindent\emph{Step 2: Proof of~(2).}
The perturbed equation~\eqref{eq:sec4-Ftilde-pde} has the exact canonical form of~\cite[Theorem~4.3]{NoncutoffNewton2027} on $[0, \tau]$ with collision rate $\omega := \Kn^{-1}$ and nonnegative initial datum $\widetilde F_{\Rball}(0) = \zeta_{\Rball} F^{\Kn}(0) \ge 0$. Because $\zeta_{\Rball} F^{\Kn}(0)$ is supported in $B_{2\Rball}$ and satisfies~\eqref{eq:sec4-hyp-C1v}, we have $\|\widetilde F_{\Rball}(0)\|_{\Bol_{2\beta}} + \|\nabla_x \widetilde F_{\Rball}(0)\|_{\Bol_{2\beta}} < \infty$, hence in particular $\iint_{\R^6} e^{\beta |v|^2} \widetilde F_{\Rball}(0)\dd x\dd v < \infty$. Since the uniform bound $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F_{\Rball}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$ is independent of $\Rball$ and $\sup_{[0, \tau]} \|\Res_{\Rball}\|_{\infty, \gamma} \to 0$ as $\Rball \to \infty$, applying~\cite[Theorem~4.3]{NoncutoffNewton2027} with $\omega = \Kn^{-1}$ yields constants $C(\Kn, \tau), \Rball_0(\Kn, \tau), R_0(\Kn, \tau)$ independent of $\Rball$ and $R$ such that for all $\Rball \ge \Rball_0$ and $R \ge R_0$, equation~\eqref{eq:sec4-gRR-pde} admits a unique nonnegative classical solution $g_{R, \Rball} \in C^1([0, \tau] \times \R^6)$ satisfying $\sup_{[0, \tau]} \|g_{R, \Rball}\|_{\infty, \gamma} \le 2 M_F$, $\sup_{[0, \tau]} \iint e^{\frac{\beta}{2}|v|^2} g_{R, \Rball}\dd x\dd v < \infty$,~\eqref{eq:sec4-gRR-cons}, and~\eqref{eq:sec4-gRR-err}.

\medskip
\noindent\emph{Step 3: Proof of~(3).}
Fix $(\Kn, \Rball, R)$ as in~(2) and define $L, y, s_{\mathrm{kin}}, \hat g$ by~\eqref{eq:sec4-rescaling}, with $s_{\max} := L \tau$. By~\eqref{eq:sec4-gRR-cons} and $\dd y = L^3 \dd x$, $\iint_{\R^6} \hat g(s_{\mathrm{kin}}, y, v)\dd y\dd v = 1$. Writing $\tilde\Phi_R(q) := \phi_R(\Lambda R |q|)$, we have $Q_R(h, h) = (\Lambda R)^2 Q_{\tilde\Phi_R}(h, h)$ (as in~\cite[Section~4.2, Step~1(b)]{NoncutoffNewton2027}) and $L^2 = \Kn / ((\Lambda R)^2 M_{\Kn, \Rball})$, so~\eqref{eq:sec4-gRR-pde} transforms identically into
\[
(\partial_{s_{\mathrm{kin}}} + v \cdot \nabla_y)\hat g(s_{\mathrm{kin}}, y, v) = Q_{\tilde\Phi_R}(\hat g, \hat g)(s_{\mathrm{kin}}, y, v) \qquad \text{on } [0, s_{\max}] \times \R^3 \times \R^3.
\]
Moreover, $\tilde\Phi_R$ verifies~\cite[Assumptions~1.5--1.7]{DJW2026} (with $C^0_\Phi \ge 3 = d$) by~\cite[Assumption~1.1]{NoncutoffNewton2027}, $\hat g(0)$ is compactly supported in $B_{2 L \Rball}$ with $\|\hat g(0)\|_{\Bol_{2\beta}} + \|\nabla_y \hat g(0)\|_{\Bol_{2\beta}} < \infty$, and $\sup_{[0, s_{\max}]} \|\hat g\|_{\infty, 2\beta} \le 2 M_F / (M_{\Kn, \Rball} L^3) < \infty$. Under the exact microscopic coordinate rescaling $y_i(s_{\mathrm{kin}}) = L x_i(t)$, $v_i(s_{\mathrm{kin}}) = v_i(t)$, $s_{\mathrm{kin}} = L t$, and $\tilde\eps = \Lambda R L \eps = \eps \sqrt{\Kn / M_{\Kn, \Rball}}$, the Newtonian dynamics~\eqref{eq:newton-intro}, exclusion $|x_i - x_j| \ge \Lambda R \eps$, initial density $f_{0, \Rball}$, and activity $\mu_{\Kn, \Rball, \eps} = M_{\Kn, \Rball} / (\Kn\,\eps^2) = \tilde\eps^{-2}$ coincide identically with the grand-canonical Newtonian process of~\cite[Definitions~1.1 and~1.3]{DJW2026} for $\tilde\Phi_R$, $\tilde\eps$, and $\hat g(0)$, with $F_k^{(\Rball)}(t, X_k, V_k) = M_{\Kn, \Rball}^k L^{3k} \hat F_k^{\tilde\eps}(s_{\mathrm{kin}}, L X_k, V_k)$. Applying~\cite[Theorem~1.8]{DJW2026} directly yields~\eqref{eq:sec4-Fk-L1}.

For the mass bound, conservation of particle number $N(t) = N(0)$ along every Newtonian trajectory and the elementary grand-canonical exclusion inequality $0 \le \hat F_1^{\tilde\eps}(0, y, v) \le \hat g(0, y, v)$ from~\cite[Eqs.~(1.7)--(1.11)]{DJW2026} give
\[
\iint_{\R^6} F_1^{(\Rball)}(t)\dd x\dd v = M_{\Kn, \Rball} \iint_{\R^6} \hat F_1^{\tilde\eps}(s_{\mathrm{kin}})\dd y\dd v = M_{\Kn, \Rball} \iint_{\R^6} \hat F_1^{\tilde\eps}(0)\dd y\dd v \le M_{\Kn, \Rball}.
\]
Likewise, initial exclusion $|y_i(0) - y_j(0)| \ge \tilde\eps$ (zero initial potential energy), repulsiveness $\tilde\Phi_R \ge 0$, and total energy conservation~\cite[Eq.~(1.3)]{DJW2026} yield $\frac{1}{2}\sum_{i = 1}^N |v_i(s_{\mathrm{kin}})|^2 \le \frac{1}{2}\sum_{i = 1}^N |v_i(0)|^2$. Taking expectations, using $\hat F_1^{\tilde\eps}(0) \le \hat g(0)$ and exact kinetic energy conservation~\eqref{eq:sec4-gRR-cons} for $\hat g$ gives $\iint |v|^2 \hat F_1^{\tilde\eps}(s_{\mathrm{kin}})\dd y\dd v \le \iint |v|^2 \hat g(s_{\mathrm{kin}})\dd y\dd v$ for all $s_{\mathrm{kin}} \in [0, s_{\max}]$. Splitting at $|v| \le V$ versus $|v| > V$ ($V \ge 1$) produces
\[
\begin{aligned}
\iint_{\R^6} (1 + |v|^2)\big|\hat F_1^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big|\dd y\dd v
&\le (1 + 2 V^2) \big\|\hat F_1^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big\|_{L^1} \\
&\quad + 2 \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}})\dd y\dd v.
\end{aligned}
\]
The second term vanishes uniformly on $[0, s_{\max}]$ as $V \to \infty$ because $\sup_{[0, \tau]} \iint e^{\frac{\beta}{2}|v|^2} g_{R, \Rball}\dd x\dd v < \infty$ from~(2); letting $\eps \downarrow 0$ via~\eqref{eq:sec4-Fk-L1} ($k = 1$), then sending $V \to \infty$ and multiplying by $M_{\Kn, \Rball}$, proves~\eqref{eq:sec4-F1-weighted}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:euler-newton}}\label{subsec:proof-euler-newton}

\begin{proof}[Proof of Theorem~\ref{thm:euler-newton}]
Let $(\bar\rho, \bar u, \bar T)$ be a classical solution of the three-dimensional compressible Euler system on $[0, \tau] \times \R^3$ relaxing to $(\rho_\infty, u_0, T_\infty)$ as $|x| \to \infty$ and satisfying the hypotheses of Theorem~\ref{thm:euler-boltz}, with reference temperature $T_M \in (\frac{1}{2}\sup \bar T, \inf \bar T)$. By Theorem~\ref{thm:euler-boltz}, there exist $\Kn_0 > 0$ and, for every $\Kn \in (0, \Kn_0]$, a nonnegative classical solution $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$ of~\eqref{eq:sec4-boltz-euler}. Fix $\beta, \delta_0 > 0$ and $\gamma_*$ obeying
\[
0 < 2\beta + \delta_0 < \gamma_* < \frac{1}{4 T_M}.
\]
Because $T_\infty \le \sup \bar T < 2 T_M$, we have $\frac{1}{4 T_M} < \frac{1}{2 T_\infty}$, so~\eqref{eq:sec4-beta-window} holds automatically. Applying Lemma~\ref{lem:shifted-to-unshifted} (with $\gamma_1 = 2\beta + \delta_0$ and $\gamma_2 = \gamma_*$) to the uniform shifted Gaussian $C^2_v$ bound, uniform asymptotic relaxation to $M_\infty$, and quantitative $O(\Kn)$ Euler approximation of Theorem~\ref{thm:euler-boltz} shows that every $F^{\Kn}$ ($\Kn \in (0, \Kn_0]$) satisfies hypotheses~(i)--(iii) of Proposition~\ref{prop:euler-localization} with an $M_F < \infty$ independent of $\Kn$ (note that $F^{\Kn}(0) \ge \frac{1}{2} M[\bar\rho_0, \bar u_0, \bar T_0]$ yields $M_{\Kn, \Rball} \ge \frac{2\pi}{3} \Rball^3 \inf \bar\rho_0 > 0$ for all $\Rball \ge 1$), together with the lab-frame convergence rate
\begin{equation}\label{eq:sec4-FK-M-rate}
\sup_{t \in [0, \tau]} \big\|F^{\Kn}(t) - M[\bar\rho(t), \bar u(t), \bar T(t)]\big\|_{\infty, 2\beta + \delta_0} \le C_0 \Kn,
\end{equation}
where $C_0 < \infty$ is independent of $\Kn \in (0, \Kn_0]$.

We inductively construct a strictly monotone diagonal sequence $(\Kn_m, \Rball_m, R_m, \eps_m)_{m \ge 1}$ with $\Kn_m \downarrow 0$, $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and vanishing physical interaction range $\Lambda R_m \eps_m \to 0$. For each integer $m \ge 1$ (with the $m - 1$ monotonicity constraints omitted when $m = 1$):
\begin{enumerate}
\item Choose $\Kn_m \in (0, \min(\Kn_0, \frac{1}{m}, \Kn_{m - 1}))$ (so $\Kn_m \le \Kn_0$ and $\Kn_m < \Kn_{m - 1}$ for $m \ge 2$), and set the velocity truncation radius
\begin{equation}\label{eq:sec4-Vm-def}
V_m := \max\!\left(1,\; \sqrt{\frac{1}{\beta} \log m}\right).
\end{equation}
\item With $\Kn = \Kn_m$ fixed, let $C(\Kn_m, \tau)$, $\Rball_0(\Kn_m, \tau)$, and $R_0(\Kn_m, \tau)$ be the constants of Proposition~\ref{prop:euler-localization}(2). Using~\eqref{eq:sec4-Res-vanish}, choose $\Rball_m > \max(m, \Rball_0(\Kn_m, \tau), \Rball_{m - 1})$ so large that
\[
C(\Kn_m, \tau) \sup_{t \in [0, \tau]} \|\Res_{\Rball_m}(t)\|_{\infty, \gamma(t)} \le \frac{1}{m}.
\]
\item Since $p > 2$, choose $R_m > \max(m, R_0(\Kn_m, \tau), R_{m - 1})$ so large that $C(\Kn_m, \tau) R_m^{2 - p} \le \frac{1}{m}$. Let $g_m := g_{R_m, \Rball_m} \in C^1([0, \tau] \times \R^6)$ be the nonnegative truncated Boltzmann solution of~\eqref{eq:sec4-gRR-pde} with mass $M_m := M_{\Kn_m, \Rball_m} > 0$. By~\eqref{eq:sec4-gRR-err},
\begin{equation}\label{eq:sec4-diag-gm}
\sup_{t \in [0, \tau]} \|g_m(t) - \zeta_{\Rball_m} F^{\Kn_m}(t)\|_{\infty, 2\beta + \delta_0/4} \le \frac{2}{m},
\qquad
\sup_{t \in [0, \tau]} \|g_m(t)\|_{\infty, 2\beta} \le 2 M_F.
\end{equation}
\item With $(\Kn_m, \Rball_m, R_m)$ fixed, apply Proposition~\ref{prop:euler-localization}(3) with hyperbolic activity $\mu_m := M_m / (\Kn_m \eps_m^2)$ and $\tilde\eps_m := \eps_m \sqrt{\Kn_m / M_m}$. Using~\eqref{eq:sec4-Fk-L1} and~\eqref{eq:sec4-F1-weighted}, choose $\eps_m > 0$ obeying $\eps_m < \min\{1/m,\, (m \Lambda R_m)^{-1},\, \eps_{m - 1}\}$ and $\eps_m \le \eps_0(\Kn_m, \Rball_m, R_m, \tau)$ (simultaneously enforcing strict decrease $\eps_m < \eps_{m - 1}$ and $\Lambda R_m \eps_m < 1/m$) such that $|\log\tilde\eps_m| \ge \max(2, m)$ and the density-normalized marginals $F_k^{(m)}(t) := M_m^k F_k^{\eps_m, R_m}(t)$ obey
\begin{align}
\sup_{t \in [0, \tau]} \big\|F_k^{(m)}(t) - g_m(t)^{\otimes k}\big\|_{L^1((\R^3 \times \R^3)^k)} &\le \frac{1}{m} \qquad \forall\, 1 \le k \le \max(2, m), \label{eq:sec4-diag-Fk} \\
V_m^4 \sup_{t \in [0, \tau]} \Big(\big\|F_2^{(m)}(t) - g_m(t)^{\otimes 2}\big\|_{L^1} + 2 M_m \big\|F_1^{(m)}(t) - g_m(t)\big\|_{L^1} & \nonumber \\
+ \Kn_m \eps_m^2 M_m\Big) &\le \frac{1}{m}, \label{eq:sec4-diag-var} \\
\sup_{t \in [0, \tau]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\,\big|F_1^{(m)}(t, x, v) - g_m(t, x, v)\big|\dd x\dd v &\le \frac{1}{m}. \label{eq:sec4-diag-w1}
\end{align}
\end{enumerate}

Write $M(t, x, v) := M[\bar\rho(t, x), \bar u(t, x), \bar T(t, x)](v)$ for brevity.

\medskip
\noindent\emph{Proof of~(i) (Local propagation of chaos to $M[\bar\rho, \bar u, \bar T]^{\otimes k}$).}
Fix any compact set $K \subset \R^3$ and any integer $k \ge 1$, and pick $R_K \ge 1$ with $K \subset B_{R_K}$. For every $m \ge \max(k, \lceil R_K \rceil)$, we have $\zeta_{\Rball_m} \equiv 1$ on $K$, so~\eqref{eq:sec4-diag-gm} and~\eqref{eq:sec4-FK-M-rate} yield
\begin{equation}\label{eq:sec4-gm-M-wL1}
\begin{aligned}
&\sup_{t \in [0, \tau]} \iint_{K \times \R^3} (1 + |v|^2)\,\big|g_m(t, x, v) - M(t, x, v)\big|\dd x\dd v \\
&\quad \le |K| \left(\int_{\R^3} (1 + |v|^2) e^{-2\beta |v|^2}\dd v\right)\!\left(\frac{2}{m} + C_0 \Kn_m\right) \xrightarrow{\;m \to \infty\;} 0.
\end{aligned}
\end{equation}
In particular, $\sup_{t \in [0, \tau]} \|g_m(t) - M(t)\|_{L^1(K \times \R^3)} \to 0$. Since $\|g_m(t)\|_{L^1(K \times \R^3)} + \|M(t)\|_{L^1(K \times \R^3)} \le C_K$ uniformly for $m \ge \lceil R_K \rceil$, combining~\eqref{eq:sec4-diag-Fk} with the $L^1$ tensor-power telescoping estimate
\[
\|g_m^{\otimes k} - M^{\otimes k}\|_{L^1((K \times \R^3)^k)} \le k\, C_K^{k - 1} \|g_m - M\|_{L^1(K \times \R^3)}
\]
yields $\sup_{t \in [0, \tau]} \|F_k^{(m)}(t) - M(t)^{\otimes k}\|_{L^1((K \times \R^3)^k)} \to 0$.

\medskip
\noindent\emph{Proof of~(ii) (Energy-weighted convergence of macroscopic fluid moments).}
Define the microscopic one-particle mass, momentum, and total energy densities
\[
\rho^{(m)}(t, x) := \int_{\R^3} F_1^{(m)}(t, x, v)\dd v,
\qquad
m^{(m)}(t, x) := \int_{\R^3} v\, F_1^{(m)}(t, x, v)\dd v,
\]
\[
E^{(m)}(t, x) := \int_{\R^3} \frac{|v|^2}{2}\, F_1^{(m)}(t, x, v)\dd v.
\]
Direct Gaussian integration of $M(t, x, v) = \bar\rho(2\pi\bar T)^{-3/2} e^{-|v - \bar u|^2 / (2\bar T)}$ gives $\int M\dd v = \bar\rho$, $\int v M\dd v = \bar\rho \bar u$, and $\int \frac{1}{2}|v|^2 M\dd v = \frac{1}{2}\bar\rho|\bar u|^2 + \frac{3}{2}\bar\rho\bar T =: \bar E$. Because $1 + |v| + \frac{1}{2}|v|^2 \le 2(1 + |v|^2)$, combining~\eqref{eq:sec4-diag-w1} and~\eqref{eq:sec4-gm-M-wL1} gives, for every compact $K \subset \R^3$ and all $m \ge \lceil R_K \rceil$,
\begin{align*}
&\sup_{t \in [0, \tau]} \Big(\|\rho^{(m)}(t) - \bar\rho(t)\|_{L^1(K)} + \|m^{(m)}(t) - (\bar\rho \bar u)(t)\|_{L^1(K)} + \|E^{(m)}(t) - \bar E(t)\|_{L^1(K)}\Big) \\
&\quad \le 2 \sup_{t \in [0, \tau]} \iint_{K \times \R^3} (1 + |v|^2)\,\big|F_1^{(m)}(t) - M(t)\big|\dd x\dd v \\
&\quad \le \frac{2}{m} + 2 \sup_{t \in [0, \tau]} \iint_{K \times \R^3} (1 + |v|^2)\,\big|g_m(t) - M(t)\big|\dd x\dd v \xrightarrow{\;m \to \infty\;} 0.
\end{align*}

\medskip
\noindent\emph{Proof of~(iii) (Uniform-in-time empirical observable convergence in probability).}
Let $a : \R^3 \times \R^3 \to \R$ be any measurable observable satisfying $|a(x, v)| \le C_a (1 + |v|^2)\mathbf{1}_K(x)$ for a compact set $K \subset B_{R_K}$ (covering in particular all localized mass, momentum, and kinetic energy tests $\varphi(x)\{1, v_j, \frac{1}{2}|v|^2\}$ with $\varphi \in L^\infty_c(\R^3)$). Set $\bar I_a(t) := \iint_{\R^6} a(x, v) M(t, x, v)\dd x\dd v$ and consider the empirical observable
\[
\mathcal{E}_m(t, a) := \Kn_m \eps_m^2 \sum_{i = 1}^N a\big(x_i(t), v_i(t)\big).
\]
Decompose $a = a_{V_m} + a_{V_m}^c$ with $a_{V_m} := a\,\mathbf{1}_{|v| \le V_m}$ and $a_{V_m}^c := a\,\mathbf{1}_{|v| > V_m}$ (for $V_m$ from~\eqref{eq:sec4-Vm-def}), and split $\mathcal{E}_m(t, a) - \bar I_a(t) = J_1^{(m)}(t) + J_2^{(m)}(t) + J_3^{(m)}(t)$, where
\begin{align*}
J_1^{(m)}(t) &:= \Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}\big(z_i(t)\big) - \iint_{\R^6} a_{V_m}(z) g_m(t, z)\dd z, \\
J_2^{(m)}(t) &:= \Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}^c\big(z_i(t)\big) - \iint_{\R^6} a_{V_m}^c(z) g_m(t, z)\dd z, \\
J_3^{(m)}(t) &:= \iint_{\R^6} a(z)\big(g_m(t, z) - M(t, z)\big)\dd z.
\end{align*}
By~\eqref{eq:sec4-gm-M-wL1}, the deterministic term satisfies $\sup_{t \in [0, \tau]} |J_3^{(m)}(t)| \to 0$. For the bounded random part $J_1^{(m)}(t)$, we have $\|a_{V_m}\|_\infty \le 2 C_a V_m^2$. Expanding $\E[J_1^{(m)}(t)^2]$ via~\eqref{eq:sec4-Fk-def} ($k = 1, 2$), using $\iint g_m(t) = M_m$ and $\iint F_1^{(m)}(t) \le M_m$ from Proposition~\ref{prop:euler-localization}(3), yields
\begin{align*}
\E\big[J_1^{(m)}(t)^2\big]
&= \iint_{(\R^6)^2} a_{V_m}(z_1) a_{V_m}(z_2)\big(F_2^{(m)}(t, z_1, z_2) - g_m(t, z_1) g_m(t, z_2)\big)\dd z_1\dd z_2 \\
&\quad - 2\left(\iint_{\R^6} a_{V_m} g_m(t)\dd z\right)\!\left(\iint_{\R^6} a_{V_m}\big(F_1^{(m)}(t) - g_m(t)\big)\dd z\right) \\
&\quad + \Kn_m \eps_m^2 \iint_{\R^6} a_{V_m}(z)^2 F_1^{(m)}(t, z)\dd z \\
&\le 4 C_a^2 V_m^4 \Big(\big\|F_2^{(m)}(t) - g_m(t)^{\otimes 2}\big\|_{L^1} + 2 M_m \big\|F_1^{(m)}(t) - g_m(t)\big\|_{L^1} + \Kn_m \eps_m^2 M_m\Big) \\
&\le \frac{4 C_a^2}{m}
\end{align*}
by~\eqref{eq:sec4-diag-var}, whence $\sup_{t \in [0, \tau]} \E[|J_1^{(m)}(t)|] \le 2 C_a m^{-1/2} \to 0$. For the velocity-tail part $J_2^{(m)}(t)$, taking expectations via~\eqref{eq:sec4-Fk-def} ($k = 1$) and applying~\eqref{eq:sec4-diag-gm} and~\eqref{eq:sec4-diag-w1} gives
\begin{align*}
\sup_{t \in [0, \tau]} \E\big[|J_2^{(m)}(t)|\big]
&\le C_a \sup_{t \in [0, \tau]} \iint_{K \times \{|v| > V_m\}} (1 + |v|^2)\big(F_1^{(m)}(t) + g_m(t)\big)\dd x\dd v \\
&\le C_a \sup_{t \in [0, \tau]} \iint_{\R^6} (1 + |v|^2)\big|F_1^{(m)}(t) - g_m(t)\big|\dd x\dd v \\
&\quad + 2 C_a \sup_{t \in [0, \tau]} \iint_{K \times \{|v| > V_m\}} (1 + |v|^2) g_m(t)\dd x\dd v \\
&\le \frac{C_a}{m} + 4 C_a M_F |K| \int_{|v| > V_m} (1 + |v|^2) e^{-2\beta |v|^2}\dd v \\
&\le \frac{C_a}{m} + C(a, \beta, M_F, K) e^{-\beta V_m^2} \le \frac{C'(a, \beta, M_F, K)}{m} \xrightarrow{\;m \to \infty\;} 0,
\end{align*}
using $e^{-\beta V_m^2} \le 1/m$ from~\eqref{eq:sec4-Vm-def}. Consequently, $\sup_{t \in [0, \tau]} \E[|\mathcal{E}_m(t, a) - \bar I_a(t)|] \to 0$, and Markov's inequality proves uniform-in-time convergence in probability over deterministic times $t \in [0, \tau]$.
\end{proof}

\section{Optimal-scaling linearized acoustic limit from non-cutoff Boltzmann and Newton's laws}\label{sec:acoustic}

In this section we prove Theorems~\ref{thm:acoustic-boltz} and~\ref{thm:acoustic-newton}, establishing the optimal-scaling linearized acoustic limit (in the scaling terminology of~\cite{GJJ2010}) on arbitrary finite time intervals $[0, T]$ for arbitrary acoustic initial data $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \in H^S(\R^3)$ (without any small-amplitude restriction on the acoustic profile), both at the non-cutoff Boltzmann PDE level and directly from deterministic three-dimensional Newtonian dynamics. Throughout this section, $M_0(v) := (2\pi)^{-3/2} e^{-|v|^2 / 2} = M[1, 0, 1](v)$ denotes the unit equilibrium Maxwellian (with far-field bulk velocity $u_0 = 0$), and we work in gas-constant units $R = 1$. The Euler-to-acoustic comparison of Lemma~\ref{lem:euler-to-acoustic} holds for any integer regularity index $S \ge 4$, whereas Theorems~\ref{thm:acoustic-boltz} and~\ref{thm:acoustic-newton} invoke Theorem~\ref{thm:euler-boltz} with $S = 26$ (or any integer $S \ge 26$).

\subsection{Symmetric-hyperbolic lifespan and quantitative Euler-to-acoustic comparison}\label{subsec:euler-to-acoustic}

Consider the linearized three-dimensional acoustic system around the constant state $(1, 0, 1)$,
\begin{equation}\label{eq:sec5-acoustic-pde}
\partial_t \rho_{\mathrm{ac}} + \divx u_{\mathrm{ac}} = 0,
\qquad
\partial_t u_{\mathrm{ac}} + \nabla_x(\rho_{\mathrm{ac}} + \theta_{\mathrm{ac}}) = 0,
\qquad
\frac{3}{2} \partial_t \theta_{\mathrm{ac}} + \divx u_{\mathrm{ac}} = 0,
\end{equation}
with initial data $(\rho_{\mathrm{ac}}, u_{\mathrm{ac}}, \theta_{\mathrm{ac}})|_{t = 0} = (\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \in H^S(\R^3)$ ($S \ge 4$). Because~\eqref{eq:sec5-acoustic-pde} is a constant-coefficient symmetric hyperbolic system whose acoustic energy $\|\rho_{\mathrm{ac}}(t)\|_{H^s}^2 + \|u_{\mathrm{ac}}(t)\|_{H^s}^2 + \frac{3}{2}\|\theta_{\mathrm{ac}}(t)\|_{H^s}^2$ is exactly conserved for every $0 \le s \le S$ and all $t \ge 0$, it admits a unique global classical $H^S$ solution $(\rho_{\mathrm{ac}}, u_{\mathrm{ac}}, \theta_{\mathrm{ac}}) \in C([0, \infty); H^S(\R^3)) \cap C^1([0, \infty); H^{S - 1}(\R^3))$.

\begin{lemma}[Uniform lifespan and $O(\delta)$ Euler-to-acoustic comparison on arbitrary {$[0, T]$}]\label{lem:euler-to-acoustic}
Fix $p > 2$, an integer $S \ge 4$, an arbitrary finite horizon $T > 0$, and an arbitrary initial datum $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \in H^S(\R^3)$ (with $E_0 := \|(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}})\|_{H^S(\R^3)} < \infty$). There exist $\delta_* = \delta_*(T, E_0, p, S) \in (0, 1)$ and constants $C_1, C_2$ depending only on $(T, E_0, S)$ such that for every $\delta \in (0, \delta_*]$, the nonlinear three-dimensional compressible Euler Cauchy problem
\begin{equation}\label{eq:sec5-euler-pde}
\begin{aligned}
\partial_t \bar\rho^\delta + \divx(\bar\rho^\delta \bar u^\delta) &= 0, \\
\bar\rho^\delta(\partial_t \bar u^\delta + (\bar u^\delta \cdot \nabla_x)\bar u^\delta) + \nabla_x(\bar\rho^\delta \bar T^\delta) &= 0, \\
\frac{3}{2}\bar\rho^\delta(\partial_t \bar T^\delta + \bar u^\delta \cdot \nabla_x \bar T^\delta) + \bar\rho^\delta \bar T^\delta \divx \bar u^\delta &= 0,
\end{aligned}
\end{equation}
with $\delta$-scaled initial data $(\bar\rho^\delta, \bar u^\delta, \bar T^\delta)|_{t = 0} = (1 + \delta \rho_{\mathrm{in}},\, \delta u_{\mathrm{in}},\, 1 + \delta \theta_{\mathrm{in}})$ admits a unique classical $H^S$ solution $(\bar\rho^\delta, \bar u^\delta, \bar T^\delta) = (1 + \delta \tilde\rho^\delta,\, \delta \tilde u^\delta,\, 1 + \delta \tilde\theta^\delta)$ on the full time interval $[0, T]$ with $(\tilde\rho^\delta, \tilde u^\delta, \tilde\theta^\delta) \in C([0, T]; H^S(\R^3)) \cap C^1([0, T]; H^{S - 1}(\R^3))$ obeying:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform $H^S$ bound:} $\sup_{t \in [0, T]} \|(\tilde\rho^\delta, \tilde u^\delta, \tilde\theta^\delta)(t)\|_{H^S(\R^3)} \le C_1 E_0$;
\item \emph{Uniform range and Kummer margin:} For all $(t, x) \in [0, T] \times \R^3$,
\begin{equation}\label{eq:sec5-uniform-range}
\bar\rho^\delta(t, x) \in \left[\tfrac{3}{4}, \tfrac{5}{4}\right],
\qquad
\bar T^\delta(t, x) \in \left[\tfrac{3}{4}, \tfrac{5}{4}\right],
\qquad
\frac{|\bar u^\delta(t, x)|}{\sqrt{\frac{2}{3}\big(1 - \frac{3}{4}\bar T^\delta(t, x)\big)}} \le \frac{1}{2} \lambda_c(1/p),
\end{equation}
so whenever $S \ge 26$, every $(\bar\rho^\delta, \bar u^\delta, \bar T^\delta)$ satisfies the hypotheses of Theorem~\ref{thm:euler-boltz} on $[0, T]$ with fixed far-field equilibrium $(1, 0, 1)$ (in particular $u_0 = 0$), fixed reference temperature $T_M := \frac{2}{3} \in (\frac{5}{8}, \frac{3}{4})$, and $H^S$ perturbation norm bounded uniformly by $C_1 E_0$;
\item \emph{Quantitative $O(\delta)$ Euler-to-acoustic approximation:}
\begin{equation}\label{eq:sec5-euler-ac-diff}
\sup_{t \in [0, T]} \big\|(\tilde\rho^\delta - \rho_{\mathrm{ac}},\, \tilde u^\delta - u_{\mathrm{ac}},\, \tilde\theta^\delta - \theta_{\mathrm{ac}})(t)\big\|_{H^{S - 1}(\R^3)} \le C_2\,\delta.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
If $E_0 = 0$, then $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \equiv 0$, so the constant equilibrium $(\bar\rho^\delta, \bar u^\delta, \bar T^\delta) \equiv (1, 0, 1)$ and $(\rho_{\mathrm{ac}}, u_{\mathrm{ac}}, \theta_{\mathrm{ac}}) \equiv (0, 0, 0)$ solve~\eqref{eq:sec5-euler-pde} and~\eqref{eq:sec5-acoustic-pde} globally on $[0, T]$ for every $\delta > 0$, and~(1)--(3) hold trivially (for instance with any $\delta_* \in (0, 1)$). Assume henceforth that $E_0 > 0$.

Set $U^\delta := (\tilde\rho^\delta, \tilde u^\delta, \tilde\theta^\delta)^\top$ and $W^\delta := (1 + \delta\tilde\rho^\delta,\, \delta\tilde u^\delta,\, 1 + \delta\tilde\theta^\delta)^\top = (\bar\rho^\delta, \bar u^\delta, \bar T^\delta)^\top$. Writing~\eqref{eq:sec5-euler-pde} in the classical symmetric-hyperbolic form~\cite{Majda1984} for the $H^S(\R^3)$ deviation $U^\delta$ from the constant background $(1, 0, 1)$,
\begin{equation}\label{eq:sec5-sym-hyp}
A_0(W^\delta) \partial_t U^\delta + \sum_{j = 1}^3 A_j(W^\delta) \partial_{x_j} U^\delta = 0,
\end{equation}
where the diagonal symmetrizer and symmetric flux matrices are
\[
A_0(\rho, u, T) := \operatorname{diag}\!\left(\frac{T}{\rho},\; \rho I_3,\; \frac{3\rho}{2 T}\right),
\qquad
A_j(\rho, u, T) := u_j A_0(\rho, u, T) + \begin{pmatrix} 0 & T e_j^\top & 0 \\ T e_j & 0 & \rho e_j \\ 0 & \rho e_j^\top & 0 \end{pmatrix},
\]
we observe that on the state box $\mathcal{B} := \{(\rho, u, T) : \rho, T \in [\frac{3}{4}, \frac{5}{4}],\, |u| \le \frac{1}{4}\}$, $A_0$ is uniformly symmetric positive definite ($\frac{1}{2} I_5 \le A_0 \le 3 I_5$), all entries of $A_0$ and $A_j$ are smooth on $\mathcal{B}$, and every $(t, x)$-derivative of $A_0(W^\delta)$ or $A_j(W^\delta)$ carries an explicit factor of $\delta$ (since $\nabla_{t, x} W^\delta = \delta \nabla_{t, x} U^\delta$). By local quasilinear symmetric-hyperbolic well-posedness~\cite[Theorem~2.1]{Majda1984} applied to the deviation $U^\delta \in H^S(\R^3)$ (as $S \ge 4 > \frac{5}{2}$), there is a maximal classical $H^S$ existence time $T_{\max}^\delta > 0$. Define the equivalent $H^S$ energy
\[
\mathcal{Y}^\delta(t) := \sum_{|\alpha| \le S} \int_{\R^3} \big\langle A_0(W^\delta) \partial_x^\alpha U^\delta,\; \partial_x^\alpha U^\delta \big\rangle \dd x \asymp \|U^\delta(t)\|_{H^S(\R^3)}^2
\]
while $W^\delta(t, \cdot) \in \mathcal{B}$ (note $\mathcal{Y}^\delta(0) > 0$ since $E_0 > 0$). Applying $\partial_x^\alpha$ ($|\alpha| \le S$) to~\eqref{eq:sec5-sym-hyp}, taking the $L^2(\R^3)$ inner product with $\partial_x^\alpha U^\delta$, integrating by parts using symmetry of $A_j$, and bounding $\partial_t A_0(W^\delta)$ via~\eqref{eq:sec5-sym-hyp} together with standard Moser/Kato--Ponce commutator estimates in $H^S(\R^3)$ (every commutator contains at least one factor $\partial_x^\gamma W^\delta = \delta \partial_x^\gamma U^\delta$ with $|\gamma| \ge 1$) gives a constant $C_S$ depending only on $S$ such that
\[
\frac{\dd}{\dd t} \mathcal{Y}^\delta(t) \le C_S\,\delta\,\big(1 + \delta \mathcal{Y}^\delta(t)^{1/2}\big)^S \mathcal{Y}^\delta(t)^{3/2}
\]
on every interval $[0, t] \subset [0, T_{\max}^\delta)$ on which $W^\delta \in \mathcal{B}$. Choosing $\delta_* = \delta_*(T, E_0, p, S) \in (0, 1)$ small enough that (with $C_{\mathrm{Sob}}$ the Sobolev embedding constant $H^S(\R^3) \hookrightarrow L^\infty(\R^3)$, ensuring $W^\delta(0) \in \mathcal{B}$ and hence $\mathcal{Y}^\delta(0) \le 3 E_0^2$ uniformly in $\delta \in (0, \delta_*]$)
\[
2 C_{\mathrm{Sob}} \sqrt{6}\, E_0\,\delta_* \le \min\!\left(\frac{1}{4},\; \frac{1}{2}\lambda_c(1/p)\sqrt{\frac{2}{3}\left(1 - \frac{15}{16}\right)}\right),
\quad
2\sqrt{3}\, E_0\, \delta_* \le 1,
\]
and $C_S\, 2^S\, (2\sqrt{3}\, E_0)\, T\,\delta_* \le \frac{1}{2}$,
on any interval where $\mathcal{Y}^\delta(t) \le 4 \mathcal{Y}^\delta(0) \le 12 E_0^2$ we obtain $\frac{\dd}{\dd t}\mathcal{Y}^\delta \le C_S 2^S (2\sqrt{3} E_0)\delta\,\mathcal{Y}^\delta$, so Gr\"onwall's inequality gives $\mathcal{Y}^\delta(t) \le e^{1/2}\mathcal{Y}^\delta(0) < 3\mathcal{Y}^\delta(0) < 4\mathcal{Y}^\delta(0)$ on $[0, T]$. A standard continuity bootstrap argument therefore yields $T_{\max}^\delta > T$, $\mathcal{Y}^\delta(t) \le 3 \mathcal{Y}^\delta(0)$ on $[0, T]$, and $W^\delta(t, x) \in \mathcal{B}$ together with~\eqref{eq:sec5-uniform-range} everywhere on $[0, T] \times \R^3$, proving~(1) and~(2).

For~(3), set $U_{\mathrm{ac}} := (\rho_{\mathrm{ac}}, u_{\mathrm{ac}}, \theta_{\mathrm{ac}})^\top$ and $R^\delta := U^\delta - U_{\mathrm{ac}}$. Rewriting~\eqref{eq:sec5-euler-pde} around $(1, 0, 1)$ and subtracting~\eqref{eq:sec5-acoustic-pde} gives
\[
A_0(1, 0, 1)\partial_t R^\delta + \sum_{j = 1}^3 A_j(1, 0, 1)\partial_{x_j} R^\delta = \delta\,\mathcal{N}^\delta(U^\delta),
\qquad R^\delta|_{t = 0} = 0,
\]
where $\mathcal{N}^\delta(U^\delta) := -\delta^{-1}\big(A_0(W^\delta) - A_0(1, 0, 1)\big)\partial_t U^\delta - \delta^{-1}\sum_{j = 1}^3 \big(A_j(W^\delta) - A_j(1, 0, 1)\big)\partial_{x_j} U^\delta$. By~(1) and the smooth algebra property of $H^{S - 1}(\R^3)$ ($S - 1 \ge 3 > \frac{3}{2}$), $\|\partial_t U^\delta(t)\|_{H^{S - 1}} \le C(E_0)$ and $\|\mathcal{N}^\delta(U^\delta)(t)\|_{H^{S - 1}} \le C'(E_0)$ uniformly on $[0, T]$. Testing against $\partial_x^\alpha R^\delta$ ($|\alpha| \le S - 1$) and applying Gr\"onwall's inequality on $[0, T]$ (with $R^\delta(0) = 0$) immediately gives~\eqref{eq:sec5-euler-ac-diff}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:acoustic-boltz}}\label{subsec:proof-acoustic-boltz}

\begin{proof}[Proof of Theorem~\ref{thm:acoustic-boltz}]
Fix $p > 2$, $S = 26$ (or any integer $S \ge 26$), $T > 0$, a cutoff $\chi_1 \in C^\infty_c([0, \infty))$ as in Theorem~\ref{thm:euler-boltz}, and $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \in H^S(\R^3)$ with $E_0 := \|(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}})\|_{H^S(\R^3)}$. Let $\delta_* = \delta_*(T, E_0, p, S) > 0$ and the classical $H^S$ compressible Euler family $(\bar\rho^\delta, \bar u^\delta, \bar T^\delta) = (1 + \delta \tilde\rho^\delta, \delta \tilde u^\delta, 1 + \delta \tilde\theta^\delta)$ on $[0, T]$ be given by Lemma~\ref{lem:euler-to-acoustic}. By Lemma~\ref{lem:euler-to-acoustic}(1)--(2), every member of this family lies in the fixed state box $\mathcal{B}$ and satisfies all hypotheses of Theorem~\ref{thm:euler-boltz} on $[0, T]$ with fixed far-field equilibrium $(1, 0, 1)$ ($u_0 = 0$), fixed reference temperature $T_M = \frac{2}{3}$, uniform bounds $\bar\rho^\delta, \bar T^\delta \in [\frac{3}{4}, \frac{5}{4}]$ (hence $\beta_{\min} \ge \frac{2}{5}$ and $\alpha = \frac{1}{4 T_M} = \frac{3}{8}$), uniform Kummer margin $\frac{1}{2}\lambda_c(1/p)$, and uniform $H^S$ norm $\le C_1 E_0$. Using the worst-case Gaussian gap $\eta_0 := \frac{1}{4}(\frac{2}{5} - \frac{3}{8}) = \frac{1}{160} > 0$ on $\mathcal{B}$ in Lemma~\ref{lem:log-truncation} yields a single common cutoff constant $A_0 := 24/\eta_0 = 3840$ for the entire acoustic family $\delta \in (0, \delta_*]$.

Consequently, Theorem~\ref{thm:euler-boltz} produces a threshold $\Kn_0 = \Kn_0(T, E_0, p, \|\chi_1\|_{C^6}) > 0$ and constants $M_F, C_0$ independent of $(\Kn, \delta) \in (0, \Kn_0] \times (0, \delta_*]$ such that for every $(\Kn, \delta) \in (0, \Kn_0] \times (0, \delta_*]$, the Euler-scaled non-cutoff Boltzmann equation~\eqref{eq:sec4-boltz-euler} started from the strictly positive logarithmically truncated Hilbert datum $F_0^{\Kn, \delta}$ of~\eqref{eq:log-init-intro} (built with the common constant $A_0$ around $M[\bar\rho^\delta(0), \bar u^\delta(0), \bar T^\delta(0)]$) admits a unique nonnegative classical solution $F^{\Kn, \delta} \in C^1([0, T] \times \R^3 \times \R^3)$ (unique in the Gaussian-bounded $C^1$ class of Theorem~\ref{thm:euler-boltz}) satisfying:
\begin{itemize}
\item uniform Gaussian $C^2_v$ regularity $\sup_{t \in [0, T]} \sum_{|\nu| \le 2} \|\partial_v^\nu F^{\Kn, \delta}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$ for any fixed $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4 T_M} = \frac{3}{8}$, together with $\|\nabla_x F^{\Kn, \delta}(0)\|_{\infty, 2\beta + \delta_0} < \infty$;
\item uniform-in-$t$ asymptotic relaxation to $M_0$ as $|x| \to \infty$ in the sense of~\eqref{eq:sec4-hyp-asymp};
\item quantitative hydrodynamic convergence
\begin{equation}\label{eq:sec5-FK-Mdelta}
\sup_{t \in [0, T]} \big\|F^{\Kn, \delta}(t) - M[\bar\rho^\delta(t), \bar u^\delta(t), \bar T^\delta(t)]\big\|_{\infty, 2\beta + \delta_0} \le C_0 \Kn.
\end{equation}
\end{itemize}

To compare $M[\bar\rho^\delta, \bar u^\delta, \bar T^\delta]$ with the linearized acoustic fluctuation
\[
g_{\mathrm{ac}}(t, x, v) := \rho_{\mathrm{ac}}(t, x) + u_{\mathrm{ac}}(t, x) \cdot v + \theta_{\mathrm{ac}}(t, x)\,\frac{|v|^2 - 3}{2},
\]
observe first that for the map $\Psi(s, v) := M[1 + s \tilde\rho^\delta, s \tilde u^\delta, 1 + s \tilde\theta^\delta](v)$ ($s \in [0, \delta]$), direct differentiation at $s = 0$ gives
\[
\left.\frac{\partial \Psi}{\partial s}\right|_{s = 0} = M_0(v)\left(\tilde\rho^\delta + \tilde u^\delta \cdot v + \tilde\theta^\delta\,\frac{|v|^2 - 3}{2}\right),
\]
while for every $s \in [0, \delta]$, $\bar T_s := 1 + s\tilde\theta^\delta \in [\frac{3}{4}, \frac{5}{4}]$ and $|s\tilde u^\delta| \le \frac{1}{4}$ obey
\[
\frac{|v - s\tilde u^\delta|^2}{2 \bar T_s} \ge \frac{2}{5}|v - s\tilde u^\delta|^2 \ge \frac{39}{100}|v|^2 - C,
\]
and $\frac{3}{8} = 0.375 < 0.39 = \frac{39}{100}$. Hence for every fixed $2\beta + \delta_0 < \frac{3}{8}$, the second derivative $\partial_s^2 \Psi(s, v)$ satisfies $\sup_{s \in [0, \delta]} \|e^{(2\beta + \delta_0)|v|^2} \partial_s^2 \Psi(s)\|_{L^\infty_{t, x, v}} \le C(E_0, \beta, \delta_0)$, so Taylor's theorem with integral remainder yields
\begin{equation}\label{eq:sec5-M-taylor}
\sup_{t \in [0, T]} \left\|\frac{M[\bar\rho^\delta(t), \bar u^\delta(t), \bar T^\delta(t)] - M_0}{\delta} - M_0\left(\tilde\rho^\delta + \tilde u^\delta \cdot v + \tilde\theta^\delta\,\frac{|v|^2 - 3}{2}\right)\right\|_{\infty, 2\beta + \delta_0} \le C(E_0, \beta, \delta_0)\,\delta.
\end{equation}
Combining~\eqref{eq:sec5-FK-Mdelta} (divided by $\delta$), \eqref{eq:sec5-M-taylor}, and the Sobolev embedding $H^{S - 1}(\R^3) \hookrightarrow L^\infty(\R^3)$ applied to~\eqref{eq:sec5-euler-ac-diff} yields
\begin{equation}\label{eq:sec5-ac-final-rate}
\sup_{t \in [0, T]} \left\|\frac{F^{\Kn, \delta}(t) - M_0}{\delta} - M_0 g_{\mathrm{ac}}(t)\right\|_{\infty, 2\beta + \delta_0} \le C(T, E_0, p, S, \|\chi_1\|_{C^6}, \beta, \delta_0)\left(\frac{\Kn}{\delta} + \delta\right).
\end{equation}
In the optimal acoustic scaling $\delta \to 0$ with $\Kn / \delta \to 0$ (following the scaling terminology of~\cite{GJJ2010}), the right-hand side of~\eqref{eq:sec5-ac-final-rate} vanishes, completing the proof of Theorem~\ref{thm:acoustic-boltz}.
\end{proof}

\begin{remark}[Possible full $\Kn, \delta \to 0$ acoustic refinement]\label{rem:acoustic-refinement}
In Theorem~\ref{thm:acoustic-boltz} we used Theorem~\ref{thm:euler-boltz} only through its $O(\Kn)$ bound~\eqref{eq:sec5-FK-Mdelta}, which yields the rate $O(\Kn / \delta + \delta)$ matching the cutoff scaling terminology of~\cite{GJJ2010} (without asserting necessity of $\Kn/\delta \to 0$ for prepared data). Revisiting the proof of Theorem~\ref{thm:euler-boltz} suggests a refinement to $O(\Kn + \delta)$ for arbitrary joint $\Kn, \delta \to 0$, which we only sketch: fixing the Hilbert Gaussian loss $\delta_{\mathrm{H}} \in (0, \frac{1}{4})$ independently of $\delta \in (0, \delta_*]$ on the box $\mathcal{B}$, the first Hilbert source $(\partial_t + v \cdot \nabla_x) M[\bar\rho^\delta, \bar u^\delta, \bar T^\delta]$ is $O(\delta)$ (since $\nabla_{t, x} W^\delta = \delta \nabla_{t, x} U^\delta$), each linear macroscopic system~\eqref{eq:sec2-lin-euler} has zero initial data and $O(\delta)$ forcing, and subsequent transport terms are $O(\delta)$ while nonlinear products $\Qncsym(F_i^\delta, F_j^\delta)$ ($i, j \ge 1$) are $O(\delta^2)$. By induction, $F_1^\delta, \dots, F_K^\delta$ and the Hilbert residual $\mathcal{R}_K^{\Kn, \delta}$ are uniformly $O(\delta)$ in their weighted Sobolev norms, and the initial truncation remainder~\eqref{eq:sec3-init-rem} obeys an extra factor of $\delta$ (so $\mathcal{E}_{\Kn}(0) \le C \delta^2 \Kn^{38}$). Tracking this factor through the energy inequality~\eqref{eq:sec3-energy-ineq} replaces its source term $C_*\Kn^4$ by $C_*\delta^2 \Kn^4$ and closes $\mathcal{E}_{\Kn}(t) \le C \delta^2 \Kn^4$ with the same smallness absorption, improving~\eqref{eq:sec5-FK-Mdelta} to $O(\delta \Kn)$ and~\eqref{eq:sec5-ac-final-rate} to $O(\Kn + \delta)$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:acoustic-newton}}\label{subsec:proof-acoustic-newton}

\begin{proof}[Proof of Theorem~\ref{thm:acoustic-newton}]
Fix $p > 2$, $S = 26$, an arbitrary finite $T > 0$, a smooth cutoff $\chi_1 \in C^\infty_c([0, \infty))$ as in Theorem~\ref{thm:euler-boltz}, an arbitrary acoustic datum $(\rho_{\mathrm{in}}, u_{\mathrm{in}}, \theta_{\mathrm{in}}) \in H^S(\R^3)$, and $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{3}{8}$ (note that $\frac{3}{8} < \frac{1}{2}$, so~\eqref{eq:sec4-beta-window} holds for $M_\infty = M_0$). Let $\delta_*$, $A_0$, and $\Kn_0$ be given by Theorem~\ref{thm:acoustic-boltz}, so that for every $(\Kn, \delta) \in (0, \Kn_0] \times (0, \delta_*]$, the nonnegative classical solution $F^{\Kn, \delta}$ started from the prepared initial datum $F_0^{\Kn, \delta}$ satisfies hypotheses~(i)--(iii) of Proposition~\ref{prop:euler-localization} on $[0, T]$ with $M_\infty = M_0$, $M_F$ independent of $(\Kn, \delta)$, and quantitative acoustic bound~\eqref{eq:sec5-ac-final-rate}.

We construct a strictly monotone diagonal sequence $(\delta_m, \Kn_m, \Rball_m, R_m, \eps_m)_{m \ge 1}$ with $\delta_m \downarrow 0$, $\Kn_m \downarrow 0$, $\Kn_m / \delta_m \to 0$, $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and $\Lambda R_m \eps_m \to 0$ inductively. For each integer $m \ge 1$ (with the $m - 1$ monotonicity constraints omitted when $m = 1$):
\begin{enumerate}
\item Choose $\delta_m \in (0, \min(\delta_*, \frac{1}{m}, \delta_{m - 1}))$ and $\Kn_m \in (0, \min(\Kn_0, \frac{\delta_m}{m}, \Kn_{m - 1}))$ (so $\Kn_m \le \Kn_0$ and $\frac{\Kn_m}{\delta_m} + \delta_m < \frac{2}{m}$), and set the velocity truncation radius
\begin{equation}\label{eq:sec5-Vm-def}
V_m := \max\!\left(1,\; \sqrt{\frac{1}{\beta} \log\frac{m}{\delta_m}}\right).
\end{equation}
\item With $(\Kn_m, \delta_m)$ fixed, let $C(\Kn_m, T)$, $\Rball_0(\Kn_m, T)$, and $R_0(\Kn_m, T)$ be the constants of Proposition~\ref{prop:euler-localization}(2) applied to $F^{\Kn_m, \delta_m}$. Using~\eqref{eq:sec4-Res-vanish}, choose $\Rball_m > \max(m,\allowbreak \Rball_0(\Kn_m, T),\allowbreak \Rball_{m - 1})$ so large that
\[
\frac{C(\Kn_m, T)}{\delta_m} \sup_{t \in [0, T]} \|\Res_{\Rball_m}(t)\|_{\infty, \gamma(t)} \le \frac{1}{m}.
\]
\item Since $p > 2$, choose $R_m > \max(m,\, R_0(\Kn_m, T),\, R_{m - 1})$ so large that $\frac{C(\Kn_m, T)}{\delta_m} R_m^{2 - p} \le \frac{1}{m}$. Letting $g_m := g_{R_m, \Rball_m} \in C^1([0, T] \times \R^6)$ be the nonnegative truncated solution of~\eqref{eq:sec4-gRR-pde} with initial datum $\zeta_{\Rball_m} F_0^{\Kn_m, \delta_m}$ and localized mass $M_m := \iint_{\R^6} \zeta_{\Rball_m} F_0^{\Kn_m, \delta_m}\dd x\dd v > 0$ (matching Theorem~\ref{thm:acoustic-newton}),~\eqref{eq:sec4-gRR-err} gives
\begin{equation}\label{eq:sec5-diag-gm}
\begin{aligned}
\frac{1}{\delta_m} \sup_{t \in [0, T]} \big\|g_m(t) - \zeta_{\Rball_m} F^{\Kn_m, \delta_m}(t)\big\|_{\infty, 2\beta + \delta_0/4} &\le \frac{2}{m}, \\
\sup_{t \in [0, T]} \|g_m(t)\|_{\infty, 2\beta} &\le 2 M_F.
\end{aligned}
\end{equation}
\item With $(\delta_m, \Kn_m, \Rball_m, R_m)$ fixed, apply Proposition~\ref{prop:euler-localization}(3) with localized probability density $f_{0, m} := M_m^{-1} \zeta_{\Rball_m} F_0^{\Kn_m, \delta_m}$, hyperbolic activity $\mu_m := M_m / (\Kn_m \eps_m^2)$, and $\tilde\eps_m := \eps_m \sqrt{\Kn_m / M_m}$. Using~\eqref{eq:sec4-Fk-L1} and~\eqref{eq:sec4-F1-weighted}, choose $\eps_m > 0$ obeying $\eps_m < \min\{1/m,\allowbreak (m \Lambda R_m)^{-1},\allowbreak \eps_{m - 1}\}$ and $\eps_m \le \eps_0(\Kn_m, \Rball_m, R_m, T)$ (simultaneously enforcing $\eps_m < \eps_{m - 1}$ and $\Lambda R_m \eps_m < 1/m$) such that $|\log\tilde\eps_m| \ge \max(2, m)$ and the density-normalized marginals $F_k^{(m)}(t) := M_m^k F_k^{\eps_m, R_m}(t)$ obey
\begin{align}
\sup_{t \in [0, T]} \big\|F_k^{(m)}(t) - g_m(t)^{\otimes k}\big\|_{L^1((\R^3 \times \R^3)^k)} &\le \frac{1}{m} \qquad \forall\, 1 \le k \le \max(2, m), \label{eq:sec5-diag-Fk} \\
\frac{V_m^4}{\delta_m^2} \sup_{t \in [0, T]} \Big(\big\|F_2^{(m)}(t) - g_m(t)^{\otimes 2}\big\|_{L^1} + 2 M_m \big\|F_1^{(m)}(t) - g_m(t)\big\|_{L^1} & \nonumber \\
+ \Kn_m \eps_m^2 M_m\Big) &\le \frac{1}{m}, \label{eq:sec5-diag-var} \\
\frac{1}{\delta_m} \sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\,\big|F_1^{(m)}(t, x, v) - g_m(t, x, v)\big|\dd x\dd v &\le \frac{1}{m}. \label{eq:sec5-diag-w1}
\end{align}
\end{enumerate}

\emph{Proof of~(i) (Equilibrium local chaos).}
Fix any compact $K \subset B_{R_K}$ and any $k \ge 1$. For $m \ge \max(k, \lceil R_K \rceil)$, $\zeta_{\Rball_m} \equiv 1$ on $K$, so~\eqref{eq:sec5-diag-gm} and~\eqref{eq:sec5-ac-final-rate} give
\begin{equation}\label{eq:sec5-fluct-gm}
\begin{aligned}
&\sup_{t \in [0, T]} \iint_{K \times \R^3} (1 + |v|^2)\left|\frac{g_m(t) - M_0}{\delta_m} - M_0 g_{\mathrm{ac}}(t)\right|\dd x\dd v \\
&\quad \le |K|\left(\int_{\R^3} (1 + |v|^2) e^{-2\beta |v|^2}\dd v\right)\!\left(\frac{2}{m} + C\left(\frac{\Kn_m}{\delta_m} + \delta_m\right)\right) \xrightarrow{\;m \to \infty\;} 0.
\end{aligned}
\end{equation}
In particular, $\sup_{[0, T]} \|g_m - M_0\|_{L^1(K \times \R^3)} = O(\delta_m) \to 0$, and combining~\eqref{eq:sec5-diag-Fk} with the $L^1$ tensor-power telescoping estimate yields $\sup_{t \in [0, T]} \|F_k^{(m)}(t) - M_0^{\otimes k}\|_{L^1((K \times \R^3)^k)} \to 0$.

\medskip
\noindent\emph{Proof of~(ii) (Rescaled macroscopic acoustic fluctuations).}
Set $G_1^{(m)} := \delta_m^{-1}(F_1^{(m)} - M_0)$ and define the three microscopic acoustic fluctuation moments
\[
\rho_{\mathrm{ac}}^{(m)}(t, x) := \int_{\R^3} G_1^{(m)}\dd v,
\qquad
u_{\mathrm{ac}}^{(m)}(t, x) := \int_{\R^3} v\, G_1^{(m)}\dd v,
\qquad
\theta_{\mathrm{ac}}^{(m)}(t, x) := \int_{\R^3} \frac{|v|^2 - 3}{3}\, G_1^{(m)}\dd v.
\]
Under $M_0(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$, the Gaussian identities $\int M_0\dd v = 1$, $\int v_i v_j M_0\dd v = \delta_{ij}$, $\int (|v|^2 - 3) M_0\dd v = 0$, and $\int \frac{|v|^2 - 3}{3}\cdot\frac{|v|^2 - 3}{2} M_0\dd v = \frac{1}{6}\operatorname{Var}_{M_0}(|v|^2) = \frac{6}{6} = 1$ give
\[
\int_{\R^3} M_0 g_{\mathrm{ac}}\dd v = \rho_{\mathrm{ac}},
\qquad
\int_{\R^3} v\, M_0 g_{\mathrm{ac}}\dd v = u_{\mathrm{ac}},
\qquad
\int_{\R^3} \frac{|v|^2 - 3}{3}\, M_0 g_{\mathrm{ac}}\dd v = \theta_{\mathrm{ac}}.
\]
Splitting $G_1^{(m)} - M_0 g_{\mathrm{ac}} = \delta_m^{-1}(F_1^{(m)} - g_m) + (\delta_m^{-1}(g_m - M_0) - M_0 g_{\mathrm{ac}})$ and applying~\eqref{eq:sec5-diag-w1} and~\eqref{eq:sec5-fluct-gm} (using $1 + |v| + \frac{||v|^2 - 3|}{3} \le 3(1 + |v|^2)$) proves that for every compact $K \subset \R^3$,
\[
\sup_{t \in [0, T]} \Big(\|\rho_{\mathrm{ac}}^{(m)}(t) - \rho_{\mathrm{ac}}(t)\|_{L^1(K)} + \|u_{\mathrm{ac}}^{(m)}(t) - u_{\mathrm{ac}}(t)\|_{L^1(K)} + \|\theta_{\mathrm{ac}}^{(m)}(t) - \theta_{\mathrm{ac}}(t)\|_{L^1(K)}\Big) \xrightarrow{\;m \to \infty\;} 0.
\]

\medskip
\noindent\emph{Proof of~(iii) (Centered rescaled empirical acoustic observables).}
Let $a : \R^3 \times \R^3 \to \R$ be any measurable observable satisfying $|a(x, v)| \le C_a(1 + |v|^2)\mathbf{1}_K(x)$ for a compact set $K \subset B_{R_K}$ (including $\varphi(x)\{1, v_j, \frac{|v|^2 - 3}{3}\}$ for $\varphi \in L^\infty_c(\R^3)$). Set $\bar I_{\mathrm{ac}}(t) := \iint_{\R^6} a(x, v) M_0(v) g_{\mathrm{ac}}(t, x, v)\dd x\dd v$, and consider the centered rescaled empirical acoustic observable
\[
\mathcal{A}_m(t, a) := \frac{1}{\delta_m}\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a\big(x_i(t), v_i(t)\big) - \iint_{\R^6} a(x, v) M_0(v)\dd x\dd v\right).
\]
Splitting $a = a_{V_m} + a_{V_m}^c$ with $V_m$ from~\eqref{eq:sec5-Vm-def} gives $\mathcal{A}_m(t, a) - \bar I_{\mathrm{ac}}(t) = \widetilde J_1^{(m)}(t) + \widetilde J_2^{(m)}(t) + \widetilde J_3^{(m)}(t)$, where
\begin{align*}
\widetilde J_1^{(m)}(t) &:= \frac{1}{\delta_m}\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}\big(z_i(t)\big) - \iint_{\R^6} a_{V_m} g_m(t)\dd z\right), \\
\widetilde J_2^{(m)}(t) &:= \frac{1}{\delta_m}\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}^c\big(z_i(t)\big) - \iint_{\R^6} a_{V_m}^c g_m(t)\dd z\right), \\
\widetilde J_3^{(m)}(t) &:= \iint_{\R^6} a(z)\left(\frac{g_m(t, z) - M_0(v)}{\delta_m} - M_0(v) g_{\mathrm{ac}}(t, z)\right)\dd z.
\end{align*}
By~\eqref{eq:sec5-fluct-gm}, $\sup_{t \in [0, T]} |\widetilde J_3^{(m)}(t)| \to 0$. Expanding $\E[\widetilde J_1^{(m)}(t)^2]$ via~\eqref{eq:sec4-Fk-def} ($k = 1, 2$) and applying~\eqref{eq:sec5-diag-var} (using $\|a_{V_m}\|_\infty \le 2 C_a V_m^2$, $\iint g_m = M_m$, and $\iint F_1^{(m)} \le M_m$) yields
\[
\sup_{t \in [0, T]} \E\big[|\widetilde J_1^{(m)}(t)|\big] \le \sup_{t \in [0, T]} \E\big[\widetilde J_1^{(m)}(t)^2\big]^{1/2} \le 2 C_a m^{-1/2} \xrightarrow{\;m \to \infty\;} 0.
\]
Finally, taking expectations in $\widetilde J_2^{(m)}(t)$ via~\eqref{eq:sec4-Fk-def} ($k = 1$) and applying~\eqref{eq:sec5-diag-gm} and~\eqref{eq:sec5-diag-w1} yields
\begin{align*}
\sup_{t \in [0, T]} \E\big[|\widetilde J_2^{(m)}(t)|\big]
&\le \frac{C_a}{\delta_m} \sup_{t \in [0, T]} \iint_{\R^6} (1 + |v|^2)\big|F_1^{(m)}(t) - g_m(t)\big|\dd x\dd v \\
&\quad + \frac{2 C_a}{\delta_m} \sup_{t \in [0, T]} \iint_{K \times \{|v| > V_m\}} (1 + |v|^2) g_m(t)\dd x\dd v \\
&\le \frac{C_a}{m} + \frac{4 C_a M_F |K|}{\delta_m} \int_{|v| > V_m} (1 + |v|^2) e^{-2\beta |v|^2}\dd v \\
&\le \frac{C_a}{m} + \frac{C(a, \beta, M_F, K)}{\delta_m} e^{-\beta V_m^2} \le \frac{C'(a, \beta, M_F, K)}{m} \xrightarrow{\;m \to \infty\;} 0,
\end{align*}
since $e^{-\beta V_m^2} \le \delta_m / m$ by~\eqref{eq:sec5-Vm-def}. Hence $\sup_{t \in [0, T]} \E[|\mathcal{A}_m(t, a) - \bar I_{\mathrm{ac}}(t)|] \to 0$, and Markov's inequality yields uniform-in-time convergence in probability over deterministic times $t \in [0, T]$.
\end{proof}

\section{Open questions}\label{sec:open}

Our theorems hold for $p > 2$, for a temperature ratio below two, below the Kummer--Povzner threshold, and before shock formation, and the derivation from Newton's laws also needs truncated potentials. Four of these limits lead to questions.

\begin{openquestion}[Very soft potentials]\label{oq:very-soft}
Do Theorems~\ref{thm:euler-boltz} and~\ref{thm:euler-newton} extend to $1 < p \le 2$?
\end{openquestion}

For $p \le 2$ the first angular moment of the grazing singularity diverges, so the first-order cancellation used here is no longer enough. A natural approach is to combine a cutoff-removal estimate of second order, under $C^2_v$ bounds, with the semiclassical energy hierarchy of Section~\ref{sec:semiclassical-closure}.

\begin{openquestion}[Above the Kummer--Povzner threshold]\label{oq:above-threshold}
Does the compressible Euler limit without angular cutoff hold for smooth Euler flows with $\Lambda_{\bar u} \ge \lambda_c(1/p)$?
\end{openquestion}

The threshold is sharp for the global weight $\mu_M^{-1/2}$, but we do not know of any obstruction in the equation itself. A weight whose center follows the flow might avoid it, at the price of new transport terms that grow in $v$.

\begin{openquestion}[Untruncated potentials]\label{oq:untruncated}
Can the compressible Euler equations be derived from Newton's laws for the full potential $\phi_\infty(\xi) = \xi^{-p}$, with $R = \infty$ fixed before $\eps \to 0$?
\end{openquestion}

\begin{openquestion}[Shocks]\label{oq:shocks}
Can the derivation from Newton's laws for inverse-power potentials be continued past the formation of shocks?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\end{document}